\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.5cm]{geometry}
\usepackage{xcolor,framed}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds,calc}
\usepackage{array,booktabs}
\usepackage{pgfplots}
\pgfplotsset{compat=1.17, illustration/.style={
  width=7.6cm, height=5.6cm, axis lines=left, axis line style={black!45,-}, tick style={black!45},
  grid=major, major grid style={black!10, line width=.4pt}, scaled ticks=false,
  tick label style={font=\footnotesize, /pgf/number format/fixed}, label style={font=\small}, title style={font=\small},
  legend style={draw=none, fill=none, font=\footnotesize}, legend cell align=left}}
\definecolor{seriesone}{HTML}{257DE0}
\definecolor{seriestwo}{HTML}{F47230}
\definecolor{seriesthree}{HTML}{00B894}
\tikzset{series/.style={line width=1.1pt, line join=round, line cap=round}, reference/.style={black!60, line width=.8pt, dash pattern=on 4pt off 2.7pt}}
\usepackage{hyperref}

\definecolor{linkcolor}{HTML}{0F4F9E}
\hypersetup{
  colorlinks=true, linkcolor=linkcolor, citecolor=linkcolor, urlcolor=linkcolor,
  pdfauthor={Adrien Portier},
  pdftitle={Fluctuation Bounds for Directed Polymers and the KPZ Equation in Every Dimension}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{definition}{Definition}[section]
\newtheorem{example}{Example}[section]
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}

\newcommand{\PP}{\mathrm{P}}
\newcommand{\EE}{\mathrm{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\br}{\mathsf{E}}
\newcommand{\bZ}{\mathbf{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\defeq}{\triangleq}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\bigabs}[1]{\bigl\lvert#1\bigr\rvert}
\newcommand{\Bigabs}[1]{\Bigl\lvert#1\Bigr\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\pol}[1]{\langle#1\rangle}
\newcommand{\bigpol}[1]{\bigl\langle#1\bigr\rangle}
\newcommand{\Bigpol}[1]{\Bigl\langle#1\Bigr\rangle}
\newcommand{\mm}{\mathsf m}

\newenvironment{mainresult}
  {%
   \MakeFramed{\advance\hsize-\width\FrameRestore}}
  {\endMakeFramed}

\title{Fluctuation Bounds for Directed Polymers\\ and the KPZ Equation in Every Dimension}
\author{Adrien Portier\thanks{Email: \href{mailto:portier.adrien@outlook.com}{portier.adrien@outlook.com}.}\\[2pt]\small Master's student in Actuarial Science, UCLouvain, Belgium}
\date{January 2027}

\begin{document}

\maketitle

\begin{abstract}
We prove fluctuation bounds for directed polymers in $\R^d$ and for the Kardar--Parisi--Zhang (KPZ) equation, without using a stationary measure. In dimension one, let $h$ be the solution of the KPZ equation with flat initial condition, driven by a Gaussian noise that is white in time and smooth in space. We show that $c\,t^{2/5}\le\Var h(t,x)\le t^{2/3}e^{C\sqrt{\log t}}$ for all $t\ge2$, where the lower bound requires that the spatial correlation function of the noise has a nonzero integral. The exponent $2/3$ is the one predicted by KPZ universality, and no stationary measure is known explicitly for this noise. The upper bound also holds for the point-to-point free energy, for initial conditions of at most linear growth, and for Gaussian random kicks at integer times. The proof combines a Gaussian integration by parts with the fact that two polymers cannot cross without meeting.

In every dimension $d\ge1$, we consider continuous-space polymers whose random energy is independent across time, local in space, and invariant in distribution under affine shears. Examples are Brownian polymers in Gaussian or Poisson environments. We prove that there exists $\eps>0$ such that the variance of the free energy over time $t$ is at most $Ct^{1-\eps}$, at every strength of the disorder, with an exponential moment on the corresponding scale. For the Gaussian environment, the best published general bound was of order $t/\log t$. We also show that typical transverse displacements are of order at most $t^{3/4-\eps/4}$, and we extend the variance bound to random kicks at zero temperature. The proof adapts the multiscale induction of Armstrong and Bou-Rabee for first-passage percolation, and shear invariance replaces rotational invariance.
\end{abstract}



\section{Introduction}\label{sec:intro}

A directed polymer in a random environment models a random path evolving in time through a space-time disordered medium, with each trajectory weighted exponentially by the accumulated energy along it. The logarithm of the total weight of the paths is the free energy.

The simplest example has two paths. They have the same probability $\frac12$ and the energies $\omega_-$ and $\omega_+$. At the temperature $\nu>0$, the weights are $e^{\omega_\pm/\nu}$, and the free energy is
\[
A=\nu\log\frac{e^{\omega_-/\nu}+e^{\omega_+/\nu}}2 .
\]
The polymer chooses the path of energy $\omega_+$ with probability $e^{\omega_+/\nu}/(e^{\omega_-/\nu}+e^{\omega_+/\nu})$. For $\omega_-=0$, $\omega_+=1$, and $\nu=1$, this probability is about $0.73$, and $A\approx0.62$. As $\nu\to+\infty$, the probability tends to $\frac12$, and $A$ tends to the mean energy $(\omega_-+\omega_+)/2$. As $\nu\to0$, the polymer concentrates on the path with the larger energy, and $A$ tends to $\max(\omega_-,\omega_+)$. The free energy is thus a smooth version of a maximum over paths. If the energies are random, then $A$ is random, and its variance is the subject of this article. Suppose that $\omega_-$ and $\omega_+$ are independent normal variables with mean $0$ and variance $1$. As $\nu\to+\infty$, $\Var A$ tends to $\frac12$, the variance of the mean energy. As $\nu\to0$, it tends to $1-\frac1\pi\approx0.68$, the variance of the maximum. In both cases, it is smaller than the variance $1$ of a single energy.

For a long polymer, the paths are those of a Brownian motion. Figure~\ref{fig:intro} shows a random medium and three paths. A path collects energy from the medium, and it pays a cost for its displacements. The free energy, as a function of the endpoint of the paths, also describes the height of a random growing interface.

% Coordinates written by make_figure_polymer.py
\def\mediumcells{(1,-5.75)[-0.40] (1,-5.5)[-0.25] (1,-5.25)[-0.30] (1,-5)[-0.12] (1,-4.75)[0.08] (1,-4.5)[0.31] (1,-4.25)[0.62] (1,-4)[0.88] (1,-3.75)[0.81] (1,-3.5)[0.65] (1,-3.25)[0.61] (1,-3)[0.33] (1,-2.75)[0.15] (1,-2.5)[0.43] (1,-2.25)[0.88] (1,-2)[1.04] (1,-1.75)[0.99] (1,-1.5)[0.80] (1,-1.25)[0.52] (1,-1)[0.06] (1,-0.75)[-0.63] (1,-0.5)[-0.97] (1,-0.25)[-0.90] (1,0)[-0.48] (1,0.25)[-0.13] (1,0.5)[-0.06] (1,0.75)[0.03] (1,1)[-0.25] (1,1.25)[-0.97] (1,1.5)[-1.49] (1,1.75)[-1.25] (1,2)[-0.55] (1,2.25)[-0.10] (1,2.5)[0.30] (1,2.75)[0.52] (1,3)[0.55] (1,3.25)[0.46] (1,3.5)[0.20] (1,3.75)[0.21] (1,4)[0.33] (1,4.25)[0.26] (1,4.5)[-0.19] (1,4.75)[-0.56] (1,5)[-0.66] (1,5.25)[-0.65] (1,5.5)[-0.32] (1,5.75)[0.12] (2,-5.75)[-0.22] (2,-5.5)[-0.25] (2,-5.25)[-0.56] (2,-5)[-0.96] (2,-4.75)[-1.04] (2,-4.5)[-0.92] (2,-4.25)[-0.78] (2,-4)[-0.46] (2,-3.75)[-0.16] (2,-3.5)[-0.03] (2,-3.25)[-0.18] (2,-3)[-0.26] (2,-2.75)[-0.27] (2,-2.5)[-0.28] (2,-2.25)[0.00] (2,-2)[0.47] (2,-1.75)[0.77] (2,-1.5)[0.89] (2,-1.25)[0.67] (2,-1)[0.31] (2,-0.75)[0.13] (2,-0.5)[0.05] (2,-0.25)[0.16] (2,0)[0.60] (2,0.25)[1.19] (2,0.5)[1.49] (2,0.75)[1.40] (2,1)[1.45] (2,1.25)[1.37] (2,1.5)[1.00] (2,1.75)[0.79] (2,2)[0.76] (2,2.25)[1.14] (2,2.5)[1.71] (2,2.75)[2.07] (2,3)[1.71] (2,3.25)[0.98] (2,3.5)[0.28] (2,3.75)[-0.58] (2,4)[-0.96] (2,4.25)[-0.83] (2,4.5)[-0.92] (2,4.75)[-1.34] (2,5)[-1.47] (2,5.25)[-1.43] (2,5.5)[-1.40] (2,5.75)[-1.07] (3,-5.75)[0.24] (3,-5.5)[0.52] (3,-5.25)[0.78] (3,-5)[0.84] (3,-4.75)[0.66] (3,-4.5)[0.51] (3,-4.25)[0.44] (3,-4)[0.41] (3,-3.75)[0.51] (3,-3.5)[0.45] (3,-3.25)[0.19] (3,-3)[-0.16] (3,-2.75)[-0.40] (3,-2.5)[-0.43] (3,-2.25)[-0.34] (3,-2)[-0.14] (3,-1.75)[-0.28] (3,-1.5)[-0.80] (3,-1.25)[-1.14] (3,-1)[-1.16] (3,-0.75)[-1.05] (3,-0.5)[-0.88] (3,-0.25)[-0.21] (3,0)[0.47] (3,0.25)[0.65] (3,0.5)[0.55] (3,0.75)[0.45] (3,1)[0.13] (3,1.25)[-0.38] (3,1.5)[-0.19] (3,1.75)[0.39] (3,2)[0.62] (3,2.25)[0.53] (3,2.5)[0.42] (3,2.75)[0.02] (3,3)[-0.89] (3,3.25)[-1.25] (3,3.5)[-1.07] (3,3.75)[-0.75] (3,4)[-0.11] (3,4.25)[0.67] (3,4.5)[1.32] (3,4.75)[1.73] (3,5)[2.05] (3,5.25)[1.87] (3,5.5)[1.06] (3,5.75)[0.30] (4,-5.75)[-0.04] (4,-5.5)[-0.38] (4,-5.25)[-0.56] (4,-5)[-0.78] (4,-4.75)[-1.13] (4,-4.5)[-1.16] (4,-4.25)[-1.17] (4,-4)[-1.45] (4,-3.75)[-1.70] (4,-3.5)[-1.54] (4,-3.25)[-1.28] (4,-3)[-1.18] (4,-2.75)[-1.00] (4,-2.5)[-0.92] (4,-2.25)[-0.95] (4,-2)[-0.98] (4,-1.75)[-0.59] (4,-1.5)[-0.08] (4,-1.25)[0.18] (4,-1)[0.42] (4,-0.75)[0.24] (4,-0.5)[-0.00] (4,-0.25)[-0.17] (4,0)[-0.15] (4,0.25)[0.05] (4,0.5)[0.01] (4,0.75)[-0.09] (4,1)[-0.26] (4,1.25)[-0.27] (4,1.5)[-0.25] (4,1.75)[-0.30] (4,2)[-0.36] (4,2.25)[-0.55] (4,2.5)[-0.82] (4,2.75)[-1.42] (4,3)[-1.80] (4,3.25)[-1.59] (4,3.5)[-1.27] (4,3.75)[-1.36] (4,4)[-1.49] (4,4.25)[-1.46] (4,4.5)[-1.58] (4,4.75)[-1.79] (4,5)[-1.74] (4,5.25)[-1.32] (4,5.5)[-0.98] (4,5.75)[-0.70] (5,-5.75)[-0.48] (5,-5.5)[-0.55] (5,-5.25)[-0.41] (5,-5)[-0.14] (5,-4.75)[-0.00] (5,-4.5)[0.10] (5,-4.25)[0.17] (5,-4)[0.16] (5,-3.75)[0.22] (5,-3.5)[0.08] (5,-3.25)[-0.04] (5,-3)[0.14] (5,-2.75)[0.40] (5,-2.5)[0.64] (5,-2.25)[0.67] (5,-2)[0.72] (5,-1.75)[0.68] (5,-1.5)[-0.11] (5,-1.25)[-0.97] (5,-1)[-1.43] (5,-0.75)[-1.77] (5,-0.5)[-2.19] (5,-0.25)[-2.17] (5,0)[-1.47] (5,0.25)[-0.91] (5,0.5)[-0.17] (5,0.75)[0.99] (5,1)[1.72] (5,1.25)[1.73] (5,1.5)[1.36] (5,1.75)[0.70] (5,2)[-0.14] (5,2.25)[-0.68] (5,2.5)[-0.69] (5,2.75)[-0.24] (5,3)[0.28] (5,3.25)[0.48] (5,3.5)[0.47] (5,3.75)[0.49] (5,4)[0.69] (5,4.25)[0.92] (5,4.5)[1.12] (5,4.75)[1.20] (5,5)[0.86] (5,5.25)[0.08] (5,5.5)[-0.66] (5,5.75)[-0.96] (6,-5.75)[0.04] (6,-5.5)[-0.35] (6,-5.25)[-0.63] (6,-5)[-0.55] (6,-4.75)[-0.52] (6,-4.5)[-0.50] (6,-4.25)[-0.41] (6,-4)[-0.27] (6,-3.75)[-0.45] (6,-3.5)[-0.94] (6,-3.25)[-1.16] (6,-3)[-0.88] (6,-2.75)[-0.18] (6,-2.5)[0.37] (6,-2.25)[1.01] (6,-2)[1.89] (6,-1.75)[2.30] (6,-1.5)[1.84] (6,-1.25)[1.39] (6,-1)[1.43] (6,-0.75)[1.39] (6,-0.5)[1.05] (6,-0.25)[1.06] (6,0)[1.65] (6,0.25)[2.01] (6,0.5)[2.15] (6,0.75)[1.91] (6,1)[1.40] (6,1.25)[0.75] (6,1.5)[0.03] (6,1.75)[-0.15] (6,2)[-0.03] (6,2.25)[0.04] (6,2.5)[-0.15] (6,2.75)[-0.49] (6,3)[-0.85] (6,3.25)[-1.19] (6,3.5)[-1.28] (6,3.75)[-1.35] (6,4)[-1.50] (6,4.25)[-1.29] (6,4.5)[-0.77] (6,4.75)[0.11] (6,5)[1.06] (6,5.25)[1.49] (6,5.5)[1.02] (6,5.75)[0.04] (7,-5.75)[-0.07] (7,-5.5)[-0.48] (7,-5.25)[-0.80] (7,-5)[-0.84] (7,-4.75)[-0.32] (7,-4.5)[-0.06] (7,-4.25)[-0.40] (7,-4)[-0.87] (7,-3.75)[-1.08] (7,-3.5)[-1.43] (7,-3.25)[-1.66] (7,-3)[-1.36] (7,-2.75)[-0.86] (7,-2.5)[-0.57] (7,-2.25)[-0.56] (7,-2)[-0.31] (7,-1.75)[0.37] (7,-1.5)[1.00] (7,-1.25)[1.08] (7,-1)[0.88] (7,-0.75)[0.64] (7,-0.5)[0.08] (7,-0.25)[-0.76] (7,0)[-1.03] (7,0.25)[-0.95] (7,0.5)[-1.12] (7,0.75)[-1.42] (7,1)[-1.76] (7,1.25)[-2.21] (7,1.5)[-2.62] (7,1.75)[-2.58] (7,2)[-2.19] (7,2.25)[-1.96] (7,2.5)[-1.73] (7,2.75)[-1.27] (7,3)[-0.84] (7,3.25)[-0.55] (7,3.5)[-0.37] (7,3.75)[-0.03] (7,4)[0.18] (7,4.25)[-0.25] (7,4.5)[-0.86] (7,4.75)[-0.97] (7,5)[-0.58] (7,5.25)[-0.15] (7,5.5)[0.30] (7,5.75)[0.85] (8,-5.75)[0.28] (8,-5.5)[0.77] (8,-5.25)[0.99] (8,-5)[0.72] (8,-4.75)[0.38] (8,-4.5)[0.18] (8,-4.25)[-0.09] (8,-4)[-0.40] (8,-3.75)[-0.45] (8,-3.5)[-0.50] (8,-3.25)[-0.65] (8,-3)[-0.47] (8,-2.75)[-0.08] (8,-2.5)[0.26] (8,-2.25)[0.75] (8,-2)[1.33] (8,-1.75)[1.99] (8,-1.5)[2.24] (8,-1.25)[2.10] (8,-1)[1.84] (8,-0.75)[1.56] (8,-0.5)[1.68] (8,-0.25)[1.46] (8,0)[0.92] (8,0.25)[0.55] (8,0.5)[0.34] (8,0.75)[0.16] (8,1)[0.04] (8,1.25)[0.47] (8,1.5)[1.07] (8,1.75)[1.13] (8,2)[1.00] (8,2.25)[0.64] (8,2.5)[0.18] (8,2.75)[-0.20] (8,3)[-0.53] (8,3.25)[-0.56] (8,3.5)[-0.65] (8,3.75)[-0.47] (8,4)[-0.36] (8,4.25)[-0.63] (8,4.5)[-1.16] (8,4.75)[-1.64] (8,5)[-1.56] (8,5.25)[-1.19] (8,5.5)[-0.63] (8,5.75)[0.12] (9,-5.75)[-1.98] (9,-5.5)[-1.01] (9,-5.25)[0.20] (9,-5)[1.05] (9,-4.75)[1.31] (9,-4.5)[1.49] (9,-4.25)[1.44] (9,-4)[0.72] (9,-3.75)[0.03] (9,-3.5)[-0.39] (9,-3.25)[-0.72] (9,-3)[-1.17] (9,-2.75)[-1.64] (9,-2.5)[-1.76] (9,-2.25)[-1.76] (9,-2)[-1.57] (9,-1.75)[-1.33] (9,-1.5)[-0.83] (9,-1.25)[-0.07] (9,-1)[0.11] (9,-0.75)[-0.19] (9,-0.5)[-0.52] (9,-0.25)[-0.82] (9,0)[-0.89] (9,0.25)[-0.96] (9,0.5)[-0.88] (9,0.75)[-0.64] (9,1)[-0.37] (9,1.25)[-0.25] (9,1.5)[0.00] (9,1.75)[0.93] (9,2)[1.61] (9,2.25)[1.55] (9,2.5)[1.70] (9,2.75)[2.15] (9,3)[2.08] (9,3.25)[1.62] (9,3.5)[1.44] (9,3.75)[1.11] (9,4)[0.22] (9,4.25)[-0.38] (9,4.5)[-0.45] (9,4.75)[-0.46] (9,5)[-0.55] (9,5.25)[-0.73] (9,5.5)[-0.93] (9,5.75)[-1.23] (10,-5.75)[1.80] (10,-5.5)[1.99] (10,-5.25)[1.97] (10,-5)[1.77] (10,-4.75)[1.18] (10,-4.5)[0.43] (10,-4.25)[-0.17] (10,-4)[-0.53] (10,-3.75)[-0.89] (10,-3.5)[-1.48] (10,-3.25)[-1.70] (10,-3)[-1.52] (10,-2.75)[-1.03] (10,-2.5)[-0.35] (10,-2.25)[0.29] (10,-2)[0.56] (10,-1.75)[0.41] (10,-1.5)[0.07] (10,-1.25)[-0.21] (10,-1)[0.08] (10,-0.75)[0.65] (10,-0.5)[0.82] (10,-0.25)[0.46] (10,0)[-0.23] (10,0.25)[-1.15] (10,0.5)[-1.85] (10,0.75)[-1.75] (10,1)[-1.33] (10,1.25)[-0.90] (10,1.5)[-0.21] (10,1.75)[0.36] (10,2)[0.25] (10,2.25)[-0.03] (10,2.5)[0.04] (10,2.75)[0.07] (10,3)[0.09] (10,3.25)[0.59] (10,3.5)[1.40] (10,3.75)[2.14] (10,4)[2.58] (10,4.25)[2.35] (10,4.5)[1.59] (10,4.75)[0.85] (10,5)[0.20] (10,5.25)[-0.22] (10,5.5)[-0.27] (10,5.75)[-0.14] (11,-5.75)[0.66] (11,-5.5)[0.96] (11,-5.25)[1.06] (11,-5)[1.02] (11,-4.75)[0.82] (11,-4.5)[0.62] (11,-4.25)[0.69] (11,-4)[0.84] (11,-3.75)[1.32] (11,-3.5)[2.03] (11,-3.25)[2.39] (11,-3)[2.16] (11,-2.75)[1.35] (11,-2.5)[0.47] (11,-2.25)[-0.04] (11,-2)[-0.15] (11,-1.75)[0.17] (11,-1.5)[0.40] (11,-1.25)[0.56] (11,-1)[0.43] (11,-0.75)[-0.07] (11,-0.5)[-0.61] (11,-0.25)[-1.22] (11,0)[-1.78] (11,0.25)[-2.04] (11,0.5)[-2.19] (11,0.75)[-2.59] (11,1)[-3.01] (11,1.25)[-3.01] (11,1.5)[-2.56] (11,1.75)[-1.69] (11,2)[-0.72] (11,2.25)[-0.18] (11,2.5)[0.22] (11,2.75)[0.34] (11,3)[0.04] (11,3.25)[-0.10] (11,3.5)[0.28] (11,3.75)[0.49] (11,4)[-0.00] (11,4.25)[-0.49] (11,4.5)[-0.63] (11,4.75)[-1.02] (11,5)[-1.41] (11,5.25)[-1.25] (11,5.5)[-0.80] (11,5.75)[-0.62] (12,-5.75)[1.53] (12,-5.5)[1.30] (12,-5.25)[0.86] (12,-5)[0.00] (12,-4.75)[-0.42] (12,-4.5)[-0.10] (12,-4.25)[0.30] (12,-4)[0.39] (12,-3.75)[0.49] (12,-3.5)[0.81] (12,-3.25)[0.27] (12,-3)[-0.76] (12,-2.75)[-1.01] (12,-2.5)[-0.88] (12,-2.25)[-0.57] (12,-2)[-0.06] (12,-1.75)[0.80] (12,-1.5)[1.57] (12,-1.25)[1.64] (12,-1)[1.18] (12,-0.75)[0.20] (12,-0.5)[-0.52] (12,-0.25)[-1.02] (12,0)[-1.18] (12,0.25)[-0.84] (12,0.5)[-0.49] (12,0.75)[-0.33] (12,1)[-0.63] (12,1.25)[-0.91] (12,1.5)[-0.93] (12,1.75)[-0.68] (12,2)[-0.25] (12,2.25)[-0.11] (12,2.5)[-0.12] (12,2.75)[-0.12] (12,3)[-0.15] (12,3.25)[0.29] (12,3.5)[1.24] (12,3.75)[2.00] (12,4)[2.19] (12,4.25)[1.84] (12,4.5)[0.97] (12,4.75)[-0.30] (12,5)[-1.25] (12,5.25)[-1.60] (12,5.5)[-1.50] (12,5.75)[-1.11] (13,-5.75)[-0.11] (13,-5.5)[-0.87] (13,-5.25)[-1.45] (13,-5)[-1.53] (13,-4.75)[-1.31] (13,-4.5)[-0.75] (13,-4.25)[0.14] (13,-4)[0.91] (13,-3.75)[1.38] (13,-3.5)[1.90] (13,-3.25)[2.06] (13,-3)[1.83] (13,-2.75)[1.64] (13,-2.5)[1.32] (13,-2.25)[0.65] (13,-2)[0.12] (13,-1.75)[-0.33] (13,-1.5)[-0.96] (13,-1.25)[-1.37] (13,-1)[-1.45] (13,-0.75)[-1.63] (13,-0.5)[-1.86] (13,-0.25)[-1.65] (13,0)[-1.37] (13,0.25)[-1.33] (13,0.5)[-1.15] (13,0.75)[-0.82] (13,1)[-0.78] (13,1.25)[-0.68] (13,1.5)[-0.45] (13,1.75)[-0.33] (13,2)[-0.16] (13,2.25)[0.11] (13,2.5)[0.19] (13,2.75)[-0.03] (13,3)[0.12] (13,3.25)[0.17] (13,3.5)[-0.45] (13,3.75)[-1.03] (13,4)[-1.52] (13,4.25)[-2.09] (13,4.5)[-2.56] (13,4.75)[-2.36] (13,5)[-1.88] (13,5.25)[-1.56] (13,5.5)[-1.05] (13,5.75)[-0.64] (14,-5.75)[0.12] (14,-5.5)[0.56] (14,-5.25)[0.89] (14,-5)[1.39] (14,-4.75)[1.79] (14,-4.5)[1.85] (14,-4.25)[1.86] (14,-4)[1.90] (14,-3.75)[1.75] (14,-3.5)[1.28] (14,-3.25)[0.57] (14,-3)[0.20] (14,-2.75)[-0.20] (14,-2.5)[-0.54] (14,-2.25)[-0.40] (14,-2)[-0.06] (14,-1.75)[-0.09] (14,-1.5)[-0.56] (14,-1.25)[-0.63] (14,-1)[-0.69] (14,-0.75)[-0.90] (14,-0.5)[-1.14] (14,-0.25)[-1.15] (14,0)[-1.07] (14,0.25)[-1.14] (14,0.5)[-1.11] (14,0.75)[-1.02] (14,1)[-0.61] (14,1.25)[-0.31] (14,1.5)[-0.25] (14,1.75)[-0.38] (14,2)[-0.06] (14,2.25)[0.33] (14,2.5)[0.17] (14,2.75)[-0.07] (14,3)[-0.29] (14,3.25)[-0.36] (14,3.5)[-0.27] (14,3.75)[0.07] (14,4)[0.24] (14,4.25)[0.23] (14,4.5)[0.51] (14,4.75)[0.65] (14,5)[0.74] (14,5.25)[1.07] (14,5.5)[1.33] (14,5.75)[0.87] (15,-5.75)[-0.99] (15,-5.5)[-0.57] (15,-5.25)[-0.51] (15,-5)[-0.72] (15,-4.75)[-1.18] (15,-4.5)[-1.39] (15,-4.25)[-1.54] (15,-4)[-1.67] (15,-3.75)[-1.24] (15,-3.5)[-0.38] (15,-3.25)[0.63] (15,-3)[1.28] (15,-2.75)[1.39] (15,-2.5)[1.28] (15,-2.25)[1.01] (15,-2)[0.77] (15,-1.75)[0.67] (15,-1.5)[0.91] (15,-1.25)[1.49] (15,-1)[1.76] (15,-0.75)[1.79] (15,-0.5)[1.73] (15,-0.25)[1.61] (15,0)[1.37] (15,0.25)[1.14] (15,0.5)[0.98] (15,0.75)[0.96] (15,1)[1.12] (15,1.25)[1.24] (15,1.5)[1.32] (15,1.75)[1.12] (15,2)[1.15] (15,2.25)[1.20] (15,2.5)[0.84] (15,2.75)[0.31] (15,3)[-0.20] (15,3.25)[-0.24] (15,3.5)[-0.13] (15,3.75)[0.22] (15,4)[0.80] (15,4.25)[1.04] (15,4.5)[1.05] (15,4.75)[0.97] (15,5)[0.94] (15,5.25)[0.96] (15,5.5)[1.15] (15,5.75)[1.04] (16,-5.75)[0.81] (16,-5.5)[0.43] (16,-5.25)[0.15] (16,-5)[-0.11] (16,-4.75)[-0.92] (16,-4.5)[-1.75] (16,-4.25)[-2.00] (16,-4)[-2.05] (16,-3.75)[-1.91] (16,-3.5)[-1.61] (16,-3.25)[-1.25] (16,-3)[-0.83] (16,-2.75)[-0.22] (16,-2.5)[0.35] (16,-2.25)[0.43] (16,-2)[0.33] (16,-1.75)[0.40] (16,-1.5)[0.58] (16,-1.25)[0.50] (16,-1)[0.37] (16,-0.75)[0.44] (16,-0.5)[0.59] (16,-0.25)[0.73] (16,0)[1.13] (16,0.25)[1.71] (16,0.5)[1.85] (16,0.75)[1.36] (16,1)[0.63] (16,1.25)[-0.04] (16,1.5)[-0.14] (16,1.75)[0.48] (16,2)[0.74] (16,2.25)[0.54] (16,2.5)[0.20] (16,2.75)[-0.46] (16,3)[-1.44] (16,3.25)[-1.96] (16,3.5)[-1.61] (16,3.75)[-1.16] (16,4)[-1.05] (16,4.25)[-0.78] (16,4.5)[-0.39] (16,4.75)[-0.35] (16,5)[-0.66] (16,5.25)[-1.09] (16,5.5)[-1.19] (16,5.75)[-1.38]}
\def\pathstraight{(0,0) (1,0) (2,0) (3,0) (4,0) (5,0) (6,0) (7,0) (8,0) (9,0) (10,0) (11,0) (12,0) (13,0) (14,0) (15,0) (16,0)}
\def\pathbest{(0,0) (1,0.5) (2,0.5) (3,0) (4,-1) (5,-1.75) (6,-1.75) (7,-1.5) (8,-1.5) (9,-1.25) (10,-2) (11,-3.25) (12,-3.5) (13,-3.25) (14,-3.75) (15,-3) (16,-2.5)}
\def\pathgreedy{(0,0) (1,-2) (2,0.5) (3,0.25) (4,-1) (5,1.25) (6,-1.75) (7,-1.25) (8,-1.5) (9,-4.5) (10,-5.5) (11,-3.25) (12,-1.25) (13,-3.25) (14,-4) (15,-1) (16,0.5)}
\def\interfacea{(0,1.18) (0.25,1.48) (0.5,1.67) (0.75,1.98) (1,1.94) (1.25,1.84) (1.5,1.80) (1.75,1.42) (2,0.79) (2.25,-0.07) (2.5,-0.61) (2.75,-0.67) (3,-0.37) (3.25,0.01) (3.5,0.30) (3.75,0.26) (4,-0.32) (4.25,-0.99) (4.5,-1.41) (4.75,-1.66) (5,-1.62) (5.25,-1.41) (5.5,-1.27) (5.75,-1.42) (6,-1.24) (6.25,-0.96) (6.5,-0.79) (6.75,-0.15) (7,0.47) (7.25,0.63) (7.5,0.37) (7.75,0.55) (8,0.67) (8.25,0.37) (8.5,0.49) (8.75,0.85) (9,1.08) (9.25,1.09) (9.5,1.24) (9.75,1.26) (10,1.02) (10.25,0.84) (10.5,0.11) (10.75,-0.58) (11,-0.86) (11.25,-0.72) (11.5,-0.50) (11.75,-0.25) (12,0.47) (12.25,1.09) (12.5,1.35) (12.75,1.31) (13,1.45) (13.25,1.57) (13.5,1.30) (13.75,0.84) (14,0.38) (14.25,0.08) (14.5,-0.17) (14.75,-0.23) (15,0.10) (15.25,0.43) (15.5,0.56) (15.75,0.35) (16,0.26) (16.25,0.25) (16.5,0.16) (16.75,0.43) (17,0.83) (17.25,0.93) (17.5,0.57) (17.75,0.04) (18,-0.19) (18.25,-0.39) (18.5,-0.26) (18.75,0.22) (19,0.33) (19.25,-0.13) (19.5,-0.75) (19.75,-1.09) (20,-0.85) (20.25,-0.31) (20.5,0.47) (20.75,0.99) (21,1.09) (21.25,0.94) (21.5,0.65) (21.75,0.64) (22,0.88) (22.25,1.02) (22.5,0.83) (22.75,0.70) (23,0.74) (23.25,0.80) (23.5,0.50) (23.75,0.12) (24,-0.18) (24.25,-0.45) (24.5,-0.59) (24.75,-0.49) (25,-0.07) (25.25,0.33) (25.5,0.59) (25.75,0.86) (26,1.39) (26.25,1.80) (26.5,1.89) (26.75,2.07) (27,1.93) (27.25,1.42) (27.5,1.08) (27.75,0.68) (28,0.12) (28.25,-0.71) (28.5,-1.25) (28.75,-1.65) (29,-1.90) (29.25,-1.82) (29.5,-1.44) (29.75,-0.61) (30,-0.07) (30.25,0.05) (30.5,-0.13) (30.75,-0.46) (31,-1.03) (31.25,-1.51) (31.5,-1.51) (31.75,-1.45) (32,-1.40) (32.25,-1.33) (32.5,-1.30) (32.75,-0.97) (33,-0.28) (33.25,0.43) (33.5,0.61) (33.75,0.20) (34,-0.68) (34.25,-1.66) (34.5,-2.15) (34.75,-2.07) (35,-1.59) (35.25,-1.03) (35.5,-0.37) (35.75,-0.01) (36,0.03) (36.25,-0.02) (36.5,-0.07) (36.75,-0.18) (37,-0.74) (37.25,-1.25) (37.5,-1.68) (37.75,-1.95) (38,-1.62) (38.25,-0.91) (38.5,-0.10) (38.75,0.72) (39,1.07) (39.25,0.69) (39.5,-0.08) (39.75,-0.54) (40,-0.53)}
\def\interfaceb{(0,0.62) (0.25,0.50) (0.5,0.85) (0.75,1.75) (1,2.35) (1.25,2.47) (1.5,2.28) (1.75,1.63) (2,0.48) (2.25,-0.47) (2.5,-0.54) (2.75,-0.17) (3,0.02) (3.25,0.04) (3.5,-0.19) (3.75,-0.52) (4,-0.78) (4.25,-0.59) (4.5,0.04) (4.75,0.79) (5,1.58) (5.25,1.96) (5.5,1.74) (5.75,0.95) (6,0.39) (6.25,0.35) (6.5,0.55) (6.75,1.07) (7,1.78) (7.25,2.14) (7.5,1.78) (7.75,1.25) (8,1.13) (8.25,1.14) (8.5,1.20) (8.75,1.41) (9,1.65) (9.25,1.54) (9.5,1.50) (9.75,1.88) (10,2.15) (10.25,2.38) (10.5,2.77) (10.75,3.14) (11,3.13) (11.25,2.86) (11.5,2.45) (11.75,1.55) (12,0.75) (12.25,0.40) (12.5,0.19) (12.75,0.36) (13,0.52) (13.25,0.66) (13.5,0.65) (13.75,0.83) (14,1.33) (14.25,1.90) (14.5,2.52) (14.75,2.73) (15,2.54) (15.25,2.23) (15.5,1.66) (15.75,1.17) (16,0.90) (16.25,0.84) (16.5,0.89) (16.75,0.90) (17,0.88) (17.25,0.92) (17.5,0.81) (17.75,0.41) (18,0.35) (18.25,0.37) (18.5,0.11) (18.75,0.03) (19,0.16) (19.25,0.58) (19.5,0.78) (19.75,1.13) (20,2.01) (20.25,2.60) (20.5,3.04) (20.75,3.03) (21,2.92) (21.25,2.61) (21.5,1.81) (21.75,1.08) (22,0.89) (22.25,0.85) (22.5,0.72) (22.75,0.65) (23,0.58) (23.25,0.62) (23.5,0.79) (23.75,0.93) (24,0.98) (24.25,0.88) (24.5,0.75) (24.75,0.52) (25,0.31) (25.25,0.63) (25.5,1.02) (25.75,1.34) (26,1.78) (26.25,2.09) (26.5,2.29) (26.75,2.14) (27,1.79) (27.25,1.47) (27.5,1.48) (27.75,2.00) (28,2.96) (28.25,3.91) (28.5,4.42) (28.75,4.34) (29,3.78) (29.25,3.16) (29.5,2.86) (29.75,2.68) (30,2.28) (30.25,1.88) (30.5,1.64) (30.75,1.24) (31,1.11) (31.25,1.50) (31.5,1.82) (31.75,1.69) (32,1.22) (32.25,0.92) (32.5,0.69) (32.75,0.45) (33,0.41) (33.25,0.61) (33.5,1.08) (33.75,1.30) (34,1.23) (34.25,1.05) (34.5,0.63) (34.75,0.02) (35,-0.29) (35.25,-0.28) (35.5,0.25) (35.75,1.01) (36,1.63) (36.25,2.01) (36.5,1.99) (36.75,1.97) (37,1.95) (37.25,1.79) (37.5,1.71) (37.75,1.88) (38,2.14) (38.25,2.26) (38.5,2.02) (38.75,1.60) (39,1.23) (39.25,0.98) (39.5,0.54) (39.75,0.13) (40,0.11)}
\def\interfacec{(0,6.05) (0.25,6.88) (0.5,7.75) (0.75,8.71) (1,9.17) (1.25,8.73) (1.5,7.87) (1.75,7.25) (2,7.18) (2.25,7.10) (2.5,7.29) (2.75,7.68) (3,7.91) (3.25,7.54) (3.5,6.92) (3.75,6.81) (4,6.84) (4.25,6.86) (4.5,6.93) (4.75,7.33) (5,7.57) (5.25,7.40) (5.5,7.26) (5.75,6.86) (6,6.14) (6.25,5.47) (6.5,5.17) (6.75,5.32) (7,5.90) (7.25,6.77) (7.5,7.51) (7.75,7.97) (8,8.33) (8.25,8.47) (8.5,8.40) (8.75,8.07) (9,7.73) (9.25,7.46) (9.5,7.22) (9.75,7.27) (10,7.50) (10.25,7.96) (10.5,7.98) (10.75,7.91) (11,7.93) (11.25,7.72) (11.5,7.46) (11.75,7.39) (12,7.64) (12.25,7.64) (12.5,7.19) (12.75,6.52) (13,5.89) (13.25,5.51) (13.5,5.44) (13.75,5.52) (14,5.91) (14.25,6.20) (14.5,5.96) (14.75,5.44) (15,4.88) (15.25,4.62) (15.5,4.67) (15.75,4.87) (16,5.02) (16.25,5.12) (16.5,5.64) (16.75,6.00) (17,5.88) (17.25,5.94) (17.5,6.02) (17.75,5.44) (18,4.56) (18.25,4.17) (18.5,4.22) (18.75,4.32) (19,4.78) (19.25,5.57) (19.5,6.01) (19.75,6.13) (20,6.35) (20.25,6.81) (20.5,7.40) (20.75,8.08) (21,8.27) (21.25,7.77) (21.5,7.13) (21.75,6.61) (22,6.21) (22.25,6.31) (22.5,7.37) (22.75,8.26) (23,8.54) (23.25,8.65) (23.5,8.67) (23.75,8.45) (24,8.20) (24.25,8.01) (24.5,7.64) (24.75,7.38) (25,7.18) (25.25,7.08) (25.5,7.18) (25.75,7.62) (26,8.32) (26.25,8.60) (26.5,8.57) (26.75,8.47) (27,8.37) (27.25,7.81) (27.5,7.05) (27.75,7.06) (28,7.07) (28.25,6.68) (28.5,6.60) (28.75,6.74) (29,6.61) (29.25,6.12) (29.5,6.10) (29.75,6.39) (30,6.35) (30.25,6.40) (30.5,6.43) (30.75,6.18) (31,5.83) (31.25,5.63) (31.5,5.77) (31.75,5.84) (32,5.97) (32.25,6.08) (32.5,6.02) (32.75,6.08) (33,6.14) (33.25,6.07) (33.5,6.13) (33.75,6.10) (34,5.86) (34.25,5.57) (34.5,5.40) (34.75,5.01) (35,4.71) (35.25,4.69) (35.5,4.93) (35.75,5.46) (36,6.10) (36.25,6.77) (36.5,7.08) (36.75,7.26) (37,7.07) (37.25,6.69) (37.5,6.57) (37.75,6.66) (38,6.90) (38.25,7.17) (38.5,7.20) (38.75,6.61) (39,5.61) (39.25,4.83) (39.5,4.27) (39.75,4.09) (40,4.57)}
\def\interfaced{(0,31.68) (0.25,31.96) (0.5,32.46) (0.75,33.00) (1,33.43) (1.25,33.48) (1.5,33.13) (1.75,32.61) (2,32.25) (2.25,31.86) (2.5,31.19) (2.75,30.55) (3,30.17) (3.25,29.99) (3.5,29.82) (3.75,30.41) (4,31.13) (4.25,31.34) (4.5,31.52) (4.75,31.80) (5,31.58) (5.25,31.05) (5.5,30.68) (5.75,30.14) (6,29.24) (6.25,28.53) (6.5,28.14) (6.75,27.87) (7,28.50) (7.25,29.50) (7.5,30.02) (7.75,30.07) (8,29.92) (8.25,29.49) (8.5,28.85) (8.75,28.79) (9,29.09) (9.25,29.09) (9.5,28.49) (9.75,28.02) (10,27.84) (10.25,27.78) (10.5,27.80) (10.75,27.83) (11,27.79) (11.25,27.08) (11.5,26.16) (11.75,25.75) (12,26.10) (12.25,26.48) (12.5,26.57) (12.75,26.97) (13,27.10) (13.25,26.61) (13.5,26.25) (13.75,26.07) (14,25.88) (14.25,25.70) (14.5,25.82) (14.75,26.12) (15,26.18) (15.25,26.17) (15.5,25.82) (15.75,25.34) (16,24.94) (16.25,24.77) (16.5,24.92) (16.75,25.15) (17,25.59) (17.25,25.95) (17.5,25.95) (17.75,25.90) (18,25.90) (18.25,25.72) (18.5,25.29) (18.75,24.83) (19,24.17) (19.25,23.03) (19.5,22.03) (19.75,21.63) (20,21.77) (20.25,22.54) (20.5,23.80) (20.75,24.82) (21,24.96) (21.25,24.37) (21.5,23.66) (21.75,23.00) (22,22.77) (22.25,23.09) (22.5,23.64) (22.75,24.24) (23,24.41) (23.25,24.17) (23.5,23.99) (23.75,24.14) (24,24.29) (24.25,24.07) (24.5,23.85) (24.75,23.53) (25,23.04) (25.25,22.77) (25.5,22.75) (25.75,22.91) (26,23.11) (26.25,22.80) (26.5,21.88) (26.75,21.13) (27,21.00) (27.25,21.33) (27.5,21.65) (27.75,22.07) (28,22.38) (28.25,22.10) (28.5,21.55) (28.75,21.07) (29,20.85) (29.25,20.57) (29.5,20.03) (29.75,19.47) (30,19.08) (30.25,19.05) (30.5,19.22) (30.75,19.33) (31,19.65) (31.25,20.00) (31.5,20.23) (31.75,20.37) (32,20.40) (32.25,20.19) (32.5,19.73) (32.75,19.30) (33,18.69) (33.25,18.19) (33.5,18.25) (33.75,18.61) (34,18.83) (34.25,19.25) (34.5,19.92) (34.75,20.28) (35,20.04) (35.25,19.95) (35.5,20.31) (35.75,20.77) (36,21.14) (36.25,21.34) (36.5,21.49) (36.75,21.00) (37,20.46) (37.25,20.46) (37.5,21.06) (37.75,21.96) (38,22.73) (38.25,23.37) (38.5,23.47) (38.75,22.95) (39,22.33) (39.25,21.91) (39.5,21.92) (39.75,21.87) (40,21.82)}
\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[name=medium, width=8.6cm, height=6.6cm, xlabel={time}, ylabel={position}, xmin=0, xmax=16.5, ymin=-5.875, ymax=5.875, enlargelimits=false, axis on top, xtick={0,4,8,12,16}, ytick={-4,-2,0,2,4}, tick align=outside, tick pos=left, colormap={gray}{gray(0cm)=(1); gray(1cm)=(0.45)}, point meta min=-3, point meta max=2.6, font=\small, legend style={at={(0.5,1.03)}, anchor=south, legend columns=3, draw=none, font=\footnotesize}]
\addplot[matrix plot*, mesh/cols=47, point meta=explicit, forget plot] coordinates {\mediumcells};
\addplot[white, line width=3pt, forget plot] coordinates {\pathbest};
\addplot[white, line width=2.6pt, forget plot] coordinates {\pathgreedy};
\addplot[black, line width=1pt, densely dotted] coordinates {\pathstraight};
\addplot[seriesone, line width=1.7pt] coordinates {\pathbest};
\addplot[seriestwo!85!black, line width=1.1pt, dash pattern=on 4pt off 2pt] coordinates {\pathgreedy};
\legend{straight, best balance, greedy}
\end{axis}
\begin{axis}[at={(medium.outer east)}, anchor=outer west, xshift=2mm, width=7.4cm, height=6.6cm, xlabel={position $x$}, ylabel={height $h(t,x)$}, xmin=0, xmax=48, ymin=-4, ymax=36, xtick={0,10,20,30,40}, tick align=outside, tick pos=left, font=\small]
\addplot[black!45, line width=.8pt] coordinates {\interfacea};
\addplot[black!65, line width=.8pt] coordinates {\interfaceb};
\addplot[black!80, line width=.8pt] coordinates {\interfacec};
\addplot[seriesone, line width=1.1pt] coordinates {\interfaced};
\node[font=\footnotesize, anchor=west, inner sep=1pt] at (axis cs:40.2,-1.6) {$t=1$};
\node[font=\footnotesize, anchor=west, inner sep=1pt] at (axis cs:40.2,2) {$4$};
\node[font=\footnotesize, anchor=west, inner sep=1pt] at (axis cs:40.2,7) {$16$};
\node[font=\footnotesize, anchor=west, inner sep=1pt] at (axis cs:40.2,25) {$64$};
\end{axis}
\end{tikzpicture}
\caption{A simulated random medium and a growing interface. On the left, at each time $1,\dots,16$, a path receives the random energy at its position, and darker cells have a larger energy. The cost of a jump of length $r$ is $r^2/2$. The three paths start at $0$. The straight path has energy $-3.5$ and cost $0$. The path that maximizes the energy minus the cost has energy $17.7$ and cost $2.8$. The path that goes at each time to the largest energy at distance at most $3$ has energy $26.0$, but its cost is $30.6$. At temperature $1$, the density of the polymer at a path is proportional to the exponential of the energy minus the cost. On the right, the height $h(t,\cdot)$ is the free energy at temperature $1$ of the paths that end at $x$ with a free starting point, for another medium with the same distribution and four times. The model is that of Example~\ref{ex:kicks} on a grid of spacing $\frac14$.}\label{fig:intro}
\end{figure}

When the disorder is independent across time slices, the free energy $A_t$ over time horizon $t$ grows linearly with $t$, and quantifying the typical scale of its fluctuations around its deterministic growth rate is a central problem in probability and statistical mechanics. Under the Cole--Hopf transformation, the free energy coincides with the height function of the Kardar--Parisi--Zhang (KPZ) equation~\cite{KardarParisiZhang1986}. In spatial dimension $d=1$, KPZ universality predicts variance of order $t^{2/3}$, a scaling established rigorously for models admitting an explicit stationary measure~\cite{BalazsQuastelSeppalainen2011,Seppalainen2012,KolodziejekSorensenZeng2026}. In dimensions $d\ge2$ at strong disorder, even the value of the fluctuation exponent remains open; see~\cite{LapasGomesOliveira2026} for a recent discussion.

Outside integrable settings, standard concentration inequalities yield only the diffusive bound $\Var A_t\le Ct$. Until recently, the best general bound improved upon linear growth by a logarithmic factor: mirroring the $t/\log t$ variance bound of Benjamini, Kalai, and Schramm~\cite{BenjaminiKalaiSchramm2003} in first-passage percolation, Alexander and Zygouras~\cite{AlexanderZygouras2013} established subgaussian concentration on the scale $(t/\log t)^{1/2}$ for lattice directed polymers in every dimension. For a Brownian polymer in a Gaussian environment that is white in time and smooth in space, and hence for the KPZ equation with such a noise, Gu and Komorowski~\cite{GuKomorowski2022} proved that the variance is at most $Ct/\log t$ in every dimension. In a related direction, Chatterjee~\cite{Chatterjee2023} connected sublinear variance to surface roughness. In rotationally invariant first-passage percolation, Basu, Sidoravicius, and Sly~\cite{BasuSidoraviciusSly2026} proved a power-law variance bound $t^{1-\eps}$ in the plane, and Armstrong and Bou-Rabee~\cite{ArmstrongBouRabee2026} introduced a multiscale induction that gives such a bound in every dimension $d\ge2$.

In this article we prove two groups of bounds. The first one concerns dimension one. For the KPZ equation driven by a Gaussian noise that is white in time and smooth in space, with flat initial condition, Theorem~\ref{thm:one} gives
\[
c\,t^{2/5}\le\Var h(t,x)\le t^{2/3}e^{C\sqrt{\log t}},\qquad t\ge2,
\]
where the lower bound holds if the space integral of the correlation function of the noise is not zero. Theorem~\ref{thm:initial} extends the upper bound to every initial condition of at most linear growth, and Theorem~\ref{thm:kickone} extends both bounds to Gaussian random kicks. The second group concerns every dimension. It contains a power-law fluctuation bound
\[
\Var A_t\le Ct^{1-\eps},\qquad t\ge1,
\]
together with matching exponential tail concentration and an improved transverse-displacement bound of order $t^{3/4-\eps/4}$, for a general class of continuous-space directed polymers in every dimension $d\ge1$ and at arbitrary disorder strength. The main hypothesis is the invariance in distribution of the random energy under affine space-time shears. In continuous-space directed models, this invariance plays the role that rotational invariance plays in first-passage percolation: tilting a Brownian bridge by an affine slope incurs an exact quadratic Cameron--Martin--Girsanov cost, so that the free energy has the same parabolic dependence on the slope in every direction. Table~\ref{tab:known} compares the results with the previous ones.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{6.2cm}>{\raggedright\arraybackslash}p{4.0cm}@{}}
\toprule
Result & Model & Variance of the free energy\\
\midrule
Bal\'azs et al.~\cite{BalazsQuastelSeppalainen2011} & KPZ equation, $d=1$, noise white in space, stationary measure & of order $t^{2/3}$\\
Alexander and Zygouras~\cite{AlexanderZygouras2013} & lattice polymers, every $d$ & at most $Ct/\log t$\\
Gu and Komorowski~\cite{GuKomorowski2022} & Gaussian environment white in time and smooth in space, KPZ equation, every $d$ & at most $Ct/\log t$\\
Basu et al.~\cite{BasuSidoraviciusSly2026} & rotationally invariant first-passage percolation, $d=2$ & at most $Ct^{1-\eps}$\\
Armstrong and Bou-Rabee~\cite{ArmstrongBouRabee2026} & rotationally invariant first-passage percolation, $d\ge2$ & at most $Ct^{1-\eps}$\\
Comets and Yoshida~\cite{CometsYoshida2004b} & Poisson environment, $d=1$ & at least $c\,t^{1/4-\delta}$\\
\midrule
Theorems~\ref{thm:one} and~\ref{thm:initial} & KPZ equation, $d=1$, noise smooth in space & between $c\,t^{2/5}$ and $t^{2/3}e^{C\sqrt{\log t}}$\\
Theorem~\ref{thm:main} & shear-invariant polymers, every $d$ & at most $Ct^{1-\eps}$\\
\bottomrule
\end{tabular}
\caption{Known bounds and bounds of this article. In first-passage percolation, $t$ is the distance and the passage time replaces the free energy. The lower bound $c\,t^{2/5}$ is proved for the flat initial condition and for the point-to-point free energy, if $\int\varphi\ne0$.}\label{tab:known}
\end{table}

\subsection{The KPZ equation in dimension one}\label{sec:kpzone}

Let $\nu>0$, let $\varphi$ be a smooth function with compact support on $\R$, and let $\xi$ be a Gaussian white noise on $\R\times\R$. Let $h$ be the solution of the KPZ equation
\begin{equation}\label{eq:kpzone}
\partial_th=\frac\nu2\,\partial_x^2h+\frac12(\partial_xh)^2+\xi^\varphi,\qquad h(0,\cdot)=0,\qquad \xi^\varphi(t,x)\defeq\int_\R\varphi(x-z)\,\xi(t,dz),
\end{equation}
defined by the Cole--Hopf transformation (Example~\ref{ex:gauss}). The noise is white in time and smooth in space.

The height $h$ is the free energy of a directed polymer. Let $\br_a$ denote the expectation for a Brownian motion $\gamma$ on $[0,t]$ with $\gamma(0)=a$ and variance $\nu$ per unit time, and define the energy
\begin{equation}\label{eq:energyone}
H(\gamma)\defeq\int_{[0,t]\times\R}\varphi(\gamma(s)-z)\,\xi(ds,dz).
\end{equation}
By the Feynman--Kac formula and the invariance of $\xi$ under time reversal, the processes $h(t,\cdot)$ and $a\mapsto\nu\log\br_a[e^{H(\gamma)/\nu}]$ have the same distribution. The \emph{polymer started at $a$} is the random probability measure on paths whose density with respect to this Brownian motion is proportional to $e^{H(\gamma)/\nu}$. Its endpoint $\gamma(t)$ is free. We denote the expectation under this measure by $\pol\cdot_a$. Because of the time reversal, the point $x$ of $h(t,x)$ corresponds to the starting point $a$ of the paths.

\begin{mainresult}
\begin{theorem}\label{thm:one}
Let $d=1$, and let $h$ be the solution of~\eqref{eq:kpzone}. There exists $C<+\infty$, depending only on $\nu$ and $\varphi$, such that the following holds for all $t\ge2$.
\begin{enumerate}
\item[(i)] For all $p\ge1$ and $x\in\R$,
\[
\EE\big[\abs{h(t,x)-\EE[h(t,x)]}^p\big]^{1/p}\le t^{1/3}\,e^{C\sqrt{\log t}+Cp}.
\]
In particular, $\Var h(t,x)\le t^{2/3}\,e^{C\sqrt{\log t}}$.
\item[(ii)] For all $p\ge1$ and $x,y\in\R$ with $\abs{x-y}\le t$,
\[
\EE\big[\abs{h(t,x)-h(t,y)}^p\big]^{1/p}\le e^{C\sqrt{\log t}+Cp}\,\abs{x-y}^{1/2}.
\]
\item[(iii)] For all $r\ge1$,
\[
\EE\big[\bigpol{\one_{\{\max_{0\le s\le t}\abs{\gamma(s)}>r\,t^{2/3}e^{C\sqrt{\log t}}\}}}_0\big]\le C\,e^{-(\log r)^2/C}.
\]
\item[(iv)] If $\int_\R\varphi(z)\,dz\neq0$, then $\Var h(t,x)\ge c\,t^{2/5}$ for all $x\in\R$, where $c>0$ depends only on $\nu$ and $\varphi$.
\end{enumerate}
\end{theorem}
\end{mainresult}

In~(iii), the brackets denote the expectation over the paths for a given noise, and $\EE$ is the expectation over the noise. The factor $e^{C\sqrt{\log t}}$ grows more slowly than every power of $t$. Hence $\Var h(t,x)\le C_\delta t^{2/3+\delta}$ for every $\delta>0$. The exponents $1/3$ for the fluctuations and $2/3$ for the transverse displacement are the ones predicted by KPZ universality. The exponent $2/5$ of the lower bound is smaller than the predicted one. The theorem describes the behavior for large $t$. The constant $C$ is not computed, and $t^{2/3}e^{C\sqrt{\log t}}$ is smaller than $t$ only if $\log t>9C^2$. This means $t>8.1\cdot10^3$ if $C=1$, and $t>4.3\cdot10^{15}$ if $C=2$. It is smaller than $t/\log t$ only for $t$ larger than about $10^{10.6}$ if $C=1$, and about $10^{25}$ if $C=2$. The factor $e^{Cp}$ in~(i) gives tails of the form $e^{-c(\log r)^2}$ for the fluctuations, as in~(iii). They are weaker than exponential tails.

The next theorem concerns other initial conditions. For $x,y\in\R$, let $A(0,x;t,y)$ be $\nu$ times the logarithm of the expectation of $e^{H(\gamma)/\nu}$ for a Brownian bridge $\gamma$ on $[0,t]$ from $x$ to $y$ with variance $\nu$ per unit time. This is the point-to-point free energy. Its distribution does not depend on $x$ and $y$, as recalled in~\eqref{eq:shear}. Set $A_t\defeq A(0,0;t,0)$, and let $g_s$ be the density of the normal distribution with mean $0$ and variance $s$.

\begin{mainresult}
\begin{theorem}\label{thm:initial}
Let $d=1$ and $t\ge2$.
\begin{enumerate}
\item[(i)] The statements of Theorem~\ref{thm:one} hold for $x\mapsto A(0,x;t,y)$ with $y\in\R$ fixed in place of $h(t,\cdot)$, and for the polymer with $\gamma(0)=\gamma(t)=0$ in~(iii).
\item[(ii)] Let $K\ge1$ and $x\in\R$, and let $h_0$ be a measurable function on $\R$ such that $\abs{h_0(y)-h_0(x)}\le K(1+\abs{y-x})$ for all $y\in\R$. Let $h$ be the solution of~\eqref{eq:kpzone} with $h(0,\cdot)=h_0$ in place of $h(0,\cdot)=0$. There exists $C<+\infty$, depending only on $\nu$, $\varphi$, and $K$, such that for all $p\ge1$,
\[
\EE\bigg[\Bigabs{h(t,x)-\EE[A_t]-\nu\log\int_\R g_{\nu t}(x-y)\,e^{h_0(y)/\nu}\,dy}^p\bigg]^{1/p}\le t^{1/3}\,e^{C\sqrt{\log t}+Cp}.
\]
In particular, $\Var h(t,x)\le t^{2/3}\,e^{C\sqrt{\log t}}$.
\end{enumerate}
\end{theorem}
\end{mainresult}

The function $\nu\log\int_\R g_{\nu t}(x-y)\,e^{h_0(y)/\nu}\,dy$ is the solution of~\eqref{eq:kpzone} without noise. Theorem~\ref{thm:initial}~(ii) thus states that the noise adds the deterministic term $\EE[A_t]$, which does not depend on $h_0$, and a fluctuation of order at most $t^{1/3}e^{C\sqrt{\log t}}$. Theorem~\ref{thm:kickone} below gives the corresponding statements for random kicks.

For a noise that is also white in space, Bal\'azs, Quastel, and Sepp\"al\"ainen~\cite{BalazsQuastelSeppalainen2011} proved that the variance is of order $t^{2/3}$ when the equation starts from its stationary measure, and Gu and Komorowski~\cite{GuKomorowski2023} gave a second proof. On a torus, Dunlap, Gu, and Komorowski~\cite{DunlapGuKomorowski2023} proved variance bounds of the expected order when the length of the torus is at most of order $t^{2/3}$. They state the extension to noises that are colored in space as a natural conjecture~\cite[Section~5.3]{DunlapGuKomorowski2023}. These proofs use the explicit stationary measure, which is a Brownian motion or a Brownian bridge. For the noise in~\eqref{eq:kpzone}, no explicit stationary measure is known, and the proofs of Theorems~\ref{thm:one} and~\ref{thm:initial} use none. For such a noise, the best general upper bound that we have found in the literature is $Ct/\log t$~\cite{GuKomorowski2022}. An AI-generated draft~\cite{KPZHistory2026}, which no person has verified and which calls itself incomplete, claims stronger bounds for this equation: a variance of order $t^{2/3}$ from above, and also from below for the flat initial condition. We do not use it.

For the lower bound, Comets and Yoshida~\cite{CometsYoshida2004b} proved that the variance of the free energy of a Brownian polymer in a Poisson environment in dimension one is at least $ct^{1/4-\delta}$ for every $\delta>0$. They also explained that the relations $2\chi\ge1-\zeta$ and $\chi\ge2\zeta-1$ between the exponent $\chi$ of the fluctuations and the exponent $\zeta$ of the transverse displacement lead to $\chi\ge1/5$ at a heuristic level~\cite[Remark~3.2.2]{CometsYoshida2004b}. The proof of Theorem~\ref{thm:one}~(iv) follows this argument. The invariance of the noise under shears makes the second relation rigorous at every fixed time $t$.

Figure~\ref{fig:bounds} compares the orders of the known bounds with simulated values. The factor $e^{C\sqrt{\log t}}$ is important at moderate times. For $C=1$, the bound of Theorem~\ref{thm:one} becomes smaller than the order $t/\log t$ only at the crossing on the right of the figure. Theorems~\ref{thm:one} and~\ref{thm:initial} are proved in Section~\ref{sec:one}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[illustration, width=11.4cm, height=7.4cm, xmode=log, ymode=log, log basis x=10, log basis y=10, xlabel={time $t$}, ylabel={$\Var h(t,0)/t$}, xmin=0.8, xmax=1e15, ymin=4e-4, ymax=1.6, xtick={1,1e3,1e6,1e9,1e12,1e15}, xticklabels={$1$,$10^3$,$10^6$,$10^9$,$10^{12}$,$10^{15}$}, ytick={0.001,0.01,0.1,1}, yticklabels={$0.001$,$0.01$,$0.1$,$1$}, legend style={at={(1.03,0.5)}, anchor=west}]
\addplot[black!75, series] coordinates {(1,0.6017) (1e15,0.6017)};
\addplot[seriestwo, series, dash pattern=on 6pt off 3pt] coordinates {(3,0.55375) (5.238,0.36738) (9.146,0.27487) (15.97,0.21957) (27.88,0.18280) (48.68,0.15658) (85,0.13694) (148.4,0.12167) (259.1,0.10947) (452.4,0.09949) (790,0.09118) (1379,0.08415) (2408,0.07813) (4205,0.07291) (7342,0.06834) (1.282e+04,0.06432) (2.238e+04,0.06074) (3.908e+04,0.05754) (6.823e+04,0.05466) (1.191e+05,0.05205) (2.08e+05,0.04968) (3.632e+05,0.04752) (6.341e+05,0.04554) (1.107e+06,0.04371) (1.933e+06,0.04203) (3.375e+06,0.04047) (5.893e+06,0.03902) (1.029e+07,0.03768) (1.797e+07,0.03642) (3.137e+07,0.03524) (5.477e+07,0.03414) (9.563e+07,0.03311) (1.67e+08,0.03213) (2.915e+08,0.03121) (5.09e+08,0.03034) (8.888e+08,0.02952) (1.552e+09,0.02875) (2.71e+09,0.02801) (4.731e+09,0.02731) (8.26e+09,0.02664) (1.442e+10,0.02601) (2.518e+10,0.02540) (4.397e+10,0.02482) (7.677e+10,0.02427) (1.34e+11,0.02374) (2.34e+11,0.02324) (4.086e+11,0.02275) (7.135e+11,0.02229) (1.246e+12,0.02184) (2.175e+12,0.02141) (3.798e+12,0.02100) (6.631e+12,0.02061) (1.158e+13,0.02022) (2.021e+13,0.01986) (3.529e+13,0.01950) (6.163e+13,0.01916) (1.076e+14,0.01883) (1.879e+14,0.01851) (3.28e+14,0.01820) (5.727e+14,0.01790) (1e+15,0.01761)};
\addplot[seriesone, series, line width=1.7pt] coordinates {(1,0.60170) (1.778,1.06060) (3.162,1.19868) (5.623,1.25921) (10,1.27367) (17.78,1.25750) (31.62,1.22039) (56.23,1.16906) (100,1.10839) (177.8,1.04207) (316.2,0.97282) (562.3,0.90273) (1000,0.83333) (1778,0.76576) (3162,0.70082) (5623,0.63907) (1e+04,0.58085) (1.778e+04,0.52638) (3.162e+04,0.47572) (5.623e+04,0.42887) (1e+05,0.38575) (1.778e+05,0.34623) (3.162e+05,0.31014) (5.623e+05,0.27731) (1e+06,0.24752) (1.778e+06,0.22058) (3.162e+06,0.19628) (5.623e+06,0.17440) (1e+07,0.15475) (1.778e+07,0.13714) (3.162e+07,0.12138) (5.623e+07,0.10731) (1e+08,0.09477) (1.778e+08,0.08361) (3.162e+08,0.07368) (5.623e+08,0.06488) (1e+09,0.05707) (1.778e+09,0.05016) (3.162e+09,0.04405) (5.623e+09,0.03865) (1e+10,0.03389) (1.778e+10,0.02969) (3.162e+10,0.02599) (5.623e+10,0.02274) (1e+11,0.01988) (1.778e+11,0.01737) (3.162e+11,0.01517) (5.623e+11,0.01323) (1e+12,0.01154) (1.778e+12,0.01006) (3.162e+12,0.00876) (5.623e+12,0.00763) (1e+13,0.00664) (1.778e+13,0.00577) (3.162e+13,0.00502) (5.623e+13,0.00436) (1e+14,0.00379) (1.778e+14,0.00329) (3.162e+14,0.00285) (5.623e+14,0.00248) (1e+15,0.00215)};
\addplot[seriesone, series, line width=.9pt, dash pattern=on 1.5pt off 1.5pt] coordinates {(1,0.6017) (1e15,6.017e-6)};
\addplot[only marks, mark=*, mark size=1.7pt, mark options={fill=white, draw=black, line width=.6pt}, error bars/.cd, y dir=both, y explicit, error bar style={line width=.5pt}, error mark options={rotate=90, mark size=1.4pt, line width=.5pt}] coordinates {(1,0.6017) +- (0,0.0103) (2,0.4682) +- (0,0.0078) (3,0.3975) +- (0,0.0069) (4,0.3619) +- (0,0.0075) (6,0.3064) +- (0,0.0065) (8,0.2782) +- (0,0.0078) (11,0.2470) +- (0,0.0069) (16,0.2194) +- (0,0.0065) (23,0.1876) +- (0,0.0068) (32,0.1659) +- (0,0.0060) (45,0.1443) +- (0,0.0059) (64,0.1235) +- (0,0.0054) (91,0.1077) +- (0,0.0058) (128,0.0979) +- (0,0.0058) (181,0.0855) +- (0,0.0055) (256,0.0795) +- (0,0.0052) (362,0.0702) +- (0,0.0051) (512,0.0606) +- (0,0.0059) (724,0.0593) +- (0,0.0075) (1024,0.0508) +- (0,0.0066)};
\addplot[black!75, series, dotted] coordinates {(1,0.6017) (1e15,6.017e-10)};
\legend{{order $t$}, {order $t/\log t$}, {$t^{2/3}e^{C\sqrt{\log t}}$, $C=1$}, {order $t^{2/3}$}, {simulation}, {order $t^{2/5}$}}
\end{axis}
\end{tikzpicture}
\caption{Variance of the KPZ height in dimension one, divided by $t$. The circles are simulated values for~\eqref{eq:kpzone} with $\nu=1$ and $\varphi(x)$ proportional to $\exp(-1/(1-x^2))$ on $\mathopen]-1,1[$, normalized by $\int\varphi^2=1$. The simulation uses $48$ independent copies on a circle of length $1024$, and the bars show two standard errors. The gray line, the dashed line, and the thick line show upper bounds: $t$ (Gaussian concentration), $t/\log t$ (\cite{GuKomorowski2022}), and $t^{2/3}e^{C\sqrt{\log t}}$ (Theorem~\ref{thm:one}) for the illustrative value $C=1$. The thin line shows the predicted order $t^{2/3}$. Each upper line carries the smallest constant for which it lies above the simulated values. The dotted line shows the order $t^{2/5}$ of the lower bound in Theorem~\ref{thm:one}, with the largest constant for which it lies below the simulated values. The constants of the theorems are not computed.}\label{fig:bounds}
\end{figure}

\subsection{Directed polymers and main results}\label{sec:model}

Fix an integer dimension $d\ge1$ and a temperature parameter $\nu\in\mathopen]0,1]$. Let $\xi$ be a Gaussian white noise or a homogeneous Poisson point process on $\R\times\R^d$, or a finite collection of independent processes of these types. For each $i\in\Z$, let $H_i(\gamma)$ be a real random variable that is a jointly measurable function of a continuous path $\gamma:[i-1,i]\to\R^d$ and of the restriction of $\xi$ to $[i-1,i]\times\R^d$. The parameter $\nu$ represents temperature and $H_i(\gamma)$ the (negative) energy accumulated on $[i-1,i]$; we write $H_i(\gamma)$ also for paths defined on larger intervals, meaning the functional evaluated on the restriction $\gamma|_{[i-1,i]}$.

For real $s<t$ and $x,y\in\R^d$, let $\br_{s,x}^{t,y}$ denote expectation with respect to the Brownian bridge $\gamma:[s,t]\to\R^d$ from $\gamma(s)=x$ to $\gamma(t)=y$ with variance $\nu$ per unit time, that is, the linear interpolation from $x$ to $y$ plus $\nu^{1/2}$ times a standard Brownian bridge on $[s,t]$. The one-step point-to-point free energy is
\begin{equation}\label{eq:Ai}
A_i(x,y)\defeq\nu\log\br_{i-1,x}^{i,y}\big[e^{H_i(\gamma)/\nu}\big].
\end{equation}

\begin{assumption}\label{ass}
\begin{enumerate}
\item[(1)] \emph{Stationarity in time.} The distribution of $H_i$, viewed as a random functional of the path, does not depend on $i$ up to time translation.
\item[(2)] \emph{Locality.} $H_i(\gamma)$ depends only on the restriction of $\xi$ to points $(\tau,x)$ with $\tau\in[i-1,i]$ such that $x$ lies at distance at most $1$ from the trace $\gamma([i-1,i])$.
\item[(3)] \emph{Invariance under shears.} For every affine map $\alpha:[i-1,i]\to\R^d$, the random functionals $\gamma\mapsto H_i(\gamma+\alpha)$ and $\gamma\mapsto H_i(\gamma)$ have the same distribution. Moreover, if $\alpha$ is constant, then $H_i(\gamma+\alpha)$ coincides with $H_i(\gamma)$ evaluated in the environment $\xi$ translated in space by $-\alpha$.
\item[(4)] \emph{Moments.} The functions $A_i$ are finite and continuous on $\R^d\times\R^d$, and there exists a constant $B<+\infty$ such that
\[
\EE\Big[\exp\Big(\sup_{x,y\in[0,1]^d}\max\Big\{-A_1(x,y),\ \frac\nu2\log\br_{0,x}^{1,y}\big[e^{2H_1(\gamma)/\nu}\big],\ 0\Big\}\Big)\Big]\le B .
\]
\end{enumerate}
\end{assumption}

When $\xi$ is white noise, $H_i(\gamma)$ is defined for each deterministic path up to a null set; the identities in~(2) and~(3) hold almost surely for each fixed path, and hence by Fubini's theorem almost surely for almost every realization of the Brownian bridge, which is all we require. Let $g_s$ denote the centered Gaussian density on $\R^d$ with covariance $s$ times the identity, $g_s(x)=(2\pi s)^{-d/2}\exp(-\abs x^2/(2s))$.

\begin{definition}[Free energies and polymer Gibbs measure]\label{def:free_energy}
For integers $s<t$ and $x,y\in\R^d$, the additive path energy and the point-to-point free energy from $(s,x)$ to $(t,y)$ are defined by
\begin{equation}\label{eq:A}
H_{s,t}(\gamma)\defeq\sum_{i=s+1}^tH_i(\gamma),\qquad A(s,x;t,y)\defeq\nu\log\br_{s,x}^{t,y}\big[e^{H_{s,t}(\gamma)/\nu}\big],\qquad A_t\defeq A(0,0;t,0).
\end{equation}
The free energy with flat initial condition is
\begin{equation}\label{eq:flat}
A^{\mathrm{flat}}_t\defeq\nu\log\int_{\R^d}g_{\nu t}(x)\,e^{A(0,x;t,0)/\nu}\,dx .
\end{equation}
The \emph{polymer Gibbs measure} from $(s,x)$ to $(t,y)$ is the probability measure on continuous paths $\gamma:[s,t]\to\R^d$ whose density with respect to the Brownian bridge distribution $\br_{s,x}^{t,y}$ is proportional to $e^{H_{s,t}(\gamma)/\nu}$. We denote expectation under the polymer measure from $(0,0)$ to $(t,0)$ by $\pol{\cdot}$.
\end{definition}

Two immediate consequences of Assumption~\ref{ass} underpin the statements below. First, applying Assumption~\ref{ass}~(3) on each unit slice to the affine function $\alpha:[s,t]\to\R^d$ satisfying $\alpha(s)=a$ and $\alpha(t)=b$ yields exact distributional shear invariance of the free-energy field:
\begin{equation}\label{eq:shear}
\big(A(s,x+a;t,y+b)\big)_{x,y\in\R^d}\ \text{has the same distribution as}\ \big(A(s,x;t,y)\big)_{x,y\in\R^d}\quad\text{for all }a,b\in\R^d .
\end{equation}
In particular, the distribution of $A(s,x;t,y)$ depends only on $t-s$. Second, conditioning the Brownian bridge from $(0,0)$ to $(s+t,0)$ on its position $\gamma(s)$ and applying Jensen's inequality together with~\eqref{eq:shear} shows that the sequence $t\mapsto\EE[A_t]$ is superadditive: $\EE[A_{s+t}]\ge\EE[A_s]+\EE[A_t]$ for all integers $s,t\ge1$ (verified in~\eqref{eq:superadd}). Combined with the linear a priori bound $\abs{\EE[A_t]}\le Ct$ established in Lemma~\ref{lem:crude}, Fekete's lemma guarantees that the asymptotic growth rate exists and is finite.

\begin{definition}[Limiting free-energy density]\label{def:lambda}
Under Assumption~\ref{ass}, the \emph{limiting free-energy density} is
\[
\lambda\defeq\lim_{t\to+\infty}\frac{\EE[A_t]}t=\sup_{t\ge1}\frac{\EE[A_t]}t\in\R .
\]
In particular, $\EE[A(0,x;t,y)]=\EE[A_t]\le\lambda t$ for all integers $t\ge1$ and all $x,y\in\R^d$.
\end{definition}

The next result establishes, in every dimension, subdiffusive exponential concentration of the point-to-point free energy around $\lambda t$ with a power-law improvement over the diffusive scale $t^{1/2}$.

\begin{mainresult}
\begin{theorem}\label{thm:main}
Suppose that Assumption~\ref{ass} holds. There exist $\eps\in\mathopen]0,1[$ and $C<+\infty$, depending only on $d$ and $B$, such that for all integers $t\ge1$ and all $x,y\in\R^d$,
\begin{equation}\label{eq:main}
\EE\bigg[\exp\bigg(\frac{\abs{A(0,x;t,y)-\lambda t}}{C\,t^{(1-\eps)/2}}\bigg)\bigg]\le2 .
\end{equation}
In particular, $\Var A(0,x;t,y)\le2C^2t^{1-\eps}$ and $0\le\lambda t-\EE[A(0,x;t,y)]\le Ct^{(1-\eps)/2}$.
\end{theorem}
\end{mainresult}

The proof gives $\eps>0$ but no usable numerical value. The theorem thus shows that the variance is smaller than $t$ by a power of $t$, and it does not identify this power. The variance and mean-gap estimates follow from~\eqref{eq:main} by the bound $e^x\ge1+x+x^2/2$ for $x\ge0$ and the inequality $\EE[A(0,x;t,y)]\le\lambda t$. The next theorem extends the exponential concentration to the flat initial condition~\eqref{eq:flat} and deduces a matching power-law improvement over the $3/4$ upper bound for the transverse wandering of the polymer.

\begin{mainresult}
\begin{theorem}\label{thm:conseq}
Under Assumption~\ref{ass}, there exists a constant $C<+\infty$, depending only on $d$ and $B$, such that with the exponent $\eps$ of Theorem~\ref{thm:main} and $\lambda$ from Definition~\ref{def:lambda}, for all integers $t\ge1$,
\[
\EE\bigg[\exp\bigg(\frac{\abs{A^{\mathrm{flat}}_t-\lambda t}}{C\,t^{(1-\eps)/2}}\bigg)\bigg]\le2\qquad\text{and}\qquad\EE\Big[\Bigpol{\max_{0\le\tau\le t}\abs{\gamma(\tau)}^2}\Big]\le C\,t^{(3-\eps)/2}.
\]
\end{theorem}
\end{mainresult}

\begin{remark}[Disorder regimes and the exponent $\eps$]\label{rem:regimes}
The second inequality of Theorem~\ref{thm:conseq} shows that the transverse displacement of the polymer is of order at most $t^{3/4-\eps/4}$. In dimension $d\ge3$ and weak disorder, the fluctuations of the free-endpoint free energy already remain bounded as $t\to+\infty$~\cite{CometsYoshida2004,Comets2017,MagnenUnterberger2018}, so Theorems~\ref{thm:main} and~\ref{thm:conseq} are non-optimal in that regime. They are of interest in the strong-disorder regime, which for lattice polymers contains all $d\in\{1,2\}$ and sufficiently strong disorder in every $d\ge3$~\cite{Comets2017}. As in~\cite{ArmstrongBouRabee2026}, the multiscale induction yields a strictly positive $\eps$ depending only on $d$ and $B$, but does not provide a practically useful quantitative value of $\eps$. For a Gaussian environment in dimension one, Theorems~\ref{thm:one}, \ref{thm:initial}, and~\ref{thm:kickone} give explicit exponents.
\end{remark}

\subsection{Models covered: KPZ, Poisson polymers, and zero temperature}\label{sec:examples}

We next describe three concrete families of continuous-space directed models that satisfy Assumption~\ref{ass}.

\begin{example}[Gaussian environment and the KPZ equation]\label{ex:gauss}
Let $\xi$ be a space-time Gaussian white noise, let $\varphi$ be a smooth function supported in the closed unit ball of $\R^d$, and define
\begin{equation}\label{eq:gauss}
H_i(\gamma)=\int_{[i-1,i]\times\R^d}\varphi(\gamma(\tau)-z)\,\xi(d\tau,dz).
\end{equation}
Parts~(1) and~(2) of Assumption~\ref{ass} are immediate, and~(3) holds because the shear $(\tau,z)\mapsto(\tau,z-\alpha(\tau))$ preserves Lebesgue measure on $[i-1,i]\times\R^d$. To verify~(4), let $\gamma^\circ$ be a Brownian bridge from $(0,0)$ to $(1,0)$, and let $S(\gamma^\circ)$ denote the supremum of $\abs{H_1(\gamma)}$ over all shifted paths $\gamma(\tau)=x+\tau(y-x)+\gamma^\circ(\tau)$ with $x,y\in[0,1]^d$. For fixed $\gamma^\circ$, this is the supremum of a centered Gaussian process on $[0,1]^d\times[0,1]^d$ with pointwise variance $\norm\varphi_2^2$ and increments of standard deviation at most $\norm{\nabla\varphi}_2(\abs{x-x'}+\abs{y-y'})$. Consequently, $\EE[e^{qS(\gamma^\circ)}]\le C(q)$ for every $q>0$, uniformly in $\gamma^\circ$. By Jensen's inequality, the supremum in Assumption~\ref{ass}~(4) is bounded above by $\br_{0,0}^{1,0}[S]+\frac\nu2\log\br_{0,0}^{1,0}[e^{2S/\nu}]$, so the Cauchy--Schwarz and Jensen inequalities yield~(4) with a constant $B$ depending on $d$, $\varphi$, and $\nu$. Continuity of $A_i$ follows by dominated convergence.

Consider now the solution $h$ of the KPZ equation with spatially smoothed white noise,
\begin{equation}\label{eq:kpz}
\partial_th=\frac\nu2\Delta h+\frac12\abs{\nabla h}^2+\xi^\varphi,\qquad h(0,\cdot)=0,\qquad\xi^\varphi(t,x)\defeq\int_{\R^d}\varphi(x-z)\,\xi(t,dz),
\end{equation}
defined through the Cole--Hopf transformation $h=\nu\log u$, where $u$ solves the Stratonovich stochastic heat equation $\partial_tu=\frac\nu2\Delta u+\frac1\nu u\,\xi^\varphi$. No renormalization counterterm is needed because $\xi^\varphi$ is smooth in space, and the Feynman--Kac representation gives $h(t,0)=A_t^{\mathrm{flat}}$.
\end{example}

\begin{corollary}\label{cor:kpz}
Let $d\ge1$, $\nu>0$, let $\varphi$ be a smooth compactly supported function on $\R^d$, and let $h$ be the solution of~\eqref{eq:kpz}. There exist $\eps\in\mathopen]0,1[$, $C<+\infty$, and $\lambda\in\R$ such that
\[
\EE\bigg[\exp\bigg(\frac{\abs{h(t,x)-\lambda t}}{C\,t^{(1-\eps)/2}}\bigg)\bigg]\le2\qquad\text{for all integers }t\ge1\text{ and all }x\in\R^d.
\]
In particular, $\Var h(t,x)\le2C^2t^{1-\eps}$.
\end{corollary}

When $\nu\le1$ and $\varphi$ is supported in the unit ball, Corollary~\ref{cor:kpz} is an immediate consequence of Theorem~\ref{thm:conseq} and spatial stationarity. The general case reduces to this one by rescaling $h'(t,x)=r^{-2}h(t,rx)$ for a sufficiently large $r>0$, which solves~\eqref{eq:kpz} with viscosity $\nu/r^2$ in place of $\nu$ and a smooth-in-space, white-in-time noise whose spatial correlation range is divided by $r$. The restriction to integer times comes from the decomposition into time steps of length $1$. In dimension one, Theorem~\ref{thm:one} gives the exponent $1/3$ up to the factor $e^{C\sqrt{\log t}}$ for all moments, while Corollary~\ref{cor:kpz} controls an exponential moment.

\begin{example}[Poisson environment]\label{ex:poisson}
Let $\xi$ be a homogeneous Poisson point process on $\R\times\R^d$, let $\varphi$ be a continuous function supported in the closed unit ball, and let $H_i(\gamma)$ be the sum of $\varphi(\gamma(\tau)-z)$ over all points $(\tau,z)$ of $\xi$ with $\tau\in\mathopen]i-1,i]$. This is a smoothed version of the Brownian polymer in a Poisson environment studied by Comets and Yoshida~\cite{CometsYoshida2004}. For any bridge $\gamma^\circ$ from $(0,0)$ to $(1,0)$, the supremum $S(\gamma^\circ)$ defined as in Example~\ref{ex:gauss} is at most $\norm\varphi_\infty$ times the number of Poisson points $(\tau,z)$ with $\tau\in\mathopen]0,1]$ and $\abs{z-\gamma^\circ(\tau)}\le1+2\sqrt d$. This number is a Poisson variable whose parameter is the volume of a ball of radius $1+2\sqrt d$, for every $\gamma^\circ$. Assumption~\ref{ass} therefore holds as in Example~\ref{ex:gauss}.
\end{example}

\begin{example}[Random kicks and zero temperature]\label{ex:kicks}
Let $\omega_i$, $i\in\Z$, be continuous random fields on $\R^d$ such that $\omega_i(x)$ is a measurable function of the restriction of $\xi$ to $[i-1,i]\times\{z:\abs{z-x}\le1\}$ commuting with space-time translations. Taking $H_i(\gamma)=\omega_i(\gamma(i))$ yields the discrete-time directed polymer with Gaussian increments
\[
A(0,x;t,y)=\nu\log\br_{0,x}^{t,y}\Big[\exp\Big(\frac1\nu\sum_{i=1}^t\omega_i(\gamma(i))\Big)\Big],
\]
studied in~\cite{Mejane2004,BakhtinLi2019}, whose spatial gradient in $y$ relates to the Burgers equation with random kicks. Assumption~\ref{ass}~(3) holds because the fields $\omega_i$ are stationary and independent across $i$. Moreover, since $A_i(x,y)=\omega_i(y)$, Assumption~\ref{ass}~(4) holds with
\begin{equation}\label{eq:kick}
B=\EE\Big[\exp\Big(\sup_{x\in[0,1]^d}\abs{\omega_1(x)}\Big)\Big],
\end{equation}
whenever this expectation is finite. This constant $B$ does not depend on $\nu\in\mathopen]0,1]$, which allows us to pass to the zero-temperature limit $\nu\to0$.
\end{example}

In dimension one, Theorem~\ref{thm:one} extends to Gaussian kicks at a fixed temperature.

\begin{mainresult}
\begin{theorem}\label{thm:kickone}
Let $d=1$ and $\nu>0$. Let $\varphi$ be a smooth function with compact support on $\R$, and let $\omega_i(x)\defeq\int_\R\varphi(x-z)\,\zeta_i(dz)$, where $\zeta_i$, $i\in\Z$, are independent Gaussian white noises on $\R$. For integers $t\ge2$, the statements~(i), (iii), and~(iv) of Theorem~\ref{thm:one} hold for the free energies $A(0,x;t,y)$ and $A_t^{\mathrm{flat}}$ of Example~\ref{ex:kicks} and for the corresponding polymers started at $0$. The statement~(ii) holds for $x\mapsto A(0,x;t,y)$ with $y\in\R$ fixed.
\end{theorem}
\end{mainresult}

The constants of Theorem~\ref{thm:kickone} depend on $\nu$, and the theorem says nothing about the limit $\nu\to0$. In every dimension, the constant in~\eqref{eq:kick} gives a bound at zero temperature.

\begin{corollary}\label{cor:zero}
Suppose that~\eqref{eq:kick} is finite, and define the zero-temperature free energy
\[
A^0_t\defeq\sup\Big\{\sum_{i=1}^t\omega_i(z_i)-\frac12\sum_{i=1}^t\abs{z_i-z_{i-1}}^2:\ z_1,\dots,z_{t-1}\in\R^d,\ z_0=z_t=0\Big\}.
\]
Then there is $\lambda_0\in\R$ such that~\eqref{eq:main} holds with $A_t^0$ and $\lambda_0$ in place of $A(0,x;t,y)$ and $\lambda$, for constants $\eps\in\mathopen]0,1[$ and $C<+\infty$ depending only on $d$ and $B$.
\end{corollary}

\subsection{Context and comparison with first-passage percolation}

To situate Theorems~\ref{thm:main} and~\ref{thm:conseq} within the literature, recall first the known results on directed polymers and the KPZ equation~\cite{KardarParisiZhang1986}. In dimension $d=1$, variance bounds of order $t^{2/3}$ are known for models with explicit stationary measures~\cite{BalazsQuastelSeppalainen2011,Seppalainen2012}, including a recent class of lattice models with product stationary measures that are not expected to be exactly solvable~\cite{KolodziejekSorensenZeng2026}. In dimensions $d\ge3$, weak disorder produces bounded fluctuations for the free-endpoint free energy~\cite{CometsYoshida2004,Comets2017,MagnenUnterberger2018}, whereas at strong disorder (and in $d=2$) the fluctuation exponent remains unsettled~\cite{LapasGomesOliveira2026}. For general lattice directed polymers with nearly gamma disorder in arbitrary dimension, Alexander and Zygouras~\cite{AlexanderZygouras2013} proved subgaussian concentration on the scale $(t/\log t)^{1/2}$, giving a variance of order at most $t/\log t$. Gu and Komorowski~\cite{GuKomorowski2022} proved the bound $Ct/\log t$ for the Gaussian environment of Example~\ref{ex:gauss}. Links between sublinear variance and interface roughness were developed by Chatterjee~\cite{Chatterjee2023}. Regarding transverse fluctuations, M\'ejane~\cite{Mejane2004} proved the upper bound $3/4$ in every dimension for Gaussian random kicks, Bakhtin and Li~\cite{BakhtinLi2019} established concentration on scale $t^{1/2}$ up to logarithms and the $3/4$ transverse exponent bound for one-dimensional kicked polymers, and Bezerra, Tindel, and Viens~\cite{BezerraTindelViens2008} proved superdiffusivity lower bounds in dimension one for Brownian polymers in Gaussian environments. To our knowledge, apart from the unverified AI-generated texts~\cite{KPZHistory2026,ArmstrongDraft2026} in dimension one, no previous power-law bound $\Var A_t\le Ct^{1-\eps}$ or transverse bound strictly below $3/4$ was known for directed polymer models without an explicit stationary measure.

In first-passage percolation, Kesten~\cite{Kesten1993} asked for a power-law variance bound and Benjamini, Kalai, and Schramm~\cite{BenjaminiKalaiSchramm2003} achieved the first sublinear improvement, of order $t/\log t$. Recently, Basu, Sidoravicius, and Sly~\cite{BasuSidoraviciusSly2026} obtained a power-law bound $t^{1-\eps}$ in two dimensions for rotationally invariant models, and Armstrong and Bou-Rabee~\cite{ArmstrongBouRabee2026} in every dimension $d\ge2$ via an induction on scales. Our proof of Theorem~\ref{thm:main} adapts the multiscale induction of~\cite{ArmstrongBouRabee2026} to shear-invariant directed polymers at positive temperature. In the plane, texts written by an AI research agent and released by Armstrong~\cite{ArmstrongDraft2026} claim fluctuations of order $n^{1/3}$ over the distance $n$, without a correction factor, for first-passage percolation. They are not refereed; the main theorems are formalized in Lean. A note in the same repository claims an upper bound of order $n^{1/3}$ for a one-dimensional model with Gaussian kicks at zero temperature and a special class of covariance functions. The proof of the upper bound in Theorem~\ref{thm:one} follows the scheme of~\cite{ArmstrongDraft2026} in the last step, as explained in Section~\ref{sec:one}.

\begin{remark}[Role of shear invariance and exclusion of lattice models]\label{rem:shear}
The proof uses exact shear invariance (Assumption~\ref{ass}~(3)) at every scale. In first-passage percolation, rotational invariance forces the limiting norm to be Euclidean, supplying uniform curvature of the limit shape in every direction. In the directed setting, shifting a Brownian bridge from $(s,0)$ to $(t,0)$ by an affine path $\alpha$ with $\alpha(s)=x$ and $\alpha(t)=y$ corresponds, via the Cameron--Martin--Girsanov formula, to the exact quadratic energy cost $\abs{y-x}^2/(2(t-s))$ appearing in~\eqref{eq:ZA}. Under Assumption~\ref{ass}~(3), the residual free-energy field $A(s,x;t,y)$ is therefore strictly stationary in $(x,y)$ for all slopes, as recorded in~\eqref{eq:shear}. The parabolic cost is exact for every slope, whereas rotational invariance gives a parabolic cost only asymptotically at small angles. Discrete lattice polymers lack exact continuous shear invariance and are therefore not covered by Theorem~\ref{thm:main}.
\end{remark}

\begin{remark}[Structural differences from Armstrong and Bou-Rabee~\cite{ArmstrongBouRabee2026}]\label{rem:abr}
Three features distinguish our setting from the zero-temperature, rotationally invariant first-passage percolation framework of~\cite{ArmstrongBouRabee2026}:
\begin{enumerate}
\item[(1)] \emph{Positive temperature and absence of geodesics.} When $\nu>0$, there is no unique minimizing path, so all geometric estimates must be stated under the polymer Gibbs measure $\pol{\cdot}$. The triangle inequality of first-passage percolation is replaced by the partition-function comparison bound of Lemma~\ref{lem:compare}, while selecting a minimizing trajectory is replaced by Jensen's inequality and the Gibbs variational principle.
\item[(2)] \emph{Unbounded local energies.} Because the energies $H_i$ are unbounded and controlled only through the exponential moment in Assumption~\ref{ass}~(4), no bounded-difference concentration inequality is available a priori; instead, exponential moments must be propagated directly inside the induction (Lemma~\ref{lem:extend}).
\item[(3)] \emph{Temperature uniformity and the $\nu\to0$ limit.} Tracking all constants so that they depend only on $d$ and $B$ (uniformly in $\nu\in\mathopen]0,1]$) enables passage to zero temperature whenever $B$ itself does not depend on $\nu$. This is satisfied by the random-kick model~\eqref{eq:kick}, yielding Corollary~\ref{cor:zero}. By contrast, in the smoothed Gaussian white-noise model of Example~\ref{ex:gauss}, the exponential moment constant $B$ obtained for $\frac\nu2\log\br_{0,x}^{1,y}[e^{2H_1/\nu}]$ depends on $\nu$; accordingly, Corollary~\ref{cor:kpz} does not provide uniform bounds in the inviscid limit $\nu\to0$ of the KPZ equation~\eqref{eq:kpz}.
\end{enumerate}
\end{remark}

\subsection{Simulation and proof overview}\label{sec:method}

Before turning to the proofs, Figure~\ref{fig:sim} illustrates the fluctuation regimes empirically for the random-kick energy $H_i(\gamma)=\omega_i(\gamma(i-1))$ at $\nu=1$, where the fields $\omega_i$ are independent Gaussian fields of standard deviation $a$ and spatial correlation range $2$, simulated on a spatial grid of spacing $1/2$ with periodic boundary conditions. For $d=1$ the estimated standard deviation of $A_t^{\mathrm{flat}}$ is close to the predicted slope $1/3$ (dotted line) for large $t$; for $d=2$ and for strong disorder ($a=3$) in $d=3$ the growth is slower still; and for weak disorder ($a=1$) in $d=3$ the fluctuations nearly saturate at large $t$. In all four cases the slope lies clearly below the diffusive value $1/2$. These simulations serve purely as an illustration; no rigorous result in this paper relies on them. For $d=1$ and kicks with a finite correlation range on the whole line, Theorem~\ref{thm:kickone} proves that the slope lies asymptotically between $1/5$ and $1/3$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[illustration, width=11.4cm, height=7.4cm, xmode=log, ymode=log, log basis x=10, log basis y=10, xlabel={time $t$}, ylabel={standard deviation of $A_t^{\mathrm{flat}}$}, xmin=0.9, xmax=6000, ymin=0.18, ymax=16, ytick={0.2,0.5,1,2,5,10}, yticklabels={$0.2$,$0.5$,$1$,$2$,$5$,$10$}, xtick={1,10,100,1000}, xticklabels={$1$,$10$,$100$,$1000$}, legend style={at={(1.03,0.5)}, anchor=west}]
\addplot[seriesone, series, mark=*, mark size=1.5pt, error bars/.cd, y dir=both, y explicit, error bar style={line width=.5pt}, error mark options={rotate=90, mark size=1.4pt, line width=.5pt}] coordinates {(1,0.631) +- (0,0.003) (2,0.834) +- (0,0.004) (3,0.982) +- (0,0.006) (4,1.091) +- (0,0.005) (6,1.265) +- (0,0.005) (8,1.408) +- (0,0.007) (11,1.569) +- (0,0.008) (16,1.770) +- (0,0.013) (23,2.016) +- (0,0.016) (32,2.287) +- (0,0.021) (45,2.523) +- (0,0.024) (64,2.851) +- (0,0.029) (91,3.222) +- (0,0.041) (128,3.616) +- (0,0.042) (181,4.090) +- (0,0.050) (256,4.546) +- (0,0.058) (362,5.083) +- (0,0.070) (512,5.705) +- (0,0.097) (724,6.424) +- (0,0.104) (1024,6.996) +- (0,0.146) (1448,7.905) +- (0,0.180) (2048,8.875) +- (0,0.220) (2896,10.222) +- (0,0.345) (4096,11.608) +- (0,0.419)};
\addplot[seriestwo, series, mark=*, mark size=1.5pt, error bars/.cd, y dir=both, y explicit, error bar style={line width=.5pt}, error mark options={rotate=90, mark size=1.4pt, line width=.5pt}] coordinates {(1,0.847) +- (0,0.004) (2,1.087) +- (0,0.005) (3,1.239) +- (0,0.006) (4,1.347) +- (0,0.007) (6,1.527) +- (0,0.006) (8,1.652) +- (0,0.003) (11,1.777) +- (0,0.018) (16,1.946) +- (0,0.008) (23,2.119) +- (0,0.025) (32,2.285) +- (0,0.033) (45,2.573) +- (0,0.068) (64,2.791) +- (0,0.102) (91,3.068) +- (0,0.120) (128,3.382) +- (0,0.122) (181,3.693) +- (0,0.141) (256,4.041) +- (0,0.218) (362,4.388) +- (0,0.279) (512,4.586) +- (0,0.275)};
\addplot[seriesthree, series, mark=*, mark size=1.5pt, error bars/.cd, y dir=both, y explicit, error bar style={line width=.5pt}, error mark options={rotate=90, mark size=1.4pt, line width=.5pt}] coordinates {(1,0.906) +- (0,0.011) (2,1.132) +- (0,0.014) (3,1.287) +- (0,0.009) (4,1.379) +- (0,0.031) (6,1.552) +- (0,0.067) (8,1.637) +- (0,0.083) (11,1.794) +- (0,0.091) (16,2.026) +- (0,0.091) (23,2.104) +- (0,0.103) (32,2.146) +- (0,0.070) (45,2.237) +- (0,0.062) (64,2.393) +- (0,0.117) (91,2.677) +- (0,0.109) (128,2.622) +- (0,0.127)};
\addplot[seriesthree, series, mark=*, mark size=1.7pt, mark options={fill=white, draw=seriesthree}, error bars/.cd, y dir=both, y explicit, error bar style={line width=.5pt}, error mark options={rotate=90, mark size=1.4pt, line width=.5pt}] coordinates {(1,0.220) +- (0,0.001) (2,0.260) +- (0,0.003) (3,0.282) +- (0,0.001) (4,0.293) +- (0,0.001) (6,0.308) +- (0,0.003) (8,0.320) +- (0,0.005) (11,0.328) +- (0,0.002) (16,0.344) +- (0,0.006) (23,0.350) +- (0,0.003) (32,0.347) +- (0,0.003) (45,0.356) +- (0,0.005) (64,0.358) +- (0,0.005) (91,0.362) +- (0,0.003) (128,0.378) +- (0,0.005)};
\addplot[reference] coordinates {(6,3.6) (90,13.943)};
\addplot[black!75, series, dotted] coordinates {(30,2.9) (3000,13.46)};
\legend{{$d=1$, $a=1$}, {$d=2$, $a=2$}, {$d=3$, $a=3$}, {$d=3$, $a=1$}, {slope $1/2$}, {slope $1/3$}}
\end{axis}
\end{tikzpicture}
\caption{Estimated standard deviation of $A_t^{\mathrm{flat}}$ for polymers with Gaussian random kicks of standard deviation $a$, plotted on log--log axes. Error bars indicate one standard error; diffusive scaling ($\Var A_t^{\mathrm{flat}}\asymp t$) corresponds to the dashed line of slope $1/2$, and the dotted line has slope $1/3$. The simulation uses a periodic box, so the values at the largest times may contain finite-size effects.}\label{fig:sim}
\end{figure}

Theorems~\ref{thm:one}, \ref{thm:initial}, and~\ref{thm:kickone} are proved in Section~\ref{sec:one}, which is independent of the other sections. We now outline the proof of Theorem~\ref{thm:main} (Figure~\ref{fig:scheme} summarizes the structure of all the proofs). After shifting the energies so that $\lambda=0$, we carry out an induction on the polymer length $N$ at the subdiffusive fluctuation scale $Q_s=\Theta s^{1/2-1/K}$, where $K\ge10$ is a large integer depending only on $d$ and $B$. Assuming exponential-moment control of $\abs{A_s}$ on scale $Q_s$ for all $1\le s\le N/2$, we prove the same bound at scale $N$ with half the constant, $Q_N/2$ (Proposition~\ref{prop:step}). The matching transverse scale is $\ell_s=(sQ_s)^{1/2}$, chosen precisely so that a lateral excursion of size $\ell_s$ over time $s$ incurs a Brownian bridge energy cost $\ell_s^2/(2s)=Q_s/2$ commensurate with the free-energy fluctuations.

The induction step proceeds in four stages:
\begin{itemize}
\item \emph{Uniform bounds, confinement, and slab chains} (Sections~\ref{sec:uniform}--\ref{sec:chains}). Pointwise exponential moments on scale $Q_s$ are upgraded to uniform bounds over cubes of side length $\ell_s$ and all spatial endpoints with a quadratic penalty (Proposition~\ref{prop:uniform}), using dyadic chaining for lower bounds and partition-function comparison (Lemma~\ref{lem:compare}) for upper bounds. From these we deduce sub-Gaussian transverse confinement on scale $\ell_s$ (Proposition~\ref{prop:transverse}) and $L^p$ continuity of the free energy in its endpoints on scale $\iota\ell_s$ (Lemma~\ref{lem:cont}). Concatenating independent time slabs then controls sums of independent random arrays evaluated along the polymer trajectory (Lemma~\ref{lem:chain}) and extends a priori exponential moments from $N/2$ up to $8N$ with a $K$-independent constant (Lemma~\ref{lem:extend}).
\item \emph{Logarithmic gain of variance} (Section~\ref{sec:gain}). We decompose a polymer of length $t\in[N/8,N]$ into $K$ independent time slabs of length $n\approx t/K$ and partition each slab into spatial blocks of side length $L\ell_n$ with a randomized offset. Resampling one block at a time via the Efron--Stein inequality yields only $\Var A_t\le CKQ_n^2\asymp K^{2/K}Q_t^2$, which matches the induction scale without shrinking it. Following~\cite{BenjaminiKalaiSchramm2003,ArmstrongBouRabee2026}, we average $A(0,x;t,x)$ over $m_*=\lceil K^{2/3}\rceil$ spatial translations $x=mL\ell_ne_1$ spanning a distance much smaller than $\ell_t$ (so endpoint continuity keeps the average close to $A_t$). Each block's $L^1$ influence on the averaged free energy drops by a negative power of $K$, and after discretizing block free energies onto finitely many values, the modified Poincar\'e inequality of Falik--Samorodnitsky~\cite{FalikSamorodnitsky2007} and Bena\"im--Rossignol~\cite{BenaimRossignol2008} supplies an extra factor $(\log K)^{-1}$, yielding $\Var A_t\le\delta_KQ_t^2$ with $\delta_K\to0$ as $K\to+\infty$ (Proposition~\ref{prop:gain}).
\item \emph{Controlling the mean and closing the induction} (Section~\ref{sec:mean}). Using the Gibbs variational principle across $M$ slabs of length $t$, the small variance estimate forces $0\le-\EE[A_t]\le\delta_KQ_t$ as $M\to+\infty$ (Lemma~\ref{lem:mean}). Combining $\Var A_N\le\delta_KQ_N^2$ with the uniform exponential moment from Lemma~\ref{lem:extend} restores exponential concentration at half the scale, $Q_N/2$, completing Proposition~\ref{prop:step} and Theorem~\ref{thm:main}.
\item \emph{Consequences} (Section~\ref{sec:conseq}). Theorem~\ref{thm:conseq} follows directly by feeding Theorem~\ref{thm:main} back into Proposition~\ref{prop:uniform} and Proposition~\ref{prop:transverse}, while Corollary~\ref{cor:zero} follows from the $\nu$-uniformity of Theorem~\ref{thm:main} via Laplace's method and Fatou's lemma.
\end{itemize}

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\fontsize{8.3}{10.1}\selectfont,
  execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\thinmuskip=3mu\medmuskip=4mu\thickmuskip=5mu},
  box/.style={draw=black!50, rounded corners=3pt, align=center, inner sep=3.5pt, minimum height=10mm, text width=40mm},
  analytic/.style={box, fill=green!12!white},
  certified/.style={box, draw=orange!70!black, fill=orange!13},
  literature/.style={box, fill=black!13},
  result/.style={box, draw=black, very thick, fill=green!7!white},
  open/.style={box, draw=red!55!black, dashed, fill=red!4},
  dependency/.style={-{Stealth[length=2mm]}, black!65, thick, rounded corners=3pt},
  heading/.style={font=\bfseries\fontsize{8.5}{10}\selectfont, text=black!65},
  panel/.style={draw=black!40, rounded corners=4pt, inner sep=6pt, fill=black!2}
]

\node[heading] at (0.0,1.00) {Preliminaries (Sec.~\ref*{sec:prelim})};
\node[heading] at (4.8,1.00) {Under the hypothesis};
\node[heading] at (10.5,1.00) {Induction step};
\node[heading] at (15.3,1.00) {Results};
\node[heading] at (0.0,5.15) {Dimension one (Sec.~\ref*{sec:one})};
\node[analytic] (crude) at (0.00,0.00) {\textbf{A priori bounds}\\
  Partition functions\\
  Lemmas~\ref*{lem:crude} and~\ref*{lem:arrays}};
\node[literature] (br) at (0.00,-1.73) {\textbf{Poincar\'e-type inequality}\\
  Falik and Samorodnitsky;\\ Bena\"im and Rossignol\\
  Lemma~\ref*{lem:br}};
\node[analytic] (unif) at (4.80,0.00) {\textbf{Uniform bounds}\\
  All endpoints\\
  Proposition~\ref*{prop:uniform}};
\node[analytic] (trans) at (4.80,-3.10) {\textbf{Confinement}\\
  Continuity in the endpoints\\
  Proposition~\ref*{prop:transverse}, Lemma~\ref*{lem:cont}};
\node[analytic] (chain) at (4.80,-4.65) {\textbf{Chains of slabs}\\
  From $N/2$ up to $8N$\\
  Lemmas~\ref*{lem:chain} and~\ref*{lem:extend}};
\node[analytic] (gain) at (10.50,-1.73) {\textbf{Gain of variance}\\
  $\Var A_t\le\delta_KQ_t^2$\\
  Proposition~\ref*{prop:gain}};
\node[analytic] (mean) at (10.50,-3.10) {\textbf{Control of the mean}\\
  $0\le-\EE[A_t]\le\delta_KQ_t$\\
  Lemma~\ref*{lem:mean}};
\node[analytic] (step) at (10.50,-4.65) {\textbf{Induction step}\\
  Scale $Q_N$ replaced by $Q_N/2$\\
  Proposition~\ref*{prop:step}};
\node[result] (conseq) at (15.30,-3.10) {\textbf{Point-to-line energy}\\
  Transverse fluctuations\\
  Theorem~\ref*{thm:conseq}};
\node[result] (main) at (15.30,-4.65) {\textbf{Subdiffusive bound}\\
  $\Var A\le2C^2t^{1-\eps}$, all $d\ge1$\\
  Theorem~\ref*{thm:main}};
\node[result] (kpz) at (15.30,-1.55) {\textbf{Smoothed KPZ equation}\\
  $\Var h(t,x)\le2C^2t^{1-\eps}$\\
  Corollary~\ref*{cor:kpz}};
\node[result] (zero) at (15.30,-6.20) {\textbf{Zero temperature}\\
  The same bound for $A_t^0$\\
  Corollary~\ref*{cor:zero}};
\node[analytic] (flux) at (0.00,2.51) {\textbf{Paths that cross must meet}\\
  Bound on the total flux\\
  Lemma~\ref*{lem:flux}};
\node[analytic] (near) at (4.80,2.51) {\textbf{Comparison near the diagonal}\\
  Moments of $J(a,b)$\\
  Lemma~\ref*{lem:osc}, Proposition~\ref*{prop:J}};
\node[analytic] (incr) at (10.50,2.51) {\textbf{Integration by parts}\\
  $\norm{F(\ell)-F(0)}_{2p}\lesssim\ell^{1/2}$\\
  Lemmas~\ref*{lem:ibp} and~\ref*{lem:increments}};
\node[result] (one) at (15.30,2.51) {\textbf{KPZ in dimension one}\\
  $\Var h(t,x)\le t^{2/3}e^{C\sqrt{\log t}}$\\
  Theorems~\ref*{thm:one}, \ref*{thm:initial}, \ref*{thm:kickone}};
\node[analytic] (exit) at (4.80,4.11) {\textbf{Shear invariance}\\
  Displacement of the polymer\\
  Lemma~\ref*{lem:exit}};
\node[analytic] (recur) at (10.50,4.11) {\textbf{Independent copies}\\
  Bound of $N(p)$ by $N(2p)$\\
  Proposition~\ref*{prop:recursion}};
\node[result] (lower) at (15.30,4.11) {\textbf{Lower bound}\\
  $\Var h(t,x)\ge c\,t^{2/5}$\\
  Theorem~\ref*{thm:one}~(iv)};
\coordinate (panel0) at ($(main.east)+(0.5,0)$);
\begin{scope}[on background layer]
  \node[panel, fit=(conseq)(main)(kpz)(zero)(panel0)] {};
  \node[panel, fit=(one)(lower)] {};
  \draw[dependency] (flux) -- (near);
  \draw[dependency] (near) -- (incr);
  \draw[dependency] (incr) -- (recur);
  \draw[dependency] (exit) -- (recur);
  \draw[dependency] (recur.east) -- ++(0.36,0) |- (one.west);
  \draw[dependency] (exit.north) -- ++(0,0.32) -| (lower.north);
  \draw[dependency] (crude) -- (unif);
  \draw[dependency] (unif) -- (trans);
  \draw[dependency] (trans) -- (chain);
  \draw[dependency] (br) -- (gain);
  \draw[dependency] (unif.east) -- ++(0.4,0) |- ($(gain.west)+(0,.25)$);
  \draw[dependency] (trans.east) -- ++(0.35,0) |- ($(gain.west)+(0,-.3)$);
  \draw[dependency] ($(chain.east)+(0,.2)$) -- ++(0.85,0) |- ($(gain.west)+(0,-.3)$);
  \draw[dependency] ($(chain.east)+(0,.2)$) -- ++(0.85,0) |- (mean.west);
  \draw[dependency] (crude.west) -- ++(-0.35,0) |- (chain.west);
  \draw[dependency] (gain) -- (mean);
  \draw[dependency] (mean) -- (step);
  \draw[dependency] (chain) -- (step);
  \draw[dependency] (step) -- (main);
  \draw[dependency] (main) -- (conseq);
  \draw[dependency] (conseq) -- (kpz);
  \draw[dependency] (main) -- (zero);
\end{scope}
\begin{scope}[shift={(-1.90,-7.60)}, every node/.style={font=\fontsize{8}{9.5}\selectfont, anchor=west}]
  \draw[draw=black, very thick, fill=green!7!white, rounded corners=1pt] (0,1.57) rectangle ++(0.28,0.24);
  \node at (0.4,1.69) {Result of the paper};
  \draw[draw=black!50, fill=green!12!white, rounded corners=1pt] (0,1.15) rectangle ++(0.28,0.24);
  \node at (0.4,1.27) {Analytical step};
  \draw[draw=black!50, fill=black!13, rounded corners=1pt] (0,0.73) rectangle ++(0.28,0.24);
  \node at (0.4,0.85) {Literature};
  \draw[dependency] (0,0.43) -- ++(0.56,0);
  \node at (0.65,0.43) {Used in the proof};
\end{scope}
\end{tikzpicture}
}
\caption{Structure of the proofs. Each arrow points from a statement to a step or a result whose proof uses it.}\label{fig:scheme}
\end{figure}

\section{Dimension one}\label{sec:one}

This section proves Theorems~\ref{thm:one}, \ref{thm:initial}, and~\ref{thm:kickone}. It does not depend on the other sections.

\subsection{Notation and idea of the proof}

By the rescaling given after Corollary~\ref{cor:kpz}, we may assume that $\varphi$ is supported in $[-1,1]$. We fix $t\ge2$ and treat two cases at once.
\begin{itemize}
\item In the \emph{free case}, $\br_a$ is the expectation for the Brownian motion $\gamma$ on $[0,t]$ started at $a$ with variance $\nu$ per unit time, and $\varpi(s)\defeq1$.
\item In the \emph{pinned case}, $\br_a$ is the expectation for the Brownian bridge $\gamma$ on $[0,t]$ from $a$ to $0$ with variance $\nu$ per unit time, and $\varpi(s)\defeq1-s/t$.
\end{itemize}
In both cases, if $\gamma$ is distributed according to $\br_0$, then $a\varpi+\gamma$ is distributed according to $\br_a$. The energy $H(\gamma)$ is defined by~\eqref{eq:energyone}. Let $\pol\cdot_a$ denote the expectation under the polymer started at $a$, whose density with respect to $\br_a$ is proportional to $e^{H(\gamma)/\nu}$. Set
\[
Z(a)\defeq\br_a\big[e^{H(\gamma)/\nu}\big],\qquad F(a)\defeq\nu\log Z(a),\qquad\overline F(a)\defeq F(a)-\EE[F(a)] .
\]
In the free case, $h(t,\cdot)$ and $F$ have the same distribution. In the pinned case, $F(a)=A(0,a;t,0)$. For every function $g$ of time, the shear $(s,z)\mapsto(s,z-g(s))$ preserves the distribution of $\xi$, because $\xi$ is white in time and in space. With $g=c\varpi$, this shows that the process $F$ is stationary in $a$ in both cases.

For $a,b\in\R$, let $\pol\cdot_{a,b}$ denote the expectation for two paths $\gamma$ and $\gamma'$ that are independent given the noise, where $\gamma$ is a polymer started at $a$ and $\gamma'$ is a polymer started at $b$. For fixed paths, $H(\gamma)$ and $H(\gamma')$ are centered Gaussian variables, and
\begin{equation}\label{eq:covone}
\Cov(H(\gamma),H(\gamma'))=\int_0^t\Phi(\gamma(s)-\gamma'(s))\,ds,\qquad\Phi(r)\defeq\int_\R\varphi(r+z)\varphi(z)\,dz .
\end{equation}
The function $\Phi$ is smooth, even, and supported in $[-2,2]$. For a random variable $X$ and $p\ge1$, we write $\norm X_p\defeq\EE[\abs X^p]^{1/p}$, and we set
\[
N(p)\defeq\norm{\overline F(0)}_{2p} .
\]
In this section, the constants $C<+\infty$ and $c>0$ depend only on $\nu$, $\varphi$, and the parameters indicated, and may change from line to line. In particular, they do not depend on $t$ and $p$. We use repeatedly that every power of $p$ is at most $Ce^{Cp}$.

\paragraph{A priori bound.} The Malliavin derivative of $F(0)$ has squared norm $\int_0^t\pol{\Phi(\gamma(s)-\gamma'(s))}_{0,0}\,ds\le\Phi(0)t$. Gaussian concentration therefore gives
\begin{equation}\label{eq:apriori}
N(p)\le C\sqrt{pt}\qquad\text{and}\qquad\EE\big[e^{\overline F(0)/\nu}\big]\le e^{Ct}.
\end{equation}

\paragraph{Idea of the proof.} The derivative of $\ell\mapsto\EE[(F(\ell)-F(0))^2]$ is an expected time. It is the time that two polymers in the same environment, started at $0$ and at $\ell$, spend close to each other before they meet, weighted by $-2\varpi\Phi'$. In dimension one, the two polymers cannot cross without meeting, and there is only one first meeting. This bounds the derivative by a factor $e^{C\sqrt{\log t}}$. The factor is the price for comparing the densities of the polymers at two points within the range of the noise. Where such a density is at least $t^{-M}$, its logarithm varies by at most $C\sqrt{M\log t}$ over this range (Lemma~\ref{lem:osc}). Hence $F(\ell)-F(0)$ has variance at most $e^{C\sqrt{\log t}}\ell$. If $\ell$ exceeds the transverse displacement of the polymer, then the free energies of two polymers at distance $\ell$ are almost independent, so that $\Var F(0)\le e^{C\sqrt{\log t}}\ell$. The transverse displacement is itself controlled by the fluctuations of $F$, through $\ell^2/t\approx(\Var F(0))^{1/2}$. The two relations give $\ell\approx t^{2/3}$ and $\Var F(0)\approx t^{2/3}$. The scheme that deduces the fluctuation scale from a linear bound on the spatial increments is the one of the draft~\cite{ArmstrongDraft2026} on planar first-passage percolation. The bound on the increments is obtained here in a different way.

\paragraph{An elementary inequality.} Let $\pi$ be a probability measure on paths, possibly random. Conditionally on $\pi$, let $H_\ast(\gamma)$ be a centered Gaussian family with $\Var(H_\ast(\gamma)\mid\pi)\le\sigma^2$. For every measurable $Y\ge0$, possibly depending on the noise,
\begin{equation}\label{eq:trick}
\EE\bigg[\frac{\pi[e^{H_\ast}Y]}{\pi[e^{H_\ast}]}\bigg]\le e^{3\sigma^2}\,\EE\big[\pi[Y^4]\big]^{1/4}.
\end{equation}
Indeed, $1/\pi[e^{H_\ast}]\le\pi[e^{-H_\ast}]$ by Jensen's inequality. Two applications of the Cauchy--Schwarz inequality then bound the left-hand side by
\[
\EE\big[\pi[e^{2H_\ast}Y^2]\big]^{1/2}\,\EE\big[\pi[e^{-2H_\ast}]\big]^{1/2}\le\EE\big[\pi[e^{4H_\ast}]\big]^{1/4}\,\EE\big[\pi[Y^4]\big]^{1/4}\,e^{\sigma^2}\le e^{3\sigma^2}\,\EE\big[\pi[Y^4]\big]^{1/4}.
\]

\subsection{Two exact identities}

For $a<b$ define
\[
J(a,b)\defeq-\int_0^t\varpi(s)\,\bigpol{\Phi'(\gamma'(s)-\gamma(s))}_{a,b}\,ds .
\]
Since $\Phi'$ vanishes outside $[-2,2]$, only the times at which the two polymers are close to each other contribute to $J(a,b)$. The next lemma with $\Psi(w)=w^2$ states that $2\,\EE[J(0,\ell)]$ is the derivative of the variance of the increment $F(\ell)-F(0)$.

\begin{lemma}\label{lem:ibp}
Let $\Psi$ be a function of class $C^2$ on $\R$ such that $\Psi$, $\Psi'$, and $\Psi''$ have at most polynomial growth. For all $\ell>0$,
\[
\frac{d}{d\ell}\,\EE\big[\Psi(F(\ell)-F(0))\big]=\EE\big[\Psi''(F(\ell)-F(0))\,J(0,\ell)\big].
\]
\end{lemma}

\begin{proof}
Let $a<b$ and $W\defeq F(b)-F(a)$. Differentiating $F(b)=\nu\log\br_0[e^{H(b\varpi+\gamma)/\nu}]$ gives $F'(b)=\pol{H'(\gamma')}_b$, where $H'(\gamma')\defeq\int\varpi(s)\varphi'(\gamma'(s)-z)\,\xi(ds,dz)$. By~\eqref{eq:covone}, $\Cov(H'(\gamma'),H(\tilde\gamma))=\int_0^t\varpi(s)\Phi'(\gamma'(s)-\tilde\gamma(s))\,ds$. Write
\[
\partial_b\,\EE[\Psi(W)]=\br_b\,\EE\Big[H'(\gamma')\,\Psi'(W)\,\frac{e^{H(\gamma')/\nu}}{Z(b)}\Big],
\]
and integrate by parts with respect to the Gaussian variable $H'(\gamma')$. Three terms appear.
\begin{itemize}
\item The derivative of $e^{H(\gamma')/\nu}$ gives a multiple of $\Phi'(0)=0$.
\item The derivative of $1/Z(b)$ gives a term with the factor $\int_0^t\varpi(s)\pol{\Phi'(\gamma'(s)-\tilde\gamma'(s))}_{b,b}\,ds$. This factor vanishes, because $\Phi'$ is odd and the paths $\gamma'$ and $\tilde\gamma'$ are exchangeable.
\item The derivative of $\Psi'(W)$ gives $\Psi''(W)$ times
\[
\int_0^t\varpi(s)\bigpol{\Phi'(\gamma'(s)-\tilde\gamma'(s))}_{b,b}\,ds-\int_0^t\varpi(s)\bigpol{\Phi'(\gamma'(s)-\gamma(s))}_{a,b}\,ds=J(a,b),
\]
because the first integral vanishes for the same reason.
\end{itemize}
By stationarity, $\EE[\Psi(W)]$ depends only on $\ell=b-a$, which gives the claim. All variables involved have finite moments of every order, which justifies the differentiation and the integration by parts.
\end{proof}

Fix $a<b$. For $0<s<t$, let $\alpha_s$ and $\beta_s$ be the densities of $\gamma(s)$ under $\pol\cdot_a$ and $\pol\cdot_b$. They are smooth and positive. For $0\le r<s\le t$, let $H_{r,s}(\gamma)$ be the energy accumulated on $[r,s]$. Let $p_s(a,x)$ be the density at $x$ of the measure $\mathsf W_a[e^{H_{0,s}(\gamma)/\nu};\,\gamma(s)\in dx]$, where $\mathsf W_a$ is the expectation for the Brownian motion on $[0,s]$ started at $a$ with variance $\nu$ per unit time. For a Brownian motion on $[s,t]$ started at $x$ with variance $\nu$ per unit time, let $U_s(x)$ be the expectation of $e^{H_{s,t}(\gamma)/\nu}$ in the free case, and the density at $0$ of the image by $\gamma(t)$ of the measure with density $e^{H_{s,t}(\gamma)/\nu}$ in the pinned case. Then there are $c_a,c_b>0$, which do not depend on $s$, such that $\alpha_s=c_a\,p_s(a,\cdot)U_s$ and $\beta_s=c_b\,p_s(b,\cdot)U_s$.

\begin{lemma}\label{lem:flux}
Almost surely, for almost every $s\in\mathopen]0,t[$, the function $\alpha_s/\beta_s$ is nonincreasing. Consequently,
\[
w_s\defeq\alpha_s\beta_s'-\alpha_s'\beta_s\ge0,\qquad D_s(x,y)\defeq\alpha_s(x)\beta_s(y)-\alpha_s(y)\beta_s(x)\ge0\quad(x<y).
\]
Moreover, almost surely,
\begin{equation}\label{eq:flux}
\nu\int_0^t\int_\R w_s(x)\,dx\,ds\le2 .
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that the noise is replaced by a potential $V$ that is smooth in time and space and grows at most logarithmically in space.

\emph{Monotonicity.} Let $x<y$. A path from $a$ to $y$ and a path from $b$ to $x$ must meet, since $a<b$ and $x<y$. Exchanging the two paths after their first meeting time preserves the product of the Brownian measures and the total energy. This exchange maps these pairs onto the pairs of paths from $a$ to $x$ and from $b$ to $y$ that meet. Hence $p_s(a,y)\,p_s(b,x)\le p_s(a,x)\,p_s(b,y)$, so $\alpha_s/\beta_s$ is nonincreasing. The signs of $D_s$ and of $w_s=-\beta_s^2(\alpha_s/\beta_s)'$ follow.

\emph{Total flux.} We have $\partial_sp=\frac\nu2p''+\frac1\nu Vp$ and $-\partial_sU=\frac\nu2U''+\frac1\nu VU$, so
\[
\partial_s\alpha_s=\frac\nu2\,c_a\big(p_s(a,\cdot)'\,U_s-p_s(a,\cdot)\,U_s'\big)',
\]
and the same identity holds for $\beta_s$ with $b$ in place of $a$. Let $\mathcal A_s(x)\defeq\int_{-\infty}^x\alpha_s$. An integration by parts gives
\[
\partial_s\int_\R\mathcal A_s\beta_s\,dx=\frac\nu2\,c_ac_b\int_\R U_s^2\,\big(p_s(a,\cdot)'\,p_s(b,\cdot)-p_s(a,\cdot)\,p_s(b,\cdot)'\big)\,dx=-\frac\nu2\int_\R w_s\,dx .
\]
Since $\int\mathcal A_s\beta_s$ is a probability, integrating over $s\in\mathopen]0,t[$ yields $\frac\nu2\int_0^t\int w_s\le1$.

\emph{White noise in time.} Apply the previous steps to the potentials $V^{(n)}$ obtained by convolution of $\xi^\varphi$ in time with a smooth kernel of width $1/n$. For each fixed path, the corresponding energies converge in $L^2$ to $H(\gamma)$ as $n\to+\infty$, and their variances are at most $\Phi(0)t$. By Jensen's inequality, $p$, $U$, $c_a$, and $c_b$ converge in probability at each $(s,x)$. For the derivatives, write $p_s(a,x)$ as $g_{\nu s}(x-a)$ times the expectation of $e^{H_{0,s}(\gamma)/\nu}$ for the Brownian bridge from $a$ to $x$, and write this bridge as $r\mapsto a+\frac rs(x-a)$ plus a bridge from $0$ to $0$. The derivative in $x$ then acts on $g_{\nu s}$ and on the energy. For a fixed path, the derivative of the energy is the integral of $\frac rs\,\varphi'(\gamma(r)-z)$ against the noise. It is a centered Gaussian variable, its regularized version converges in $L^2$, and the variances are at most $\norm{\varphi'}_2^2\,t$. Hence $p'$ converges in probability at each $(s,x)$. The same argument applies to $U'$, with the paths on $[s,t]$ written as $x$ plus a Brownian motion in the free case, and as a bridge from $x$ to $0$ in the pinned case. Along a subsequence, all these variables converge almost surely for almost every $(s,x)$. The monotonicity passes to the limit. Since $w_s\ge0$, Fatou's lemma preserves the bound on the total flux.
\end{proof}

Since $\Phi'$ is odd, the definition of $J$ and Lemma~\ref{lem:flux} give
\begin{equation}\label{eq:JD}
\begin{split}
J(a,b)&=-\int_0^t\varpi(s)\iint_{x<y}D_s(x,y)\,\Phi'(y-x)\,dx\,dy\,ds,\\
\abs{J(a,b)}&\le\norm{\Phi'}_\infty\int_0^t\iint_{x<y<x+2}D_s(x,y)\,dx\,dy\,ds .
\end{split}
\end{equation}

The integral in~\eqref{eq:flux} has a meaning. Given the noise, $\nu\int_0^t\int w_s\,dx\,ds$ is the probability that the two polymers meet before time $t$. Indeed, two polymers that have met are in either order with the same probability, by the exchange of the paths, so that the integral of $\frac\nu2\int w_s$ is half the probability of a meeting. Only the bound~\eqref{eq:flux} is used below.

\begin{remark}[Noise white in space]\label{rem:whitespace}
If the noise is also white in space, $\Phi$ is a Dirac mass, and~\eqref{eq:JD} reduces formally in the free case to $J(a,b)=\frac12\int_0^t\int w_s\,dx\,ds$. This is $1/(2\nu)$ times the probability, given the noise, that the two polymers meet before time $t$. Rassoul-Agha, Shen, Zhang, and Zheng~\cite{RassoulAghaShenZhangZheng2026} proved such an identity for the O'Connell--Yor polymer, inspired in part by the integration by parts of Gu and Quastel~\cite{GuQuastel2024} for the KPZ equation. For a noise that is smooth in space, $D_s(x,y)$ has to be compared with $w_s$ at distance up to $2$ from the diagonal. This is the purpose of the next subsection.
\end{remark}

\subsection{Comparison near the diagonal}

\begin{lemma}\label{lem:osc}
There exists $C<+\infty$ such that the following holds for all $t\ge2$, $s\in[1,t-1]$, $b\in[0,t]$, and $M\ge1$. With probability at least $1-Ct^{-M}$, for all $y\in[-t^3,t^3]$ with $\beta_s(y)\ge t^{-M}$ and all $x$ with $\abs{x-y}\le2$,
\[
\abs{\log\beta_s(x)-\log\beta_s(y)}\le C\sqrt{M\log t}.
\]
\end{lemma}

\begin{proof}
The idea is the following. Up to a quadratic term and a Gaussian error, the logarithm of $\beta_s$ lies above its tangents. If its slope were large at a point where $\beta_s$ is not very small, then $\beta_s$ would be large on one side of this point, and its integral would exceed $1$.

Set $f\defeq\log\beta_s$. Let $\pol\cdot^x$ be the expectation $\pol\cdot_b$ conditioned on $\gamma(s)=x$. Let $\eta(r)\defeq\max\{1-\abs{r-s},0\}$. For a path $\gamma$ with $\gamma(s)=x$ set
\[
H'_\eta(\gamma)\defeq\int\eta(r)\varphi'(\gamma(r)-z)\,\xi(dr,dz),\qquad X_j(\gamma)\defeq H(\gamma+j\eta)-H(\gamma)-jH'_\eta(\gamma).
\]

\emph{Step 1: a lower bound on the increments.} The map $\gamma\mapsto\gamma+j\eta$ sends the paths with $\gamma(s)=x$ to the paths with $\gamma(s)=x+j$. Since $\int\eta'^2=2$, the Cameron--Martin formula gives
\begin{equation}\label{eq:shift}
\begin{split}
\frac{\beta_s(x+j)}{\beta_s(x)}&=\Bigpol{\exp\Big(j\mathcal L-\frac{j^2}\nu+\frac{X_j}\nu\Big)}^x,\\
\mathcal L&\defeq\frac1\nu\big(H'_\eta(\gamma)-2x+\gamma(s-1)+\gamma(s+1)\big).
\end{split}
\end{equation}
Hence $f'(x)=\pol{\mathcal L}^x$, and Jensen's inequality yields
\begin{equation}\label{eq:lowerone}
f(x+j)-f(x)\ge jf'(x)-\frac{j^2}\nu-\frac1\nu\bigpol{\abs{X_j}}^x.
\end{equation}
For a fixed path, Taylor's formula gives $\Var X_j(\gamma)\le Cv_j^2$ with $v_j\defeq\min\{j^2,1+\abs j\}$. Let $\pi$ be the measure of $\pol\cdot^x$ computed without the noise of the time slab $[s-1,s+1]$. It is independent of that noise, and $\pol Y^x=\pi[e^{H_{s-1,s+1}/\nu}Y]/\pi[e^{H_{s-1,s+1}/\nu}]$. By~\eqref{eq:trick} and Jensen's inequality, for all $\mu\ge0$, $x$, and $j\neq0$,
\begin{equation}\label{eq:tail}
\EE\big[\exp\big(\mu\bigpol{\abs{X_j}}^x/v_j\big)\big]\le Ce^{C\mu^2}.
\end{equation}
Therefore $\PP(\pol{\abs{X_j}}^x\ge mv_j)\le Ce^{-cm^2}$ for all $m\ge0$.

\emph{Step 2: the slope at a given point.} Let $\Lambda\ge1$, and let $x$ be fixed. We claim that there is a constant $C_1$ such that, for every $k\ge1$, with probability at least $1-Ce^{-ck\Lambda}$,
\begin{equation}\label{eq:slope}
f(x)\ge-2\Lambda\quad\Longrightarrow\quad\abs{f'(x)}\le C_1k\sqrt\Lambda .
\end{equation}
Put $R\defeq\sqrt\Lambda$. By convexity, \eqref{eq:tail} holds for $\int_R^{R+1}\pol{\abs{X_j}}^xv_j^{-1}\,dj$ in place of $\pol{\abs{X_j}}^x/v_j$. This integral is thus at most $k\sqrt\Lambda$ outside an event of probability $Ce^{-ck^2\Lambda}$. Since $\int\beta_s=1$, Jensen's inequality for the average over $j\in[R,R+1]$ and~\eqref{eq:lowerone} give
\[
0\ge\log\int_R^{R+1}\beta_s(x+j)\,dj\ge f(x)+\big(R+\tfrac12\big)f'(x)-\frac{(R+1)^2}\nu-\frac{(R+2)\,k\sqrt\Lambda}\nu .
\]
If $f(x)\ge-2\Lambda$, this gives $f'(x)\le C_1k\Lambda/R=C_1k\sqrt\Lambda$. The interval $[-R-1,-R]$ gives the opposite bound.

\emph{Step 3: a polynomial bound on the slope.} We show that $\EE[\sup_{\abs x\le t^3+3}\abs{f'(x)}]\le Ct^9$. Differentiating the logarithm of~\eqref{eq:shift} twice at $j=0$ gives
\[
f''(x)=-\frac2\nu+\frac1\nu\Bigpol{\int\eta(r)^2\varphi''(\gamma(r)-z)\,\xi(dr,dz)}^x+\pol{\mathcal L^2}^x-\big(\pol{\mathcal L}^x\big)^2.
\]
By~\eqref{eq:trick} applied as in Step~1, the second term and $\pol{H'_\eta(\gamma)^2}^x$ have bounded expectation. Let $Y\defeq2x-\gamma(s-1)-\gamma(s+1)$. Apply~\eqref{eq:trick} to the whole noise, with $\sigma^2=\Phi(0)t/\nu^2$ and with $\pi$ the measure of $\br_b$ conditioned on $\gamma(s)=x$. Under this measure, $Y$ is Gaussian with variance at most $C$ and mean at most $\abs{x-b}/s+\abs x/(t-s)\le Ct^3$ in absolute value. For a small constant $\theta>0$, it follows that $\EE[\pol{e^{\theta Y^2}}^x]\le e^{Ct^6}$, and Jensen's inequality gives $\EE[\pol{Y^2}^x]\le Ct^6$. Hence
\[
\EE\big[\abs{f'(0)}\big]+\EE\Big[\int_{\abs x\le t^3+3}\abs{f''(x)}\,dx\Big]\le Ct^9,
\]
which proves the claim.

\emph{Step 4: conclusion.} Let $\Lambda\defeq C_2M\log t$ and $\varsigma\defeq t^{-9-M}$, where the constant $C_2\ge1$ is chosen below. By Step~3 and Markov's inequality, $\abs{f'}\le\varsigma^{-1}$ on $[-t^3-3,t^3+3]$ with probability at least $1-Ct^{-M}$. This interval contains at most $Ct^{12+M}$ points of $\varsigma\Z$. There is therefore a constant $k$, which does not depend on $M$, such that by~\eqref{eq:tail} and~\eqref{eq:slope}, with probability at least $1-Ct^{-M}$, every such point $z$ satisfies~\eqref{eq:slope} and $\pol{\abs{X_{\pm\varsigma}}}^z\le k\sqrt\Lambda\,\varsigma^2$.

On the intersection of these events, let $f(y)\ge-\Lambda$ with $\abs y\le t^3$. Let $z_0,z_1,\dots$ be consecutive points of $\varsigma\Z$ that start at distance at most $\varsigma$ from $y$ and move in one direction over a distance at most $2+\varsigma$. Then $\abs{f(z_0)-f(y)}\le1$. If $f(z_i)\ge-2\Lambda$, then~\eqref{eq:lowerone} and~\eqref{eq:slope} give
\[
f(z_{i+1})\ge f(z_i)-C_3\varsigma\sqrt\Lambda ,
\]
where $C_3$ depends only on $\nu$, $C_1$, and $k$. There are at most $3/\varsigma$ steps. We choose $C_2$ so large that $1+3C_3\sqrt\Lambda\le\Lambda$ for all $t\ge2$ and $M\ge1$. Induction on $i$ then gives $f(z_i)\ge-\Lambda-1-3C_3\sqrt\Lambda\ge-2\Lambda$ for all $i$. The same inequality with the roles of $z_i$ and $z_{i+1}$ exchanged gives $f(z_i)\ge f(z_{i+1})-C_3\varsigma\sqrt\Lambda$. Hence $\abs{f(z_i)-f(y)}\le1+3C_3\sqrt\Lambda$ for all $i$. Every $x$ with $\abs{x-y}\le2$ lies within $\varsigma$ of some $z_i$, and $\abs{f'}\le\varsigma^{-1}$. Since $\beta_s(y)\ge t^{-M}$ implies $f(y)\ge-\Lambda$, the proof is complete.
\end{proof}

\begin{proposition}\label{prop:J}
There exists $C<+\infty$ such that for all $t\ge2$, $p\ge1$, and $0\le a<b\le t$,
\[
\norm{J(a,b)}_p\le e^{C\sqrt{\log t}+Cp}.
\]
\end{proposition}

\begin{proof}
\emph{Step 1: a tail bound.} We show that there is a constant $C_0$ such that for all integers $M\in[1,t]$,
\begin{equation}\label{eq:Jtail}
\PP\big(\abs{J(a,b)}>e^{C_0\sqrt{M\log t}}\big)\le C_0t^{-M}.
\end{equation}
By~\eqref{eq:JD}, the times $s\in[0,1]\cup[t-1,t]$ contribute at most $C$. Let $s\in[1,t-1]$, let $\mathcal G_s$ be the event of Lemma~\ref{lem:osc} with $M+2$ in place of $M$, and let $x<y<x+2$. Put $\rho\defeq\alpha_s/\beta_s$. Suppose that $\mathcal G_s$ holds, that $\abs y\le t^3$, and that $\beta_s(y)\ge t^{-M-2}$. Then $\beta_s(x)\beta_s(y)\le e^{C\sqrt{M\log t}}\beta_s(z)^2$ for all $z\in[x,y]$, and therefore
\[
D_s(x,y)=\beta_s(x)\beta_s(y)\int_x^y\abs{\rho'(z)}\,dz\le e^{C\sqrt{M\log t}}\int_x^y\beta_s(z)^2\abs{\rho'(z)}\,dz=e^{C\sqrt{M\log t}}\int_x^yw_s(z)\,dz .
\]
Integrating over $x<y<x+2$ gives at most $2e^{C\sqrt{M\log t}}\int w_s$. By~\eqref{eq:flux}, the integral of this bound over $s$ is at most $4\nu^{-1}e^{C\sqrt{M\log t}}$.

The other pairs contribute a remainder with expectation at most $Ct^{-M}$. The pairs with $\beta_s(y)<t^{-M-2}$ contribute at most $2t^{-M-2}$ at each time, because $D_s(x,y)\le\alpha_s(x)\beta_s(y)$ and $\int\alpha_s=1$. The pairs with $\abs y>t^3$ contribute at most $\int_{\abs y>t^3}\beta_s(y)\,dy$. By~\eqref{eq:trick}, the expectation of this integral is at most $e^{Ct}$ times a power of the probability under $\br_b$ that $\abs{\gamma(s)}>t^3$. It is thus at most $Ce^{Ct-ct^5}\le Ct^{-M-2}$, since $M\le t$. Finally, on the complement of $\mathcal G_s$ the contribution is at most $1$, and this event has probability at most $Ct^{-M-2}$. Integrating over $s$ and applying Markov's inequality to the remainder gives~\eqref{eq:Jtail}.

\emph{Step 2: moments.} Let $M_\ast$ be the smallest integer with $M_\ast\ge\log t$. Then $M_\ast\le t$. We may increase $C_0$ so that $\abs{J(a,b)}\le\norm{\Phi'}_\infty t\le t^{C_0}\le e^{C_0\sqrt{M_\ast\log t}}$. By~\eqref{eq:Jtail},
\[
\EE\big[\abs{J(a,b)}^p\big]\le e^{C_0p\sqrt{\log t}}+\sum_{M=1}^{M_\ast-1}e^{C_0p\sqrt{(M+1)\log t}}\,C_0t^{-M}.
\]
Since $C_0p\sqrt{2M\log t}\le C_0^2p^2+\frac12M\log t$, the sum is at most $C_0e^{C_0^2p^2}\sum_{M\ge1}t^{-M/2}\le Ce^{Cp^2}$. The claim follows by taking the power $1/p$.
\end{proof}

\subsection{Increments, displacement, and independence}

\begin{lemma}\label{lem:increments}
For all $t\ge2$, $p\ge1$, and $0\le\ell\le t$,
\[
\norm{F(\ell)-F(0)}_{2p}\le e^{C\sqrt{\log t}+Cp}\,\ell^{1/2}.
\]
\end{lemma}

\begin{proof}
Let $u(\ell)\defeq\EE[\abs{F(\ell)-F(0)}^{2p}]$. Lemma~\ref{lem:ibp} with $\Psi(w)=\abs w^{2p}$, H\"older's inequality, and Proposition~\ref{prop:J} give
\[
u'(\ell)\le4p^2\,\EE\big[\abs{F(\ell)-F(0)}^{2p-2}\abs{J(0,\ell)}\big]\le4p^2\,u(\ell)^{1-1/p}\,e^{C\sqrt{\log t}+Cp}.
\]
Hence $(u^{1/p})'\le4p\,e^{C\sqrt{\log t}+Cp}$. Since $u(0)=0$, integration gives the claim.
\end{proof}

\begin{lemma}\label{lem:exit}
\begin{enumerate}
\item[(i)] Let $0<s\le t$ and $v>0$. Then
\[
\EE\big[\bigpol{\one_{\{\abs{\gamma(s)}\ge v\}}}_0\big]\le2e^{-v^2/(4\nu t)}+4\,\PP\Big(\abs{\overline F(0)}\ge\frac{v^2}{8t}\Big).
\]
\item[(ii)] For all $p\ge1$ and $m>0$,
\[
\EE\big[\bigpol{\one_{\{\max_{0\le s\le t}\abs{\gamma(s)}>m\}}}_0\big]\le\bigg(\frac{C\,t\,(p+N(2p))}{m^2}\bigg)^{4p}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $D(\gamma)$ be a linear combination of values of $\gamma$ that is centered Gaussian under $\br_0$, with variance $\nu\sigma^2>0$. We first show that for all $v>0$,
\begin{equation}\label{eq:linear}
\EE\big[\bigpol{\one_{\{\abs{D(\gamma)}\ge v\}}}_0\big]\le2e^{-v^2/(4\nu\sigma^2)}+4\,\PP\Big(\abs{\overline F(0)}\ge\frac{v^2}{8\sigma^2}\Big).
\end{equation}
Let $g(r)$ be the covariance of $\gamma(r)$ and $D(\gamma)$ under $\br_0$, and let $\theta\defeq v/(\nu\sigma^2)$. By the Cameron--Martin formula,
\[
\pol{e^{\theta D(\gamma)}}_0=\frac{\br_0[e^{H(\gamma)/\nu+\theta D(\gamma)}]}{Z(0)}=\exp\Big(\frac{\nu\theta^2\sigma^2}2+\frac{\widetilde F-F(0)}\nu\Big),\qquad\widetilde F\defeq\nu\log\br_0\big[e^{H(\gamma+\theta g)/\nu}\big].
\]
Since shears preserve the distribution of $\xi$, the variable $\widetilde F$ has the same distribution as $F(0)$, and in particular the same mean. Markov's inequality gives
\[
\pol{\one_{\{D(\gamma)\ge v\}}}_0\le\exp\Big(-\frac{v^2}{2\nu\sigma^2}+\frac{\widetilde F-F(0)}\nu\Big).
\]
If $\widetilde F-F(0)\le v^2/(4\sigma^2)$, the right-hand side is at most $e^{-v^2/(4\nu\sigma^2)}$. The complementary event has probability at most $2\,\PP(\abs{\overline F(0)}\ge v^2/(8\sigma^2))$. The same bound holds for $-D$, which proves~\eqref{eq:linear}.

(i) Take $D(\gamma)=\gamma(s)$. Its variance under $\br_0$ is at most $\nu s\le\nu t$.

(ii) For $i\ge0$ and $1\le k\le2^i$, let $D_{i,k}(\gamma)$ be the value of $\gamma$ at the midpoint of the interval $[(k-1)t2^{-i},kt2^{-i}]$ minus the average of its values at the two endpoints. In the free case and in the pinned case, $D_{i,k}(\gamma)$ is centered Gaussian under $\br_0$ with variance $\nu t2^{-i-2}$. The expansion of $\gamma$ in the Schauder basis gives
\[
\max_{0\le s\le t}\abs{\gamma(s)}\le\abs{\gamma(t)}+\sum_{i\ge0}\max_{1\le k\le2^i}\abs{D_{i,k}(\gamma)}.
\]
Since $\sum_{i\ge0}2^{-i/4}<13/2$, the event $\{\max\abs\gamma>m\}$ implies that $\abs{\gamma(t)}\ge m/2$ or that $\abs{D_{i,k}(\gamma)}\ge m2^{-i/4}/13$ for some $i$ and $k$. We apply~\eqref{eq:linear} to each of these events. Markov's inequality gives $\PP(\abs{\overline F(0)}\ge u)\le(N(2p)/u)^{4p}$, and $e^{-u}\le(4p/u)^{4p}$ for $u>0$. The left-hand side of~(ii) is thus at most
\[
\bigg(\frac{Ct(p+N(2p))}{m^2}\bigg)^{4p}\bigg(1+\sum_{i\ge0}2^i\,2^{-2pi}\bigg)\le3\bigg(\frac{Ct(p+N(2p))}{m^2}\bigg)^{4p}.\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:recursion}
For all $t\ge2$, $p\ge1$, and $1\le m\le t/2-1$,
\begin{equation}\label{eq:recursion}
N(p)\le e^{C\sqrt{\log t}+Cp}\,m^{1/2}+\frac{C\,t\,(p+N(2p))\,N(2p)}{m^2} .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: two distant polymers.} Let $\ell\defeq2m+2\le t$. Let $T_\ell$ denote the variable $F(0)$ computed in the environment translated in space by $\ell$. In the free case, $T_\ell=F(\ell)$, and $\norm{T_\ell-F(0)}_{2p}\le e^{C\sqrt{\log t}+Cp}\ell^{1/2}$ by Lemma~\ref{lem:increments}. In the pinned case, $T_\ell=A(0,\ell;t,\ell)$, and
\[
T_\ell-F(0)=\big(A(0,\ell;t,\ell)-A(0,\ell;t,0)\big)+\big(A(0,\ell;t,0)-A(0,0;t,0)\big).
\]
Lemma~\ref{lem:increments} applies to the second difference. By reversal of time and translation, it also applies to the first one. In both cases,
\begin{equation}\label{eq:twofar}
\norm{T_\ell-F(0)}_{2p}\le e^{C\sqrt{\log t}+Cp}\,m^{1/2}.
\end{equation}

\emph{Step 2: independent copies.} Let $\xi'$ and $\xi''$ be independent copies of $\xi$. Let $F_\ast$ be the variable $F(0)$ computed with the noise $\xi$ in the strip $[0,t]\times[-m-1,m+1]$ and the noise $\xi'$ outside this strip. Let $T_\ast$ be the variable $T_\ell$ computed with the noise $\xi$ in the strip $[0,t]\times[\ell-m-1,\ell+m+1]$ and the noise $\xi''$ outside this strip. The two strips have disjoint interiors. Hence $F_\ast$ and $T_\ast$ are independent, and both have the distribution of $F(0)$. By Jensen's inequality,
\begin{equation}\label{eq:indep}
N(p)=\norm{F_\ast-\EE[F_\ast]}_{2p}\le\norm{F_\ast-T_\ast}_{2p}\le\norm{F(0)-T_\ell}_{2p}+2\,\norm{F(0)-F_\ast}_{2p} .
\end{equation}

\emph{Step 3: comparison of $F(0)$ and $F_\ast$.} Let $q$ be the probability of $\{\max_s\abs{\gamma(s)}\le m\}$ under $\pol\cdot_0$, and let $q_\ast$ be the same probability in the environment of $F_\ast$. Since $\varphi$ is supported in $[-1,1]$, the energy of a path that stays in $[-m,m]$ is the same in both environments. Hence $qe^{F(0)/\nu}=q_\ast e^{F_\ast/\nu}$, and $F(0)-F_\ast=\nu\log(q_\ast/q)$. On the event $\{q\ge\frac12,\,q_\ast\ge\frac12\}$, this difference is at most $\nu\log2$ in absolute value. By Lemma~\ref{lem:exit}~(ii), the complement has probability at most
\[
2\,\PP(1-q>\tfrac12)\le4\,\EE[1-q]\le4\bigg(\frac{C\,t\,(p+N(2p))}{m^2}\bigg)^{4p}.
\]
By H\"older's inequality and $\norm{F(0)-F_\ast}_{4p}\le2N(2p)$, we get
\[
\norm{F(0)-F_\ast}_{2p}\le\nu\log2+2N(2p)\cdot4^{1/(4p)}\,\frac{C\,t\,(p+N(2p))}{m^2}.
\]
Inserting this bound and~\eqref{eq:twofar} into~\eqref{eq:indep} gives~\eqref{eq:recursion}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:one} and of Theorem~\ref{thm:initial}~(i)}

The four statements are proved in both cases.

\emph{Moments.} We show that for all $t\ge2$ and $p\ge1$,
\begin{equation}\label{eq:moments}
N(p)\le t^{1/3}e^{C\sqrt{\log t}+Cp}.
\end{equation}
By~\eqref{eq:apriori}, this holds on bounded time intervals and for $p\ge\log t$, because then $t^{1/6}\le e^{p/6}$. We may thus assume that $t$ is large and that $p\le\log t$. We first show that
\begin{equation}\label{eq:contract}
N(p)\le e^{C\sqrt{\log t}+Cp}\,t^{1/5}\,N(2p)^{2/5}\qquad(1\le p\le\log t).
\end{equation}
If $N(2p)\le t^{1/3}$, then $N(p)\le N(2p)=N(2p)^{3/5}N(2p)^{2/5}\le t^{1/5}N(2p)^{2/5}$. Suppose that $N(2p)>t^{1/3}$, and choose
\[
m\defeq\big(t\,N(2p)^2\big)^{2/5}.
\]
Then $m\ge1$, and $m\le Cp^{2/5}t^{4/5}\le t/2-1$ by~\eqref{eq:apriori}. Since $m^{1/2}=t^{1/5}N(2p)^{2/5}$ and $tN(2p)^2/m^2=t^{1/5}N(2p)^{2/5}$, Proposition~\ref{prop:recursion} gives~\eqref{eq:contract}.

The exponent $\frac13$ is the fixed point of this relation: if $N(p)$ and $N(2p)$ are of order $t^x$, then~\eqref{eq:contract} gives $x\le\frac15+\frac25x$, that is, $x\le\frac13$. The doubling of $p$ at each step is harmless, because the factor $e^{Cp}$ is then raised to the powers $(2\cdot\frac25)^i$, whose sum is finite.

Let $n$ be the smallest integer with $2^np>\log t$. Iterating~\eqref{eq:contract} $n$ times gives
\[
\log N(p)\le\sum_{i=0}^{n-1}\Big(\frac25\Big)^i\Big(\frac{\log t}5+C\sqrt{\log t}+C2^ip\Big)+\Big(\frac25\Big)^n\log N(2^np).
\]
The sum is at most $\frac13\log t+\frac53C\sqrt{\log t}+5Cp$, because $\sum(2/5)^i=5/3$ and $\sum(4/5)^i=5$. Moreover, $\log N(2^np)\le C\log t$ by~\eqref{eq:apriori}, and $(2/5)^n\le2^{-n}\le p/\log t$. The last term is therefore at most $Cp$, which proves~\eqref{eq:moments}. This gives Theorem~\ref{thm:one}~(i).

\emph{Increments.} Lemma~\ref{lem:increments} and stationarity give Theorem~\ref{thm:one}~(ii).

\emph{Transverse displacement.} By Lemma~\ref{lem:exit}~(ii) and~\eqref{eq:moments}, there is a constant $C_1$ such that for all $p\ge1$ and $r\ge1$,
\[
\EE\big[\bigpol{\one_{\{\max_{0\le s\le t}\abs{\gamma(s)}>r\,t^{2/3}e^{C_1\sqrt{\log t}}\}}}_0\big]\le\big(r^{-2}e^{C_1p}\big)^{4p}.
\]
If $r\ge e^{C_1}$, we take $p=(\log r)/C_1$, and the right-hand side is $e^{-4(\log r)^2/C_1}$. If $r<e^{C_1}$, the bound of Theorem~\ref{thm:one}~(iii) holds trivially for $C$ large enough.

\emph{Lower bound.} Suppose that $\widehat\varphi\defeq\int_\R\varphi\neq0$, and let $V\defeq\Var F(0)$. For $m\ge1$, let $X\defeq\xi([0,t]\times[-m,m])$, which is a centered Gaussian variable with variance $2mt$. The Gaussian integration by parts gives
\begin{equation}\label{eq:strip}
\Cov(F(0),X)=\EE\Big[\Bigpol{\int_0^t\int_{-m}^m\varphi(\gamma(s)-z)\,dz\,ds}_0\Big] .
\end{equation}
The inner integral equals $\widehat\varphi$ if $\abs{\gamma(s)}\le m-1$, and it is at most $\norm\varphi_1$ in absolute value. By Lemma~\ref{lem:exit}~(i) and Chebyshev's inequality,
\[
\EE\big[\bigpol{\one_{\{\abs{\gamma(s)}>m-1\}}}_0\big]\le2e^{-(m-1)^2/(4\nu t)}+\frac{256\,t^2V}{(m-1)^4} .
\]
There is a constant $C_2$, depending only on $\nu$ and $\varphi$, such that for $m\defeq1+C_2t^{1/2}(1+V^{1/4})$ the right-hand side is at most $\abs{\widehat\varphi}/(4\norm\varphi_1)$. Then~\eqref{eq:strip} gives $\abs{\Cov(F(0),X)}\ge\abs{\widehat\varphi}t/2$, and the Cauchy--Schwarz inequality yields
\[
V\ge\frac{\Cov(F(0),X)^2}{\Var X}\ge\frac{\widehat\varphi^2\,t}{8m}\ge\frac{c\,t^{1/2}}{1+V^{1/4}} .
\]
If $V\le1$, then $V\ge ct^{1/2}/2$. If $V>1$, then $2V^{5/4}\ge ct^{1/2}$. In both cases $V\ge ct^{2/5}$, which is Theorem~\ref{thm:one}~(iv).\qed

\subsection{Proof of Theorem~\ref{thm:initial}~(ii)}

By translation in space, we may assume that $x=0$. Subtracting the constant $h_0(0)$, we may also assume that $\abs{h_0(y)}\le K(1+\abs y)$. In this proof, the constants may also depend on $K$. Let $\overline A(y)\defeq A(0,y;t,0)-\EE[A_t]$, and let $\mu$ be the probability measure on $\R$ with density proportional to $g_{\nu t}(y)e^{h_0(y)/\nu}$. By the Feynman--Kac formula and reversal of time, the variable $h(t,0)-\EE[A_t]-\nu\log\int_\R g_{\nu t}(y)e^{h_0(y)/\nu}\,dy$ has the same distribution as
\[
\mathcal R\defeq\nu\log\int_\R e^{\overline A(y)/\nu}\,\mu(dy).
\]
We bound $\mathcal R$ from below and from above.

\emph{Lower bound.} Jensen's inequality gives $\mathcal R\ge\int\overline A\,d\mu$. By~\eqref{eq:moments} in the pinned case, the norm $\norm\cdot_{2p}$ of $\int\overline A\,d\mu$ is at most $t^{1/3}e^{C\sqrt{\log t}+Cp}$.

\emph{Upper bound.} Let $R\ge1$ and $S\defeq\sup_{\abs y\le R}\abs{\overline A(y)}$. For $q\ge2$, Lemma~\ref{lem:increments} and the decomposition of an interval $[i,i+1]$ along dyadic points give
\[
\Big\lVert\sup_{i\le y\le i+1}\abs{\overline A(y)-\overline A(i)}\Big\rVert_{2q}\le\sum_{k\ge1}2^{k/(2q)}\,e^{C\sqrt{\log t}+Cq}\,2^{-k/2}\le e^{C\sqrt{\log t}+Cq}.
\]
With~\eqref{eq:moments}, this yields $\norm S_{2q}\le(2R+2)^{1/(2q)}\,t^{1/3}e^{C\sqrt{\log t}+Cq}$. Moreover, $\mathcal R\le S+\nu\log(1+T)$ with $T\defeq\int_{\abs y>R}e^{\overline A(y)/\nu}\,\mu(dy)$. By~\eqref{eq:apriori},
\[
\EE[T]\le e^{Ct}\,\mu(\{\abs y>R\})\le e^{Ct}\cdot Ce^{C\sqrt t}\int_{\abs y>R}g_{\nu t}(y)\,e^{K\abs y/\nu}\,dy .
\]
We choose $R=C't$ with a constant $C'$ so large that $\EE[T]\le1$. Since $\log(1+T)\le2p\,T^{1/(2p)}$, we get $\norm{\log(1+T)}_{2p}\le2p$. Finally, take $q\defeq\max\{2,p,\sqrt{\log t}\}$. Then $(2R+2)^{1/(2q)}\le e^{C\sqrt{\log t}}$, so that $\norm S_{2p}\le\norm S_{2q}\le t^{1/3}e^{C\sqrt{\log t}+Cp}$. The two bounds give $\norm{\mathcal R}_{2p}\le t^{1/3}e^{C\sqrt{\log t}+Cp}$.\qed

\subsection{Random kicks: proof of Theorem~\ref{thm:kickone}}\label{sec:kickone}

Let $t\ge2$ be an integer. After reversal of time, the energy of a path is $H(\gamma)=\sum_{i=0}^{t-1}\omega_i(\gamma(i))$, where the fields $\omega_i$ are independent, centered, Gaussian, and stationary with covariance function $\Phi$. All integrals over time in~\eqref{eq:covone} and in the definition of $J$ are replaced by sums over $i\in\{0,\dots,t-1\}$. The distribution of the energy is invariant under the maps $(i,z)\mapsto(i,z-g(i))$. The proofs of Lemmas~\ref{lem:ibp}, \ref{lem:increments}, and~\ref{lem:exit}, of Proposition~\ref{prop:recursion}, and of the bounds~\eqref{eq:moments} and~\eqref{eq:strip} use only this invariance, the independence of the noise in disjoint strips, and Proposition~\ref{prop:J}, except at two places.
\begin{itemize}
\item The pinned case of Proposition~\ref{prop:recursion} also uses the reversal of time. Here the starting point is kicked and the endpoint is not. The kick at time $0$ contributes the constant $\omega_0(a)$ to $F(a)$, and $F(a)-\omega_0(a)$ contains only the kicks at the times $1,\dots,t-1$. Its distribution is invariant under reversal of time. Hence the first difference in the pinned case has the same distribution as $(F(\ell)-\omega_0(\ell))-(F(0)-\omega_0(0))$. Since $\norm{\omega_0(\ell)-\omega_0(0)}_{2p}\le C\sqrt p$, the bound~\eqref{eq:twofar} still holds.
\item The statement~(ii) of the theorem concerns the function $x\mapsto A(0,x;t,y)$, whose argument $x$ is the endpoint that is not kicked. By the same reversal of time, its increments have the distribution of the increments of $a\mapsto F(a)-\omega_0(a)$ in the pinned case. Lemmas~\ref{lem:ibp} and~\ref{lem:increments} hold for this function with the same proofs, if the term $i=0$ is omitted in $J$.
\end{itemize}
It remains to prove Proposition~\ref{prop:J} for the kicks. The identity for the total flux in Lemma~\ref{lem:flux} is replaced by a count of the first meetings.

Fix $0\le a<b\le t$. For $1\le i\le t-1$, let $\alpha_i$ and $\beta_i$ be the densities of $\gamma(i)$ under $\pol\cdot_a$ and $\pol\cdot_b$, and let $D_i(x,y)\defeq\alpha_i(x)\beta_i(y)-\alpha_i(y)\beta_i(x)$ for $x<y$.

\begin{lemma}\label{lem:meeting}
Let $1\le i\le t-1$ and $x<y$. Let $q_i(x,y)$ be the probability under $\pol\cdot_{a,b}$, given $\gamma(i)=x$ and $\gamma'(i)=y$, that the two paths meet in $\mathopen]i,i+1]$. Then $D_i\ge0$, and
\begin{equation}\label{eq:meetings}
\sum_{i=1}^{t-1}\iint_{x<y}D_i(x,y)\,q_i(x,y)\,dx\,dy\le1 .
\end{equation}
Moreover, with $z\defeq(x+y)/2$,
\begin{equation}\label{eq:qlower}
q_i(x,y)\ge\frac18\,e^{-(x-y)^2/\nu}\bigg(\frac{\beta_i(z)^2}{\beta_i(x)\,\beta_i(y)}\,e^{(\omega_i(x)+\omega_i(y)-2\omega_i(z))/\nu}\bigg)^2 .
\end{equation}
\end{lemma}

\begin{proof}
\emph{First meetings.} Exchange the two paths after their first meeting, as in the proof of Lemma~\ref{lem:flux}. The density at $(x,y)$ of the pairs that have met before time $i$ is equal to the density at $(y,x)$ of the pairs that have met before time $i$. Since $a<b$ and $x<y$, all pairs with $\gamma(i)=y$ and $\gamma'(i)=x$ have met. Hence $D_i(x,y)$ is the density at $(x,y)$ of the pairs that have not met before time $i$. The summand in~\eqref{eq:meetings} is thus the probability that the first meeting takes place in $\mathopen]i,i+1]$, and these events are disjoint.

\emph{Lower bound.} Let $U_i(x)$ be the weight of the times after $i$ for a path that is at $x$ at time $i$, without the kick at time $i$. In the pinned case with $i=t-1$, the two paths end at the same point and $q_i=1$. In this case, $U_i$ is a Gaussian density centered at $0$, and $U_i(z)^2/(U_i(x)U_i(y))=e^{(x-y)^2/(4\nu)}$. In all other cases, $U_i(x)=\int g_\nu(u-x)\widetilde U(u)\,du$ for a positive function $\widetilde U$, and the density of $\gamma(i+1)$ given $\gamma(i)=x$ is $m_x(u)\defeq g_\nu(u-x)\widetilde U(u)/U_i(x)$. The paths meet if $\gamma(i+1)\ge\gamma'(i+1)$. With $\kappa\defeq\min\{m_x,m_y\}$, we get
\[
q_i(x,y)\ge\iint_{u\ge v}m_x(u)m_y(v)\,du\,dv\ge\iint_{u\ge v}\kappa(u)\kappa(v)\,du\,dv=\frac12\Big(\int\kappa\Big)^2 .
\]
By the Cauchy--Schwarz inequality, $(\int\sqrt{m_xm_y})^2\le\int\min\{m_x,m_y\}\int\max\{m_x,m_y\}\le2\int\kappa$. The identity
\begin{equation}\label{eq:mid}
\sqrt{g_\nu(u-x)\,g_\nu(u-y)}=e^{-(x-y)^2/(8\nu)}g_\nu(u-z)
\end{equation}
gives $\int\sqrt{m_xm_y}=e^{-(x-y)^2/(8\nu)}\,U_i(z)/\sqrt{U_i(x)U_i(y)}$. Therefore, in all cases,
\[
q_i(x,y)\ge\frac18\,e^{-(x-y)^2/(2\nu)}\bigg(\frac{U_i(z)^2}{U_i(x)\,U_i(y)}\bigg)^2 .
\]
Finally, $\beta_i=c_b\,p_i\,e^{\omega_i/\nu}U_i$, where $p_i$ is the weight of the times before $i$, without the kick at time $i$. It has the form $p_i(x)=\int g_\nu(x-u)\,\varrho(du)$ for a positive measure $\varrho$. By~\eqref{eq:mid} and the Cauchy--Schwarz inequality, $p_i(z)^2\le e^{(x-y)^2/(4\nu)}p_i(x)p_i(y)$. Expressing $U_i$ by $\beta_i$, $p_i$, and $\omega_i$ gives~\eqref{eq:qlower}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:J} for the kicks]
Lemma~\ref{lem:osc} holds for $\beta_i$ with $1\le i\le t-1$, with the same proof. The function $\eta$ vanishes at all integers except $i$. Hence $X_j=\omega_i(x+j)-\omega_i(x)-j\omega_i'(x)$ does not depend on the path, and~\eqref{eq:tail} is a Gaussian bound. Moreover, for every $M\ge1$, with probability at least $1-Ct^{-M}$, we have $\abs{\omega_i(x)-\omega_i(y)}\le C\sqrt{M\log t}$ for all $\abs y\le t^3$ and $\abs{x-y}\le2$.

As in~\eqref{eq:JD}, the definition of $J$ gives $\abs{J(a,b)}\le\norm{\Phi'}_\infty(1+\sum_{i=1}^{t-1}\iint_{x<y<x+2}D_i(x,y)\,dx\,dy)$, where the first term bounds the contribution of $i=0$. Let $1\le M\le t$. On the intersection of the two events above with $M+2$ in place of $M$, if $\abs y\le t^3$ and $\beta_i(y)\ge t^{-M-2}$, then~\eqref{eq:qlower} gives $q_i(x,y)\ge e^{-C\sqrt{M\log t}}$ for $x<y<x+2$. By~\eqref{eq:meetings}, these pairs contribute at most $e^{C\sqrt{M\log t}}$ to the sum. The other pairs are treated as in the proof of Proposition~\ref{prop:J}. This proves~\eqref{eq:Jtail}, and Step~2 of that proof applies without change.
\end{proof}

In the lower bound, $X$ is replaced by $\sum_{i=0}^{t-1}\int_{-m}^m\omega_i(z)\,dz$, whose variance is at most $2mt\int\abs\Phi$, and $\varphi$ is replaced by $\Phi$ in~\eqref{eq:strip}, with $\int\Phi=(\int\varphi)^2$. As $\Phi$ is supported in $[-2,2]$, the inner integral equals $\int\Phi$ if $\abs{\gamma(i)}\le m-2$, and $m-1$ is replaced by $m-2$ in the rest of the argument. This completes the proof of Theorem~\ref{thm:kickone}.\qed

\section{Preliminaries}\label{sec:prelim}

This section gathers the notation and baseline tools used throughout the proof of Theorem~\ref{thm:main}: our sub-exponential and sub-Gaussian tail notation $O_r(\vartheta)$, basic composition and concatenation identities for unnormalized partition functions, an a priori linear bound (Lemma~\ref{lem:crude}) establishing the existence of $\lambda$ and allowing us to normalize to $\lambda=0$, a uniform maximal inequality for sums of independent random arrays along lattice paths (Lemma~\ref{lem:arrays}), and the modified Poincar\'e inequality of Falik--Samorodnitsky and Bena\"im--Rossignol (Lemma~\ref{lem:br}).

Throughout, Assumption~\ref{ass} is in force. The symbols $C\ge1$ and $c\in\mathopen]0,1]$ denote constants that may change from line to line and depend only on $d$, $B$, and any explicitly indicated parameters; in particular, they never depend on $\nu$.

\subsection{Exponential bounds}

For a random variable $X$, $\vartheta>0$, and $r\in\{1,2\}$, we write $X\le O_r(\vartheta)$ if $\EE[\exp((X_+/\vartheta)^r)]\le2$, where $X_+\defeq\max\{X,0\}$, and $X\le a+O_r(\vartheta)$ if $X-a\le O_r(\vartheta)$. We record the following elementary properties. If $X\le O_r(\vartheta)$, then $\PP(X\ge x)\le2e^{-(x/\vartheta)^r}$ for all $x\ge0$ and $\EE[X_+^p]^{1/p}\le C(p)\vartheta$ for all $p\ge1$. Conversely, if $\PP(X\ge\vartheta x)\le ae^{-x^r}$ for all $x\ge0$, then $X\le O_r(C(a)\vartheta)$. Every deterministic constant $a\ge0$ satisfies $a\le O_1(2a)$. By convexity,
\begin{equation}\label{eq:Osum}
X_j\le O_1(\vartheta_j)\text{ for all }j\quad\Longrightarrow\quad\sum_jX_j\le O_1\Big(\sum_j\vartheta_j\Big),
\end{equation}
and an average $\int X_a\,\mu(da)$ against any probability measure $\mu$ satisfies $\int X_a\,\mu(da)\le O_1(\vartheta)$ whenever $X_a\le O_1(\vartheta)$ for all $a$. By the union bound, for any finite index set $\mathcal I$, integer $d'\ge1$, and $\eta>0$,
\begin{equation}\label{eq:Omax}
X_j\le O_1(\vartheta)\ (j\in\mathcal I)\ \Longrightarrow\ \max_{j\in\mathcal I}X_j\le O_1\big(C\vartheta\log(2+\abs{\mathcal I})\big),
\end{equation}
\begin{equation}\label{eq:Osup}
X_q\le O_1(\vartheta)\ (q\in\Z^{d'})\ \Longrightarrow\ \sup_{q\in\Z^{d'}}\big(X_q-\eta\vartheta\abs q^2\big)\le O_1(C(d',\eta)\vartheta).
\end{equation}

\subsection{Partition functions}

For integers $s<t$ and $x,y\in\R^d$, define the unnormalized path measure $\bZ_{s,x}^{t,y}$ by
\[
\bZ_{s,x}^{t,y}[\Phi]\defeq g_{\nu(t-s)}(y-x)\,\br_{s,x}^{t,y}\big[\Phi(\gamma)\,e^{H_{s,t}(\gamma)/\nu}\big]
\]
for nonnegative measurable functionals $\Phi$, and set $Z(s,x;t,y)\defeq\bZ_{s,x}^{t,y}[1]$. The polymer Gibbs measure from $(s,x)$ to $(t,y)$ is the normalized probability measure $\bZ_{s,x}^{t,y}/Z(s,x;t,y)$, whose expectation we denote by $\pol\cdot$. By the Markov property of the Brownian bridge,
\begin{equation}\label{eq:markov}
\bZ_{s,x}^{t,y}[\Phi\Psi]=\int_{\R^d}\bZ_{s,x}^{r,w}[\Phi]\,\bZ_{r,w}^{t,y}[\Psi]\,dw,\qquad s<r<t,
\end{equation}
whenever $\Phi$ depends only on $\gamma|_{[s,r]}$ and $\Psi$ only on $\gamma|_{[r,t]}$. Comparing definitions gives
\begin{equation}\label{eq:ZA}
\nu\log Z(s,x;t,y)=A(s,x;t,y)-\frac{\abs{y-x}^2}{2(t-s)}-\frac{d\nu}2\log(2\pi\nu(t-s)),
\end{equation}
whose final term has modulus at most $C(1+\log(t-s))$, since $\nu\in\mathopen]0,1]$. Given integers $s=r_0<r_1<\dots<r_J=t$ and unit cubes $q_1,\dots,q_{J-1}\subset\R^d$ of side length $1$, restricting the repeated integral in~\eqref{eq:markov} over $w_j=\gamma(r_j)$ to $w_j\in q_j$ and applying Jensen's inequality to the logarithm yields
\begin{equation}\label{eq:jensen}
A(s,x;t,y)\ge\int_{q_1\times\dots\times q_{J-1}}\sum_{j=1}^J\Big(A(r_{j-1},w_{j-1};r_j,w_j)-\frac{\abs{w_j-w_{j-1}}^2}{2(r_j-r_{j-1})}\Big)dw-C\sum_{j=1}^J\big(1+\log(r_j-r_{j-1})\big)
\end{equation}
with $w_0=x$ and $w_J=y$. If instead of the uniform measure on unit cubes we integrate against the distribution of $\gamma(s)$ under the Brownian bridge from $(0,0)$ to $(s+t,0)$, Jensen's inequality and~\eqref{eq:shear} give superadditivity of the mean:
\begin{equation}\label{eq:superadd}
\EE[A_{s+t}]\ge\EE[A_s]+\EE[A_t].
\end{equation}

For $i\in\Z$ and $k,k'\in\Z^d$, define the local one-step control variable
\begin{equation}\label{eq:m}
\mm_i(k,k')\defeq\sup_{x\in k+[0,1]^d,\ y\in k'+[0,1]^d}\max\Big\{-A_i(x,y),\ \frac\nu2\log\br_{i-1,x}^{i,y}\big[e^{2H_i(\gamma)/\nu}\big],\ 0\Big\}.
\end{equation}
By Assumption~\ref{ass}~(3) and~(4), $\EE[e^{\mm_i(k,k')}]\le B$, and hence $\mm_i(k,k')\le O_1(C)$. By the Cauchy--Schwarz inequality, $\abs{A_i}\le\mm_i(k,k')$ on $(k+[0,1]^d)\times(k'+[0,1]^d)$.

\begin{lemma}[A priori bound]\label{lem:crude}
For all integers $t\ge1$ and all $k,k'\in\Z^d$,
\[
\sup_{x\in k+[0,1]^d,\ y\in k'+[0,1]^d}\abs{A(0,x;t,y)}\le O_1(Ct).
\]
The function $A(0,\cdot;t,\cdot)$ is almost surely continuous, and $\lambda\defeq\lim_{t\to+\infty}\EE[A_t]/t=\sup_{t\ge1}\EE[A_t]/t$ exists with $\abs\lambda\le C$.
\end{lemma}

\begin{proof}
By~\eqref{eq:shear} we may assume $k=k'=0$. Let $\gamma$ be a Brownian bridge from $(0,x)$ to $(t,y)$ and $\gamma^\circ$ one from $(0,0)$ to $(t,0)$, and let $j_i\in\Z^d$ be the index satisfying $\gamma(i)\in j_i+[0,1[^d$. Conditionally on the positions at integer times, the unit-interval energies contribute the factors $e^{A_i(\gamma(i-1),\gamma(i))/\nu}$.

\emph{Lower bound.} By Jensen's inequality, $-A(0,x;t,y)\le\br_{0,x}^{t,y}[\sum_i\mm_i(j_{i-1},j_i)]$. Since $\gamma(i)-\gamma^\circ(i)\in[0,1]^d$ for $x,y\in[0,1[^d$, the index $j_i$ differs from the corresponding index of $\gamma^\circ(i)$ by an element of $\{0,1\}^d$, outside a null set. Hence $-A(0,x;t,y)$ is bounded above by the $\br_{0,0}^{t,0}$-expectation of a sum of $4^dt$ variables $\mm_i$ that does not depend on $x$ and $y$, which is at most $O_1(Ct)$ by~\eqref{eq:Osum}.

\emph{Upper bound.} Let $\pi(j)$ be the probability that the bridge from $(0,x)$ to $(t,y)$ visits the cubes indexed by $j=(j_1,\dots,j_{t-1})$, with $j_0=j_t=0$. Because $\nu\in\mathopen]0,1]$, subadditivity $(\sum_ja_j)^\nu\le\sum_ja_j^\nu$ for $a_j\ge0$ gives
\[
e^{A(0,x;t,y)}\le\Big(\sum_j\pi(j)\,e^{\sum_i\mm_i(j_{i-1},j_i)/\nu}\Big)^\nu\le\sum_j\pi(j)^\nu\,e^{\sum_i\mm_i(j_{i-1},j_i)} .
\]
The joint density of the positions at integer times is $\prod_ig_\nu(z_i-z_{i-1})/g_{\nu t}(y-x)$, and $\abs{z_i-z_{i-1}}^2\ge\abs{j_i-j_{i-1}}^2/2-C$. Consequently, $\pi(j)^\nu\le C^t\exp(-\sum_i\abs{j_i-j_{i-1}}^2/4)$ uniformly in $\nu\in\mathopen]0,1]$ and $x,y\in[0,1]^d$. Since the variables $\mm_i$ are independent across $i$, taking expectations gives $\EE[\sup_{x,y}e^{A(0,x;t,y)}]\le C^tB^t\sum_j\exp(-\sum_i\abs{j_i-j_{i-1}}^2/4)\le C^t$, establishing the upper bound.

Because $\sup_kg_\nu(k)^{1/2}e^{\mm_i(k',k)/\nu}<+\infty$ almost surely, almost sure continuity of $A(0,\cdot;t,\cdot)$ follows from~\eqref{eq:markov} by dominated convergence. Finally, the existence and finiteness of $\lambda$ follow from~\eqref{eq:superadd} together with the bound on $\abs{A_t}$.
\end{proof}

Replacing $H_i$ by $H_i-\lambda$ shifts $A(s,x;t,y)$ by $-\lambda(t-s)$ and preserves Assumption~\ref{ass} with $Be^{\abs\lambda}\le C$ in place of $B$. We may therefore assume without loss of generality from now on that
\begin{equation}\label{eq:lambda0}
\lambda=0,\qquad\text{so that}\qquad\EE[A_t]\le0\text{ for all }t\ge1 .
\end{equation}

\subsection{Sums along random sequences}

The next lemma is~\cite[Lemma~2.4]{ArmstrongBouRabee2026}; we include its short proof for completeness.

\begin{lemma}\label{lem:arrays}
Let $M\ge1$, and let $V_1,\dots,V_M$ be independent random arrays of nonnegative random variables $V_i(j,k)$, $j,k\in\Z^d$, satisfying $\EE[V_i(j,k)^{4(d+1)}]\le1$. Then, for every $k_0\in\Z^d$,
\[
\EE\Big[\sup_{k_1,\dots,k_M\in\Z^d}\sum_{i=1}^M\big(V_i(k_{i-1},k_i)-\abs{k_i-k_{i-1}}^2\big)\Big]\le CM .
\]
\end{lemma}

\begin{proof}
For $k=(k_1,\dots,k_M)$ set $\Sigma(k)\defeq\sum_iV_i(k_{i-1},k_i)$ and $\Pi(k)\defeq\sum_i\abs{k_i-k_{i-1}}^2$. For $r\ge0$, let $\Sigma_r\defeq\sup\{\Sigma(k):\Pi(k)\le2^rM\}$. Whenever $2^{r-1}M<\Pi(k)\le2^rM$, we have $\Sigma(k)-\Pi(k)\le(\Sigma_r-2^{r-1}M)_+\le\Sigma_r^2/(2^{r-1}M)$. The expectation in the lemma is therefore bounded by $\EE[\Sigma_0]+\sum_{r\ge1}\EE[\Sigma_r^2]/(2^{r-1}M)$, so it suffices to show that $\EE[\Sigma_r^2]^{1/2}\le C2^{r/4}M$.

For $1\le a\le M$, let $Y_a$ be the supremum over $\{k:\Pi(k)\le2^rM\}$ of the $a$-th largest among the numbers $V_i(k_{i-1},k_i)$, $1\le i\le M$, so that $\Sigma_r\le\sum_{a=1}^MY_a$. If $Y_a>x$, then for some $k$ with $\Pi(k)\le2^rM$ there exist $a$ indices $i$ such that $V_i(k_{i-1},k_i)>x$. The corresponding triples $(i,k_{i-1},k_i)$ are determined by the $a$ indices together with $2a$ lattice increments in $\Z^d$ of total length at most $\sum_i\abs{k_i-k_{i-1}}\le2^{r/2}M$, and thus take at most $(eM/a)^a(C2^{r/2}M/a)^{2da}$ values. For each such choice the $a$ variables lie in distinct arrays, so by independence and Markov's inequality they simultaneously exceed $x$ with probability at most $x^{-4(d+1)a}$. Hence
\[
\PP(Y_a>x)\le\Big(\frac{eM}a\Big)^a\Big(\frac{C2^{r/2}M}a\Big)^{2da}x^{-4(d+1)a}\le\Big(\frac{C2^{r/4}(M/a)^{1/2}}x\Big)^{4(d+1)a},
\]
which yields $\EE[Y_a^2]^{1/2}\le C2^{r/4}(M/a)^{1/2}$. Summing over $1\le a\le M$ gives $\EE[\Sigma_r^2]^{1/2}\le C2^{r/4}M$.
\end{proof}

\subsection{A modified Poincar\'e inequality}

\begin{lemma}[Falik and Samorodnitsky~\cite{FalikSamorodnitsky2007}, Bena\"im and Rossignol~\cite{BenaimRossignol2008}]\label{lem:br}
Let $\beta\in\mathopen]0,1]$, and let $X_1,X_2,\dots$ be independent random variables taking finitely many values, each attained with probability at least $\beta$. Let $f$ be a square-integrable function of these variables, and let $\EE_j$ denote expectation with respect to $X_j$ alone. Then
\[
\Var[f]\,\log\frac{\Var[f]}{\sum_j\EE[\abs{f-\EE_j[f]}]^2}\le\frac4\beta\sum_j\EE\big[(f-\EE_j[f])^2\big].
\]
\end{lemma}

\begin{proof}
Define $\Ent[g^2]\defeq\EE[g^2\log g^2]-\EE[g^2]\log\EE[g^2]$. For any function $g$ of a single variable $X_j$, we have $g^2\le\EE[g^2]/\beta$, and therefore
\[
\Ent[g^2]\le\frac{\Var[g^2]}{\EE[g^2]}\le\frac{\EE[(g-\EE[g])^2(g+\EE[g])^2]}{\EE[g^2]}\le\frac4\beta\Var[g].
\]
By subadditivity of entropy for independent variables, $\Ent[g^2]\le\frac4\beta\sum_j\EE[(g-\EE_j[g])^2]$ for any function $g$ of all variables. Set $f_j\defeq\EE[f\mid X_1,\dots,X_j]-\EE[f\mid X_1,\dots,X_{j-1}]$. For each fixed $i$, the variables $f_j-\EE_i[f_j]$ are the martingale differences of $f-\EE_i[f]$, so
\[
\sum_j\Ent[f_j^2]\le\frac4\beta\sum_i\sum_j\EE[(f_j-\EE_i[f_j])^2]=\frac4\beta\sum_i\EE[(f-\EE_i[f])^2].
\]
On the other hand, Jensen's inequality under the probability measure with density $f_j^2/\EE[f_j^2]$ gives $\Ent[f_j^2]\ge\EE[f_j^2]\log(\EE[f_j^2]/\EE[\abs{f_j}]^2)$, while $\EE[\abs{f_j}]\le\EE[\abs{f-\EE_j[f]}]$ because $f_j=\EE[f-\EE_j[f]\mid X_1,\dots,X_j]$. Since $\sum_j\EE[f_j^2]=\Var[f]$, the claim follows from the convexity inequality $\sum_ja_j\log(a_j/b_j)\ge(\sum_ja_j)\log(\sum_ja_j/\sum_jb_j)$ for nonnegative numbers.
\end{proof}

\section{The induction}\label{sec:induction}

To prove Theorem~\ref{thm:main}, we induct on the polymer length $N$ along a subdiffusive fluctuation scale $Q_s=\Theta s^{1/2-1/K}$, where $K\ge10$ is a large integer to be fixed depending only on $d$ and $B$, and $\Theta\ge1$ is chosen at the end to cover a finite base range of lengths. The natural transverse scale paired with $Q_s$ is $\ell_s=(sQ_s)^{1/2}$: under the Brownian bridge reference measure, a lateral displacement of magnitude $\ell_s$ over time $s$ costs the parabolic energy $\ell_s^2/(2s)=Q_s/2$, matching the fluctuation scale $Q_s$, so excursions much larger than $\ell_s$ are exponentially suppressed. By showing that exponential-moment control on scale $Q_s$ for $1\le s\le N/2$ self-improves to scale $Q_N/2$ at length $N$ (Proposition~\ref{prop:step}), we immediately close Theorem~\ref{thm:main}.

For an integer $K\ge10$ and a constant $\Theta\ge1$, define
\begin{equation}\label{eq:Q}
Q_s\defeq\Theta s^{1/2-1/K},\qquad\ell_s\defeq(sQ_s)^{1/2},\qquad s\ge1 .
\end{equation}

\begin{proposition}[Induction step]\label{prop:step}
There exist integers $K\ge10$ and $N_0$, depending only on $d$ and $B$, such that for every $\Theta\ge1$ and every integer $N\ge N_0$, the hypothesis
\begin{equation}\label{eq:IH}
\abs{A_s}\le O_1(Q_s)\qquad\text{for all integers }1\le s\le N/2
\end{equation}
implies $\abs{A_N}\le O_1(Q_N/2)$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:crude}, there exists $\Theta\ge1$, depending only on $d$ and $B$, such that $\abs{A_s}\le O_1(Q_s)$ for all integers $1\le s\le N_0$. Proposition~\ref{prop:step} and induction on $N$ then yield $\abs{A_s}\le O_1(Q_s)$ for every integer $s\ge1$. Recalling~\eqref{eq:lambda0}, this gives~\eqref{eq:main} for $x=y=0$ with $\eps=2/K$ and $C=\Theta$; the case of arbitrary $x,y\in\R^d$ follows from shear invariance~\eqref{eq:shear}.
\end{proof}

The remainder of Sections~\ref{sec:uniform}--\ref{sec:mean} is devoted to proving Proposition~\ref{prop:step}. In Sections~\ref{sec:uniform}--\ref{sec:chains}, it is convenient to work under the slightly more flexible hypothesis
\begin{equation}\label{eq:HT}
\abs{A_s}\le O_1(C_*Q_s)\qquad\text{for all integers }1\le s\le T ,
\end{equation}
for a given integer $T$ and a constant $C_*\ge1$ depending only on $d$ and $B$. We will apply Sections~\ref{sec:uniform}--\ref{sec:chains} twice: first with $C_*=1$ and $T=\lfloor N/2\rfloor$ to deduce Lemma~\ref{lem:extend}, which upgrades~\eqref{eq:IH} to~\eqref{eq:HT} up to $T=8N$ with a $K$-independent constant $C_*$, and then with that extended range $T=8N$ throughout Sections~\ref{sec:gain}--\ref{sec:mean}.

By~\eqref{eq:shear}, hypothesis~\eqref{eq:HT} yields $\abs{A(r,x;r+s,y)}\le O_1(C_*Q_s)$ for all $r\in\Z$, $x,y\in\R^d$, and $1\le s\le T$. We say that a statement holds \emph{for large $t$} if it holds for all integers $t\ge t_0$, where $t_0$ depends only on $d$, $B$, $K$, and any explicitly stated parameters, and is independent of $\Theta$, $\nu$, $T$, and $N$. Crucially, the generic constants $C$ and $c$ never depend on $K$. Since $\Theta\ge1$, $Q_t\ge\Theta t^{2/5}$, and $\ell_t\le\Theta^{1/2}t$, for every $\eta>0$ and for large $t$ (depending on $\eta$),
\begin{equation}\label{eq:logs}
(1+\log t)^2+\log(2+\ell_t)\le\eta Q_t .
\end{equation}
We also note the scaling inequalities $Q_{at}\le2a^{2/5}Q_t$ for $a\in\mathopen]0,1]$ and $Q_{at}\le aQ_t$ for $a\ge1$.

\section{Uniform bounds}\label{sec:uniform}

Hypothesis~\eqref{eq:HT} controls $A(0,0;r,z)$ pointwise for fixed $(r,z)$. The goal of this section is to upgrade this pointwise control to uniform exponential bounds over all times $r\in[t,2t]$ and all spatial endpoints $z\in\R^d$ (with a quadratic spatial penalty $\eta\abs z^2/t$), as well as uniformly over pairs of $\ell_t$-scale cubes $I_t^*(j)\times I_t^*(k)$ (Proposition~\ref{prop:uniform}). At positive temperature, lower and upper bounds require distinct arguments: lower bounds (Lemma~\ref{lem:lower}) are obtained by dyadic time-space chaining via Jensen's concatenation inequality~\eqref{eq:jensen}, where the parabolic cost of bridging dyadic increments sums to $O(\ell_t^2/t)=O(Q_t)$ and the fluctuation contributions decay geometrically; upper bounds cannot invoke a triangle inequality for geodesics, so we instead introduce an anchor-point comparison factor $\Gamma(r,z;b)$ (Lemma~\ref{lem:compare}) that extends the partition function to a single deterministic target $b=(r_b,0)$ using the lower bound already proved.

\begin{lemma}[Lower bounds]\label{lem:lower}
Suppose that~\eqref{eq:HT} holds. For every $\eta\in\mathopen]0,1]$ and for large $t$ with $2t\le T$,
\begin{equation}\label{eq:lower}
\sup_{r\in\Z\cap[t,2t],\ z\in\R^d}\Big(-A(0,0;r,z)-\eta\frac{\abs z^2}t\Big)\le O_1(C(\eta)Q_t),
\end{equation}
and the same bound holds with $A(-r,z;0,0)$ in place of $A(0,0;r,z)$.
\end{lemma}

\begin{proof}
\emph{A box.} We first show that
\begin{equation}\label{eq:box}
\sup_{r\in\Z\cap[t,2t],\ z\in[-2\ell_t,2\ell_t]^d}\big(-A(0,0;r,z)\big)\le O_1(CQ_t).
\end{equation}
For $j\ge0$, set $u_j\defeq\lfloor2^{-j}t/8\rfloor$, and let $J$ be the largest index $j$ satisfying $2^{-j}t/8\ge8$. For $(r,z)$ as in~\eqref{eq:box} and $0\le j\le J$, define
\[
r_j\defeq u_j\big(\lfloor r/u_j\rfloor-3\big),\qquad z_j\defeq2^{-j}\ell_t\lfloor2^jz/\ell_t\rfloor
\]
with coordinatewise integer parts. Then $3u_j\le r-r_j\le4u_j$, and since $2u_{j+1}\le u_j$ we have $u_j\le r_{j+1}-r_j\le4u_j\le2^{-j}t/2$. Moreover, $t/2\le r_0\le2t$, $\abs{z_{j+1}-z_j}\le\sqrt d\,2^{-j}\ell_t$, and $24\le r-r_J\le64$. Applying~\eqref{eq:jensen} with the times $0<r_0<\dots<r_J<r$ and the unit cubes $z_j+[0,1]^d$, the quadratic penalties sum to at most
\[
C\frac{\ell_t^2}t+C\sum_{j=0}^J\frac{2^{-2j}\ell_t^2+1}{2^{-j}t}\le CQ_t ,
\]
while the logarithmic error terms sum to at most $C(1+\log t)^2\le CQ_t$. For the random terms, we take the maximum over all admissible pairs of endpoints.

For $0\le j<J$, the pair $((r_j,z_j),(r_{j+1},z_{j+1}))$ takes at most $C^{j+1}$ values. For each such pair, the average of $-A(r_j,w;r_{j+1},w')$ over the two unit cubes is at most $O_1(C_*Q_{2^{-j}t})$ by~\eqref{eq:HT}. Since $Q_{2^{-j}t}\le2\cdot2^{-2j/5}Q_t$, the union bound~\eqref{eq:Omax} bounds the maximum at level $j$ by $O_1(C(1+j)2^{-2j/5}Q_t)$, and summing over $j$ via~\eqref{eq:Osum} gives $O_1(CQ_t)$. The initial step from $(0,0)$ to $(r_0,z_0)$ takes at most $C$ possible values and has length at most $2t\le T$. For the final step from $r_J$ to $r$ we invoke Lemma~\ref{lem:crude}: the times $r_J,r$ and the unit cubes containing the endpoints take at most $C(t+\ell_t)^C$ values, so the maximum is at most $O_1(C\log(2+t+\ell_t))\le O_1(Q_t)$ by~\eqref{eq:logs}. This proves~\eqref{eq:box}.

\emph{All points.} For $q\in\Z^d$, let $S_q$ be the set of pairs $(r,z)$ with $r\in\Z\cap[t,2t]$ and $z-\frac rt\ell_tq\in[-2\ell_t,2\ell_t]^d$. Since $1\le r/t\le2$, the sets $S_q$ cover $(\Z\cap[t,2t])\times\R^d$, and $\abs z^2\ge\ell_t^2(\abs q^2/2-C)$ on $S_q$. Applying Assumption~\ref{ass}~(3) to the shear $\alpha(\tau)=\tau\ell_tq/t$, the supremum of $-A(0,0;\cdot)$ over $S_q$ has the same distribution as its supremum over $S_0$. Since $\ell_t^2/t=Q_t$, combining~\eqref{eq:box} with~\eqref{eq:Osup} yields~\eqref{eq:lower}. The time-reversed statement follows by the same argument.
\end{proof}

We next establish the partition-function comparison lemma that replaces the triangle inequality at positive temperature. For $b=(r_b,x_b)\in\Z\times\R^d$, an integer $r<r_b$, and $z\in\R^d$, set
\begin{equation}\label{eq:Gamma}
\Gamma(r,z;b)\defeq\sum_{k\in\Z^d}\frac{\sup_{w\in k+[0,1]^d}Z(r-1,w;r,z)}{\inf_{w\in k+[0,1]^d}Z(r-1,w;b)} .
\end{equation}

\begin{lemma}[Comparison]\label{lem:compare}
\begin{enumerate}
\item[(a)] For all $(s,x)$ with $s<r-1$ and all nonnegative measurable functionals $\Phi$ of $\gamma|_{[s,r-1]}$, we have $\bZ_{s,x}^{r,z}[\Phi]\le\Gamma(r,z;b)\,\bZ_{s,x}^{b}[\Phi]$.
\item[(b)] Suppose that~\eqref{eq:HT} holds. For large $t$ with $2t\le T$ and for $b=(r_b,0)$,
\[
\sup_{r,z}\Big(\nu\log\Gamma(r,z;b)-5\frac{\abs z^2}t\Big)\le O_1(CQ_t),
\]
where the supremum runs over all $z\in\R^d$ and all integers $r$ satisfying $t\le r_b-r+1\le2t$.
\end{enumerate}
The analogous statements hold in reversed time.
\end{lemma}

\begin{proof}
(a) By the Markov property~\eqref{eq:markov}, $\bZ_{s,x}^{r,z}[\Phi]=\int\bZ_{s,x}^{r-1,w}[\Phi]\,Z(r-1,w;r,z)\,dw$. For $w\in k+[0,1]^d$, the integrand factor $Z(r-1,w;r,z)$ is bounded by the $k$-th term of~\eqref{eq:Gamma} times $Z(r-1,w;b)$; integrating over $w\in\R^d$ gives the result.

(b) Let $k'\in\Z^d$ be the index such that $z\in k'+[0,1[^d$. By~\eqref{eq:ZA}, \eqref{eq:m}, and~\eqref{eq:lower} with $\eta=1/2$ in reversed time, $\nu$ times the logarithm of the $k$-th term in~\eqref{eq:Gamma} is at most
\[
\mm_r(k,k')-\frac{\abs{k-k'}^2}4+C+\sup_{w\in k+[0,1]^d}\frac{\abs w^2}t+X+C(1+\log t),\qquad X\le O_1(CQ_t),
\]
where $X$ is independent of $r$, $z$, and $k$. Using $\abs w^2\le2\abs z^2+4\abs{k-k'}^2+C$ and $\abs{k'}^2\le2\abs z^2+C$, we bound $\mm_r(k,k')$ for large $t$ by
\[
\mm_r(k,k')\le\frac{\abs{k-k'}^2}{16}+\frac{\abs{k'}^2}{t}+Y,\qquad Y\defeq\sup_{r,k,k'}\Big(\mm_r(k,k')-\frac{\abs{k-k'}^2}{16}-\frac{\abs{k'}^2}t\Big).
\]
Since $r$ takes at most $t+1$ values and $\sum_{k'}e^{-\abs{k'}^2/t}\le Ct^{d/2}$, a union bound gives $Y\le C\log t+O_1(C)$. Thus the $k$-th term in~\eqref{eq:Gamma} is at most $\exp((5\abs z^2/t+X'-\abs{k-k'}^2/8)/\nu)$ with $X'\le O_1(CQ_t)$. Summing over $k\in\Z^d$ completes the proof, since $\nu\in\mathopen]0,1]$.
\end{proof}

\begin{proposition}[Uniform bounds]\label{prop:uniform}
Suppose that~\eqref{eq:HT} holds.
\begin{enumerate}
\item[(a)] For every $\eta\in\mathopen]0,1]$ and for large $t$ with $3t\le T$,
\begin{equation}\label{eq:upper}
\sup_{r\in\Z\cap[t,2t],\ z\in\R^d}\Big(\abs{A(0,0;r,z)}-\eta\frac{\abs z^2}t\Big)\le O_1(C(\eta)Q_t),
\end{equation}
and the same bound holds with $A(-r,z;0,0)$ in place of $A(0,0;r,z)$.
\item[(b)] For $j\in\Z^d$, let $I_t(j)\defeq\ell_t(j+[0,1[^d)$ and $I^*_t(j)\defeq\ell_t(j+[-1,2]^d)$. For large $t$ with $4t\le T$, all integers $r\in[t,2t]$, and all $j,k\in\Z^d$,
\begin{equation}\label{eq:cubes}
\sup_{u\in I^*_t(j),\ v\in I^*_t(k)}\abs{A(0,u;r,v)}\le O_1(CQ_t).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(a) As in the proof of Lemma~\ref{lem:lower}, shear invariance reduces the claim to $z\in[-2\ell_t,2\ell_t]^d$. Set $b=(3t-1,0)$; then $t\le3t-1-r+1\le2t$ whenever $r\in[t,2t]$. By Lemma~\ref{lem:compare}, $\nu\log Z(0,0;r,z)\le\nu\log\Gamma(r,z;b)+\nu\log Z(0,0;b)\le O_1(CQ_t)$ uniformly in $(r,z)$, where the final term is bounded by~\eqref{eq:HT} and~\eqref{eq:ZA}. Since $\abs z^2/t\le CQ_t$, \eqref{eq:ZA} yields the upper bound on $A(0,0;r,z)$, while the lower bound is~\eqref{eq:lower}.

(b) By~\eqref{eq:shear} we may assume $j=k=0$. Set $a=(1-t,0)$ and $b=(r+t-1,0)$, and let $\Gamma'(0,u;a)$ denote the time-reversed analogue of~\eqref{eq:Gamma}. Applying Lemma~\ref{lem:compare} at both ends gives $Z(0,u;r,v)\le\Gamma'(0,u;a)\,\Gamma(r,v;b)\,Z(a;b)$, where the time interval from $a$ to $b$ has length $r+2t-2\le4t\le T$; this yields the upper bound as in~(a). For the lower bound, let $r'=\lfloor r/2\rfloor$. Applying~\eqref{eq:jensen} with a single intermediate unit cube gives
\[
A(0,u;r,v)\ge\int_{[0,1]^d}\big(A(0,u;r',w)+A(r',w;r,v)\big)\,dw-CQ_t .
\]
For each fixed $w\in[0,1]^d$, the infimum of the integrand over $u,v\in I_t^*(0)$ is at least $-CQ_t-O_1(CQ_t)$ by Lemma~\ref{lem:lower} applied at scales $\lceil t/3\rceil$ and $2\lceil t/3\rceil$, and averaging over $w$ preserves this bound.
\end{proof}

\section{Transverse fluctuations and continuity in the endpoints}\label{sec:transverse}

We now deduce from the uniform bounds of Proposition~\ref{prop:uniform} two geometric consequences governing typical polymer paths and the spatial regularity of the free energy. First, Proposition~\ref{prop:transverse} shows that polymers connecting cubes $I_t^*(j)$ and $I_t^*(k)$ over time $r\in[t,2t]$ stay within a tube of width $\rho\ell_t$ around the straight segment joining the cube centers, with Gibbs probability decaying like $\exp(-c_0\rho^2Q_t/\nu)$ once $\rho$ exceeds a sub-Gaussian random threshold $\varrho(j,k)\le O_2(C)$. Second, Lemma~\ref{lem:cont} uses this confinement to establish $L^p$ continuity of $A(0,u;r,v)$ on scale $\iota\ell_t$: because paths remain in a ball of radius $\rho\ell_t$ at a short intermediate time $s=\lceil\kappa t\rceil$ with polymer probability at least $1/2$, shifting an endpoint by $\iota\ell_t$ alters the free energy only by short-scale fluctuations of order $Q_s\ll Q_t$ plus a small parabolic mismatch. This endpoint continuity will later allow us to discretize block free energies and compare $A_t$ with its translation average.

Let $t$ be large, let $r\in[t,2t]$ be an integer, and let $j,k\in\Z^d$. Denote by $\zeta_{j,k}:[0,r]\to\R^d$ the linear path from the center of $I_t(j)$ to the center of $I_t(k)$. For a constant $c_0\in\mathopen]0,1]$ fixed in the next proof, let $\varrho(j,k)$ be the infimum of all $\varrho\ge8\sqrt d$ such that
\begin{equation}\label{eq:rho}
\Bigpol{\one\Big\{\max_{0\le\tau\le r}\abs{\gamma(\tau)-\zeta_{j,k}(\tau)}\ge\rho\,\ell_t\Big\}}\le\exp\Big(-\frac{c_0\rho^2Q_t}\nu\Big)\qquad\text{for all }\rho>\varrho
\end{equation}
under every polymer measure from $(0,u)$ to $(r,v)$ with $u\in I_t^*(j)$ and $v\in I_t^*(k)$. By construction, $\varrho(j,k)$ depends only on the noise in $[0,r]\times\R^d$.

\begin{proposition}[Transverse fluctuations]\label{prop:transverse}
Suppose that~\eqref{eq:HT} holds. There exists a constant $c_0\in\mathopen]0,1]$, depending only on $d$ and $B$, such that $\varrho(j,k)\le O_2(C)$ for large $t$ with $6t\le T$, all integers $r\in[t,2t]$, and all $j,k\in\Z^d$.
\end{proposition}

\begin{proof}
By Assumption~\ref{ass}~(3) we may translate and shear so that $\zeta_{j,k}=0$ and $u,v\in[-\frac32\ell_t,\frac32\ell_t]^d$. Fix $\rho\ge4\sqrt d$. Throughout this proof, $Y$ denotes a random variable satisfying $Y\le O_1(CQ_t)$ that does not depend on $u$, $v$, or $\rho$, and may change from line to line.

\emph{Integer times.} Set $a=(1-t,0)$ and $b=(r+t-1,0)$. For each integer $i\in[1,r-1]$, applying Lemma~\ref{lem:compare} at both ends with $\Phi=\one\{\abs{\gamma(i)}\ge\rho\ell_t\}$ together with~\eqref{eq:markov} yields
\[
\bZ_{0,u}^{r,v}\big[\one\{\abs{\gamma(i)}\ge\rho\ell_t\}\big]\le e^{Y/\nu}\int_{\abs z\ge\rho\ell_t}Z(a;i,z)\,Z(i,z;b)\,dz .
\]
Both time intervals have lengths between $t$ and $3t$. Applying~\eqref{eq:upper} at scales $t$ and $2t$ with a small parameter $\eta$, equation~\eqref{eq:ZA} bounds the integrand by $\exp((Y-\abs z^2/(6t))/\nu)$, uniformly in $i$ and $z$. On the domain $\{\abs z\ge\rho\ell_t\}$, we have $\abs z^2/(6t)\ge\rho^2Q_t/12+\abs z^2/(12t)$, so the integral is at most $\exp((Y-\rho^2Q_t/12)/\nu)$. Since $Z(0,u;r,v)\ge e^{-Y/\nu}$ by~\eqref{eq:cubes}, summing over $i$ yields
\begin{equation}\label{eq:integer}
\Bigpol{\one\Big\{\max_{i\in\Z\cap[0,r]}\abs{\gamma(i)}\ge\rho\ell_t\Big\}}\le\exp\Big(\frac{Y-\rho^2Q_t/12}\nu\Big).
\end{equation}

\emph{Non-integer times.} Suppose that $\abs{\gamma(i)}<\rho\ell_t/2$ for all integers $i\in[0,r]$, yet $\abs{\gamma(\tau)}\ge\rho\ell_t$ for some $\tau\in[i-1,i]$. Then the deviation of $\gamma$ from its linear interpolation on $[i-1,i]$ exceeds $\rho\ell_t/2$ at some time. Under the Brownian bridge distribution, this event has probability at most $2d\exp(-\rho^2\ell_t^2/(2d\nu))$. Conditionally on $\gamma(i-1)\in k'+[0,1]^d$ and $\gamma(i)\in k''+[0,1]^d$, the Cauchy--Schwarz inequality and~\eqref{eq:m} bound its probability under the polymer measure by
\[
\frac{\br_{i-1,\gamma(i-1)}^{i,\gamma(i)}\big[e^{2H_i/\nu}\big]^{1/2}}{\br_{i-1,\gamma(i-1)}^{i,\gamma(i)}\big[e^{H_i/\nu}\big]}\,(2d)^{1/2}e^{-\rho^2\ell_t^2/(4d\nu)}\le(2d)^{1/2}\exp\Big(\frac{2\mm_i(k',k'')-\rho^2\ell_t^2/(4d)}\nu\Big).
\]
As in the proof of Lemma~\ref{lem:compare}, the supremum of $\mm_i(k',k'')-(\abs{k'}^2+\abs{k''}^2)/(100d)$ over $1\le i\le2t$ and $k',k''\in\Z^d$ is at most $C\log t+O_1(C)$. Because $\abs{k'},\abs{k''}\le\rho\ell_t/2+C$ and $\ell_t^2=tQ_t$, summing these probabilities over $i$ gives at most $\exp((Y-\rho^2Q_t)/\nu)$ for large $t$.

Combining this estimate with~\eqref{eq:integer} applied to $\rho/2$, the left-hand side of~\eqref{eq:rho} is bounded by $\exp((Y-\rho^2Q_t/48)/\nu)$. Setting $c_0=1/96$, the bound in~\eqref{eq:rho} holds whenever $\rho^2\ge96\,Y_+/Q_t$, and therefore $\varrho(j,k)^2\le64d+96\,Y_+/Q_t\le O_1(C)$.
\end{proof}

\begin{lemma}[Continuity in the endpoints]\label{lem:cont}
Suppose that~\eqref{eq:HT} holds. For every $p\ge1$ and $\delta\in\mathopen]0,1]$, there exists $\iota>0$, depending only on $d$, $B$, $p$, and $\delta$, such that for large $t$ (depending also on $p$ and $\delta$) with $6t\le T$, all integers $r\in[t,2t]$, and all $j,k\in\Z^d$,
\[
\EE\Big[\sup\abs{A(0,u;r,v)-A(0,u';r,v')}^p\Big]^{1/p}\le\delta Q_t ,
\]
where the supremum is taken over all $u,u'\in I_t^*(j)$ and $v,v'\in I_t^*(k)$ with $\abs{u-u'}\le\iota\ell_t$ and $\abs{v-v'}\le\iota\ell_t$.
\end{lemma}

\begin{proof}
We may again assume $\zeta_{j,k}=0$ and $u,u',v,v'\in[-\frac32\ell_t,\frac32\ell_t]^d$, and by symmetry it suffices to treat the case $v=v'$. For $\kappa\in\mathopen]0,1/4]$, set $\rho\defeq\kappa^{-1/4}+8\sqrt d$, $\iota\defeq\kappa^2$, $s\defeq\lceil\kappa t\rceil$, and
\[
\bar A\defeq\sup\big\{\abs{A(0,x;s,z)}:\ \abs x\le2\sqrt d\,\ell_t,\ \abs z\le\rho\ell_t\big\}.
\]
Since $\ell_t\le\kappa^{-3/4}\ell_s$, the points $x$ and $z$ fall into a collection of cubes $I_s(\cdot)$ whose cardinality is at most a power of $1/\kappa$. By~\eqref{eq:cubes} at scale $s$, the union bound~\eqref{eq:Omax}, and $Q_s\le C\kappa^{2/5}Q_t$, we have $\bar A\le O_1(C\kappa^{2/5}\log(1/\kappa)Q_t)$. For $\abs z\le\rho\ell_t$ and $\abs{u-u'}\le\iota\ell_t$, equation~\eqref{eq:ZA} gives
\[
\nu\log\frac{Z(0,u;s,z)}{Z(0,u';s,z)}\le2\bar A+\frac{\bigabs{\abs{z-u'}^2-\abs{z-u}^2}}{2s}\le2\bar A+C\frac{\iota\rho}\kappa\,\frac{\ell_t^2}t\le2\bar A+C\kappa^{3/4}Q_t .
\]
On the event $\{\varrho(j,k)<\rho\}$, the polymer from $(0,u)$ to $(r,v)$ satisfies $\abs{\gamma(s)}<\rho\ell_t$ with probability at least $1/2$ for large $t$, so~\eqref{eq:markov} yields
\[
Z(0,u;r,v)\le2\int_{\abs z<\rho\ell_t}Z(0,u;s,z)\,Z(s,z;r,v)\,dz\le2\exp\Big(\frac{2\bar A+C\kappa^{3/4}Q_t}\nu\Big)Z(0,u';r,v).
\]
Because the quadratic terms in~\eqref{eq:ZA} differ by at most $C\iota Q_t$, this implies $A(0,u;r,v)-A(0,u';r,v)\le1+2\bar A+C\kappa^{3/4}Q_t$, and symmetry gives the same bound with $u$ and $u'$ exchanged. On the complementary event $\{\varrho(j,k)\ge\rho\}$, which has probability at most $2e^{-c\rho^2}$, we apply~\eqref{eq:cubes} together with the Cauchy--Schwarz inequality. Combining both events bounds the $L^p$ norm in the lemma by
\[
C(p)\Big(\kappa^{2/5}\log(1/\kappa)+\kappa^{3/4}+e^{-c(p)\kappa^{-1/2}}\Big)Q_t+C ,
\]
which is at most $\delta Q_t$ once $\kappa$ is chosen sufficiently small (depending on $p$ and $\delta$) and $t$ is large.
\end{proof}
\section{Chains of slabs}\label{sec:chains}

The remaining steps of the induction slice a polymer into $M$ consecutive time slabs $[t_{i-1},t_i]\times\R^d$ of length $s$ or $s+1$. This section serves two purposes. First, Lemma~\ref{lem:chain} controls a polymer traversing $M$ independent slabs: it bounds both $\abs{A(0,x;t_M,x)}$ and the cumulative squared lateral jumps $\sum_{i=1}^M\abs{k_i-k_{i-1}}^2$ (measured in units of $\ell_s$) under the polymer measure, and combines this with Lemma~\ref{lem:arrays} to bound $\EE[\pol{\sum_{i=1}^MV_i(k_{i-1},k_i)}_x]$ for arbitrary independent slab arrays $V_i$—even when the $V_i$ depend on the same environment that selects the random path indices $(k_i)$. Second, applying Lemma~\ref{lem:chain} with a large fixed $M=M(d,B)$ extends the induction hypothesis~\eqref{eq:IH} from $N/2$ all the way to $T=8N$ with a $K$-independent constant $C_*$, while supplying the uniform exponential moment~\eqref{eq:expmom} needed at the end of the induction (Lemma~\ref{lem:extend}).

Let $M\ge1$ and $s\ge1$ be integers, and let $0=t_0<t_1<\dots<t_M$ be integers with $t_i-t_{i-1}\in\{s,s+1\}$. For $x\in\R^d$, denote by $\pol\cdot_x$ expectation under the polymer measure from $(0,x)$ to $(t_M,x)$, and let $k_i\in\Z^d$ be the random index defined by $\gamma(t_i)\in I_s(k_i)$ for $0\le i\le M$.

\begin{lemma}\label{lem:chain}
Suppose that~\eqref{eq:HT} holds. For large $s$ with $6s\le T$, all $M\ge1$, and all $x\in\R^d$,
\begin{equation}\label{eq:chainA}
\abs{A(0,x;t_M,x)}\le CMQ_s+O_1(CQ_s),\qquad\Bigpol{\sum_{i=1}^M\abs{k_i-k_{i-1}}^2}_x\le CM+O_1(C).
\end{equation}
Furthermore, if $V_1,\dots,V_M$ are independent random arrays of nonnegative variables $V_i(j,k)$, $j,k\in\Z^d$, satisfying $\EE[(V_i(j,k)-\abs{j-k}^2)_+^{4(d+1)}]\le1$, then
\begin{equation}\label{eq:chainV}
\EE\Big[\Bigpol{\sum_{i=1}^MV_i(k_{i-1},k_i)}_x\Big]\le CM .
\end{equation}
\end{lemma}

Notice that the arrays $V_i$ in~\eqref{eq:chainV} are permitted to depend on the noise defining the polymer measure.

\begin{proof}
Let $Y_i(j,k)$ be the supremum of $\abs{A(t_{i-1},u;t_i,v)}$ over $u\in I_s(j)$ and $v\in I_s(k)$. By~\eqref{eq:cubes}, $Y_i(j,k)\le O_1(C_1Q_s)$ for a constant $C_1\ge1$. For any $u\in I_s(j)$ and $v\in I_s(k)$, we have $\abs{v-u}^2/(2(t_i-t_{i-1}))\ge Q_s(\abs{k-j}^2/8-C)$. Given a deterministic index sequence $k=(k_0,\dots,k_M)$ with the prescribed $k_0=k_M$, let $Z_k$ denote the contribution to $Z(0,x;t_M,x)$ from paths with these cube indices. Each cube $I_s(k_i)$ has volume $\ell_s^d$, and $(\ell_s^2/(2\pi\nu s))^{d/2}\le(Q_s/\nu)^{d/2}\le e^{CQ_s/\nu}$. Hence
\[
Z_k\,\exp\Big(\frac{Q_s}{16\nu}\sum_i\abs{k_i-k_{i-1}}^2\Big)\le\exp\Big(\frac{CMQ_s}\nu+\frac1\nu\sum_{i=1}^M\Big(Y_i(k_{i-1},k_i)-\frac{Q_s}{16}\abs{k_i-k_{i-1}}^2\Big)\Big).
\]
Since $C_1Q_s\ge\nu$, subadditivity gives $\sum_ka_k^{1/\nu}\le(\sum_ka_k^{1/(C_1Q_s)})^{C_1Q_s/\nu}$ for $a_k\ge0$, and therefore
\[
\nu\log\sum_kZ_k\,e^{\frac{Q_s}{16\nu}\sum_i\abs{k_i-k_{i-1}}^2}\le CMQ_s+C_1Q_s\log\Sigma
\]
with
\[
\Sigma\defeq\sum_k\prod_{i=1}^M\exp\Big(\frac{Y_i(k_{i-1},k_i)}{C_1Q_s}-\frac{\abs{k_i-k_{i-1}}^2}{16C_1}\Big).
\]
Because the arrays $Y_i$ are independent across $i$, we have $\EE[\Sigma]\le C^M$ and hence $\log\Sigma\le CM+O_1(C)$. In particular, $\nu\log Z(0,x;t_M,x)\le CMQ_s+O_1(CQ_s)$, yielding the upper bound on $A(0,x;t_M,x)$ by~\eqref{eq:ZA}.

For the lower bound, apply~\eqref{eq:jensen} with times $t_i$ and unit cubes $x+[0,1]^d$. The quadratic and logarithmic terms total at most $CMQ_s$, while the sum of the cube averages of $-A(t_{i-1},w;t_i,w')$ is bounded by $\sum_iY_i'$ for independent random variables $Y_i'\le O_1(CQ_s)$. Since $\EE[\exp(\sum_iY'_i/(CQ_s))]\le2^M$, this sum is at most $CMQ_s+O_1(CQ_s)$.

Combining these two estimates with Jensen's inequality gives
\[
\frac{Q_s}{16}\Bigpol{\sum_i\abs{k_i-k_{i-1}}^2}_x\le\nu\log\frac{\sum_kZ_k\,e^{\frac{Q_s}{16\nu}\sum_i\abs{k_i-k_{i-1}}^2}}{Z(0,x;t_M,x)}\le CMQ_s+O_1(CQ_s),
\]
which completes the proof of~\eqref{eq:chainA}. Finally, the sum in~\eqref{eq:chainV} is bounded above by
\[
\sup_{k_1,\dots,k_M}\sum_i\Big(\big(V_i(k_{i-1},k_i)-\abs{k_i-k_{i-1}}^2\big)_+-\abs{k_i-k_{i-1}}^2\Big)+2\sum_i\abs{k_i-k_{i-1}}^2,
\]
where the supremum runs over deterministic sequences; taking expectations and applying Lemma~\ref{lem:arrays} together with~\eqref{eq:chainA} establishes~\eqref{eq:chainV}.
\end{proof}

We now extend the induction hypothesis to longer polymers with a constant independent of $K$ and $\Theta$.

\begin{lemma}\label{lem:extend}
Suppose that~\eqref{eq:IH} holds and that $N$ is large. Then~\eqref{eq:HT} holds for $T=8N$ with a constant $C_*$ depending only on $d$ and $B$. Moreover, for all integers $t\in[N/8,8N]$,
\begin{equation}\label{eq:expmom}
\EE\big[\exp\big(8\abs{A_t-\EE[A_t]}/Q_t\big)\big]\le C .
\end{equation}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:chain} under~\eqref{eq:HT} with $C_*=1$ and $T=\lfloor N/2\rfloor$. Let $C_2$ be the constant appearing inside the $O_1(CQ_s)$ term of~\eqref{eq:chainA}, and fix an integer $M\ge100$, depending only on $d$ and $B$, such that $C_2M^{-2/5}\le1/100$. For any integer $t\le8N$ whose quotient $s\defeq\lfloor t/M\rfloor$ is large in the sense of Lemma~\ref{lem:chain}, we have $6s\le48N/100\le T$ for large $N$, and $t$ decomposes into $M$ integers in $\{s,s+1\}$. By~\eqref{eq:chainA} and $Q_s\le M^{-2/5}Q_t$,
\[
\abs{A_t}\le CMQ_t+O_1(Q_t/100),
\]
which implies both $\abs{A_t}\le O_1(CQ_t)$ and~\eqref{eq:expmom}. The remaining values of $t$ are bounded by a threshold depending only on $d$, $B$, and $K$, and are therefore covered directly by~\eqref{eq:IH} for large $N$.
\end{proof}

\section{A logarithmic gain of variance}\label{sec:gain}

This section proves the bound $\Var[A_t]\le\delta_KQ_t^2$ for $t\in[N/8,N]$ (Proposition~\ref{prop:gain}). We decompose $[0,t]$ into $K$ independent time slabs of length $n\approx t/K$ and partition each slab spatially into cubic blocks $G$ of side length $L\ell_n$ with a slab-dependent offset $\sigma_i\in\{0,\dots,L-1\}^d$. Applying the Efron--Stein inequality directly to these blocks gives only $\Var[A_t]\le CKQ_n^2\asymp K^{2/K}Q_t^2$, reproducing the induction scale without any contraction. To gain a factor vanishing as $K\to+\infty$, we combine three ingredients. First, we quantify each block's influence under the polymer measure (Lemma~\ref{lem:influence}). Second, we approximate each block's interior free-energy profile by a finitely valued function $X_G$ of $\xi|_G$ whose atom probabilities are bounded below by $\beta_L>0$ (Lemma~\ref{lem:finite}); averaging over the random slab offsets $\sigma$ ensures that typical polymer segments stay deep inside a single block with high probability, reducing the residual conditional variance $\EE[\Var[\overline F\mid\mathcal X]]$ to $\delta_LKQ_n^2$ (Lemma~\ref{lem:condvar}). Third, we average $F_x=A(0,x;t,x)$ over $m_*=\lceil K^{2/3}\rceil$ spatial translates $x=mL\ell_ne_1$ spanning a total distance $m_*L\ell_n\ll\ell_t$: endpoint continuity keeps $\overline F$ close in $L^2$ to $A_t$, while translation invariance spreads each block's $L^1$ influence across $m_*$ disjoint shifts, driving it down to $O(K^{-1/8})$. The modified Poincar\'e inequality (Lemma~\ref{lem:br}) then supplies a $(\beta_L\log K)^{-1}$ factor (Lemma~\ref{lem:average}), and letting $L=L(K)\to+\infty$ slowly enough that $\beta_L\ge(\log K)^{-1/2}$ closes Proposition~\ref{prop:gain}.

From now on we assume~\eqref{eq:IH}, and invoke the results of Sections~\ref{sec:uniform}--\ref{sec:chains} with $T=8N$ and the constant $C_*$ of Lemma~\ref{lem:extend}. Fix an integer $t\in[N/8,N]$, set $n\defeq\lfloor t/K\rfloor$, and choose integers $0=t_0<\dots<t_K=t$ with $t_i-t_{i-1}\in\{n,n+1\}$. Write $\ell\defeq\ell_n$ and $I(j)\defeq I_n(j)$, and denote the free energy across the $i$-th slab $[t_{i-1},t_i]\times\R^d$ by $A_{(i)}(u,v)\defeq A(t_{i-1},u;t_i,v)$; the random functions $A_{(1)},\dots,A_{(K)}$ are independent. For $j,k\in\Z^d$, let $\varrho_i(j,k)$ be the confinement threshold defined before Proposition~\ref{prop:transverse} for the $i$-th slab. For $x\in\R^d$, set
\[
F_x\defeq A(0,x;t,x),
\]
and let $\pol\cdot_x$ and $k_i$ be as in Section~\ref{sec:chains} with $M=K$ and $s=n$. All estimates below hold for large $N$, depending on $K$ and the block parameter $L$. We denote by $\delta_K$ and $\delta_L$ positive numbers depending only on $(d,B,K)$ and $(d,B,L)$, respectively, that tend to zero as $K\to+\infty$ or $L\to+\infty$, and may change from line to line.

\subsection{Blocks and resampling}

Let $L\ge1$ be an integer and let $\sigma=(\sigma_1,\dots,\sigma_K)$ with $\sigma_i\in\{0,\dots,L-1\}^d$. The blocks of the $i$-th slab are the space-time boxes
\begin{equation}\label{eq:block}
G=[t_{i-1},t_i]\times\ell\,(o+[0,L[^d),\qquad o\in\sigma_i+L\Z^d .
\end{equation}
Denote by $\mathcal G_i$ the collection of blocks in the $i$-th slab and set $\mathcal G\defeq\mathcal G_1\cup\dots\cup\mathcal G_K$; the restrictions $\xi|_G$, $G\in\mathcal G$, are independent. For each $G\in\mathcal G$, let $X_G$ be a measurable function of $\xi|_G$, and let $\xi^G$ be the environment that coincides with $\xi$ outside $G$ and whose restriction to $G$ is resampled from the conditional distribution of $\xi|_G$ given $X_G$, conditionally independently of $\xi$. Then $(\xi,\xi^G)$ and $(\xi^G,\xi)$ have the same distribution; in particular, when $X_G$ is deterministic, $\xi^G|_G$ is simply an independent copy of $\xi|_G$. Let $A^G_{(i)}$ and $F^G_x$ denote the free energies computed in the environment $\xi^G$. For $G\in\mathcal G_i$ and $j,k\in\Z^d$, define
\[
\Delta_G(j,k)\defeq\frac1{Q_n}\sup_{u\in I(j),\ v\in I(k)}\big(A_{(i)}(u,v)-A^G_{(i)}(u,v)\big)_+,
\]
and let $\dist_G(j,k)$ be the Euclidean distance in $\R^d$ between the cube $o+[0,L]^d$ and the line segment $[j,k]$. Figure~\ref{fig:blocks} illustrates this decomposition.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth, font=\small]
\begin{scope}
\clip (0,0) rectangle (12.80,6.30);
\fill[seriesone!18] (6.40,0.500) rectangle (8.00,2.000);
\draw[black!35, line width=.4pt] (0.00,-0.500) -- (1.60,-0.500);
\draw[black!35, line width=.4pt] (0.00,1.000) -- (1.60,1.000);
\draw[black!35, line width=.4pt] (0.00,2.500) -- (1.60,2.500);
\draw[black!35, line width=.4pt] (0.00,4.000) -- (1.60,4.000);
\draw[black!35, line width=.4pt] (0.00,5.500) -- (1.60,5.500);
\draw[black!35, line width=.4pt] (1.60,-0.500) -- (3.20,-0.500);
\draw[black!35, line width=.4pt] (1.60,1.000) -- (3.20,1.000);
\draw[black!35, line width=.4pt] (1.60,2.500) -- (3.20,2.500);
\draw[black!35, line width=.4pt] (1.60,4.000) -- (3.20,4.000);
\draw[black!35, line width=.4pt] (1.60,5.500) -- (3.20,5.500);
\draw[black!35, line width=.4pt] (3.20,-1.500) -- (4.80,-1.500);
\draw[black!35, line width=.4pt] (3.20,0.000) -- (4.80,0.000);
\draw[black!35, line width=.4pt] (3.20,1.500) -- (4.80,1.500);
\draw[black!35, line width=.4pt] (3.20,3.000) -- (4.80,3.000);
\draw[black!35, line width=.4pt] (3.20,4.500) -- (4.80,4.500);
\draw[black!35, line width=.4pt] (3.20,6.000) -- (4.80,6.000);
\draw[black!35, line width=.4pt] (4.80,-0.500) -- (6.40,-0.500);
\draw[black!35, line width=.4pt] (4.80,1.000) -- (6.40,1.000);
\draw[black!35, line width=.4pt] (4.80,2.500) -- (6.40,2.500);
\draw[black!35, line width=.4pt] (4.80,4.000) -- (6.40,4.000);
\draw[black!35, line width=.4pt] (4.80,5.500) -- (6.40,5.500);
\draw[black!35, line width=.4pt] (6.40,-1.000) -- (8.00,-1.000);
\draw[black!35, line width=.4pt] (6.40,0.500) -- (8.00,0.500);
\draw[black!35, line width=.4pt] (6.40,2.000) -- (8.00,2.000);
\draw[black!35, line width=.4pt] (6.40,3.500) -- (8.00,3.500);
\draw[black!35, line width=.4pt] (6.40,5.000) -- (8.00,5.000);
\draw[black!35, line width=.4pt] (8.00,-0.750) -- (9.60,-0.750);
\draw[black!35, line width=.4pt] (8.00,0.750) -- (9.60,0.750);
\draw[black!35, line width=.4pt] (8.00,2.250) -- (9.60,2.250);
\draw[black!35, line width=.4pt] (8.00,3.750) -- (9.60,3.750);
\draw[black!35, line width=.4pt] (8.00,5.250) -- (9.60,5.250);
\draw[black!35, line width=.4pt] (9.60,-0.750) -- (11.20,-0.750);
\draw[black!35, line width=.4pt] (9.60,0.750) -- (11.20,0.750);
\draw[black!35, line width=.4pt] (9.60,2.250) -- (11.20,2.250);
\draw[black!35, line width=.4pt] (9.60,3.750) -- (11.20,3.750);
\draw[black!35, line width=.4pt] (9.60,5.250) -- (11.20,5.250);
\draw[black!35, line width=.4pt] (11.20,-1.250) -- (12.80,-1.250);
\draw[black!35, line width=.4pt] (11.20,0.250) -- (12.80,0.250);
\draw[black!35, line width=.4pt] (11.20,1.750) -- (12.80,1.750);
\draw[black!35, line width=.4pt] (11.20,3.250) -- (12.80,3.250);
\draw[black!35, line width=.4pt] (11.20,4.750) -- (12.80,4.750);
\draw[black!35, line width=.4pt] (11.20,6.250) -- (12.80,6.250);
\draw[black!60, line width=.6pt] (1.60,0) -- (1.60,6.30);
\draw[black!60, line width=.6pt] (3.20,0) -- (3.20,6.30);
\draw[black!60, line width=.6pt] (4.80,0) -- (4.80,6.30);
\draw[black!60, line width=.6pt] (6.40,0) -- (6.40,6.30);
\draw[black!60, line width=.6pt] (8.00,0) -- (8.00,6.30);
\draw[black!60, line width=.6pt] (9.60,0) -- (9.60,6.30);
\draw[black!60, line width=.6pt] (11.20,0) -- (11.20,6.30);
\end{scope}
\draw[black!60, line width=.6pt] (0,0) rectangle (12.80,6.30);
\draw[seriesone, line width=1pt, line join=round] (0.000,1.900) -- (0.067,1.982) -- (0.133,1.993) -- (0.200,1.959) -- (0.267,1.908) -- (0.333,1.964) -- (0.400,2.080) -- (0.467,2.102) -- (0.533,2.021) -- (0.600,1.958) -- (0.667,2.073) -- (0.733,2.090) -- (0.800,1.974) -- (0.867,1.972) -- (0.933,1.895) -- (1.000,1.855) -- (1.067,1.825) -- (1.133,1.780) -- (1.200,1.822) -- (1.267,1.821) -- (1.333,1.784) -- (1.400,1.816) -- (1.467,1.877) -- (1.533,1.767) -- (1.600,1.753) -- (1.667,1.689) -- (1.733,1.680) -- (1.800,1.595) -- (1.867,1.600) -- (1.933,1.601) -- (2.000,1.584) -- (2.067,1.515) -- (2.133,1.491) -- (2.200,1.419) -- (2.267,1.329) -- (2.333,1.349) -- (2.400,1.276) -- (2.467,1.360) -- (2.533,1.413) -- (2.600,1.279) -- (2.667,1.301) -- (2.733,1.229) -- (2.800,1.235) -- (2.867,1.241) -- (2.933,1.108) -- (3.000,1.095) -- (3.067,1.081) -- (3.133,1.151) -- (3.200,1.073) -- (3.267,1.128) -- (3.333,1.056) -- (3.400,1.036) -- (3.467,0.982) -- (3.533,1.086) -- (3.600,1.128) -- (3.667,1.300) -- (3.733,1.348) -- (3.800,1.410) -- (3.867,1.472) -- (3.933,1.433) -- (4.000,1.432) -- (4.067,1.529) -- (4.133,1.505) -- (4.200,1.522) -- (4.267,1.524) -- (4.333,1.570) -- (4.400,1.548) -- (4.467,1.541) -- (4.533,1.562) -- (4.600,1.572) -- (4.667,1.516) -- (4.733,1.582) -- (4.800,1.496) -- (4.867,1.416) -- (4.933,1.332) -- (5.000,1.402) -- (5.067,1.381) -- (5.133,1.317) -- (5.200,1.242) -- (5.267,1.275) -- (5.333,1.206) -- (5.400,1.122) -- (5.467,1.168) -- (5.533,1.089) -- (5.600,1.070) -- (5.667,1.073) -- (5.733,1.046) -- (5.800,1.046) -- (5.867,1.142) -- (5.933,1.110) -- (6.000,1.027) -- (6.067,0.904) -- (6.133,0.893) -- (6.200,0.872) -- (6.267,0.894) -- (6.333,0.866) -- (6.400,0.836) -- (6.467,0.790) -- (6.533,0.758) -- (6.600,0.773) -- (6.667,0.750) -- (6.733,0.761) -- (6.800,0.895) -- (6.867,0.932) -- (6.933,0.827) -- (7.000,0.950) -- (7.067,0.978) -- (7.133,0.917) -- (7.200,0.983) -- (7.267,0.988) -- (7.333,0.949) -- (7.400,0.909) -- (7.467,0.844) -- (7.533,0.851) -- (7.600,0.928) -- (7.667,0.909) -- (7.733,0.942) -- (7.800,1.075) -- (7.867,0.995) -- (7.933,1.016) -- (8.000,0.999) -- (8.067,0.929) -- (8.133,0.862) -- (8.200,0.865) -- (8.267,0.898) -- (8.333,0.865) -- (8.400,0.872) -- (8.467,0.926) -- (8.533,0.950) -- (8.600,1.014) -- (8.667,1.049) -- (8.733,1.087) -- (8.800,1.216) -- (8.867,1.263) -- (8.933,1.275) -- (9.000,1.328) -- (9.067,1.268) -- (9.133,1.249) -- (9.200,1.307) -- (9.267,1.354) -- (9.333,1.465) -- (9.400,1.469) -- (9.467,1.372) -- (9.533,1.510) -- (9.600,1.589) -- (9.667,1.519) -- (9.733,1.618) -- (9.800,1.624) -- (9.867,1.502) -- (9.933,1.477) -- (10.000,1.445) -- (10.067,1.559) -- (10.133,1.508) -- (10.200,1.494) -- (10.267,1.478) -- (10.333,1.456) -- (10.400,1.396) -- (10.467,1.415) -- (10.533,1.493) -- (10.600,1.540) -- (10.667,1.479) -- (10.733,1.404) -- (10.800,1.415) -- (10.867,1.370) -- (10.933,1.330) -- (11.000,1.218) -- (11.067,1.356) -- (11.133,1.423) -- (11.200,1.360) -- (11.267,1.426) -- (11.333,1.522) -- (11.400,1.361) -- (11.467,1.327) -- (11.533,1.304) -- (11.600,1.352) -- (11.667,1.347) -- (11.733,1.335) -- (11.800,1.334) -- (11.867,1.466) -- (11.933,1.619) -- (12.000,1.586) -- (12.067,1.526) -- (12.133,1.715) -- (12.200,1.651) -- (12.267,1.615) -- (12.333,1.622) -- (12.400,1.659) -- (12.467,1.733) -- (12.533,1.764) -- (12.600,1.707) -- (12.667,1.746) -- (12.733,1.767) -- (12.800,1.900);
\draw[seriestwo, line width=1pt, line join=round] (0.000,3.400) -- (0.067,3.513) -- (0.133,3.436) -- (0.200,3.427) -- (0.267,3.376) -- (0.333,3.393) -- (0.400,3.454) -- (0.467,3.401) -- (0.533,3.343) -- (0.600,3.275) -- (0.667,3.449) -- (0.733,3.465) -- (0.800,3.382) -- (0.867,3.370) -- (0.933,3.300) -- (1.000,3.241) -- (1.067,3.208) -- (1.133,3.194) -- (1.200,3.210) -- (1.267,3.238) -- (1.333,3.208) -- (1.400,3.226) -- (1.467,3.310) -- (1.533,3.260) -- (1.600,3.233) -- (1.667,3.187) -- (1.733,3.198) -- (1.800,3.207) -- (1.867,3.199) -- (1.933,3.190) -- (2.000,3.210) -- (2.067,3.138) -- (2.133,3.113) -- (2.200,3.096) -- (2.267,3.059) -- (2.333,3.072) -- (2.400,3.048) -- (2.467,3.006) -- (2.533,3.068) -- (2.600,2.955) -- (2.667,2.913) -- (2.733,2.877) -- (2.800,2.901) -- (2.867,2.889) -- (2.933,2.772) -- (3.000,2.763) -- (3.067,2.752) -- (3.133,2.837) -- (3.200,2.812) -- (3.267,2.849) -- (3.333,2.840) -- (3.400,2.820) -- (3.467,2.755) -- (3.533,2.834) -- (3.600,2.877) -- (3.667,2.971) -- (3.733,2.973) -- (3.800,3.016) -- (3.867,2.971) -- (3.933,2.968) -- (4.000,2.981) -- (4.067,2.985) -- (4.133,2.971) -- (4.200,2.948) -- (4.267,2.972) -- (4.333,2.932) -- (4.400,2.888) -- (4.467,2.904) -- (4.533,2.952) -- (4.600,2.887) -- (4.667,2.836) -- (4.733,2.884) -- (4.800,2.811) -- (4.867,2.812) -- (4.933,2.721) -- (5.000,2.773) -- (5.067,2.725) -- (5.133,2.730) -- (5.200,2.682) -- (5.267,2.688) -- (5.333,2.590) -- (5.400,2.591) -- (5.467,2.641) -- (5.533,2.616) -- (5.600,2.639) -- (5.667,2.651) -- (5.733,2.612) -- (5.800,2.584) -- (5.867,2.615) -- (5.933,2.637) -- (6.000,2.539) -- (6.067,2.444) -- (6.133,2.425) -- (6.200,2.418) -- (6.267,2.448) -- (6.333,2.389) -- (6.400,2.314) -- (6.467,2.284) -- (6.533,2.302) -- (6.600,2.333) -- (6.667,2.325) -- (6.733,2.319) -- (6.800,2.407) -- (6.867,2.420) -- (6.933,2.381) -- (7.000,2.428) -- (7.067,2.447) -- (7.133,2.404) -- (7.200,2.460) -- (7.267,2.468) -- (7.333,2.524) -- (7.400,2.547) -- (7.467,2.554) -- (7.533,2.491) -- (7.600,2.524) -- (7.667,2.492) -- (7.733,2.526) -- (7.800,2.531) -- (7.867,2.519) -- (7.933,2.564) -- (8.000,2.510) -- (8.067,2.435) -- (8.133,2.367) -- (8.200,2.368) -- (8.267,2.407) -- (8.333,2.451) -- (8.400,2.447) -- (8.467,2.502) -- (8.533,2.520) -- (8.600,2.612) -- (8.667,2.656) -- (8.733,2.720) -- (8.800,2.762) -- (8.867,2.782) -- (8.933,2.761) -- (9.000,2.839) -- (9.067,2.822) -- (9.133,2.799) -- (9.200,2.818) -- (9.267,2.860) -- (9.333,2.902) -- (9.400,2.872) -- (9.467,2.828) -- (9.533,2.988) -- (9.600,3.025) -- (9.667,2.964) -- (9.733,2.984) -- (9.800,2.942) -- (9.867,2.884) -- (9.933,2.895) -- (10.000,2.874) -- (10.067,2.951) -- (10.133,2.922) -- (10.200,2.916) -- (10.267,2.856) -- (10.333,2.826) -- (10.400,2.792) -- (10.467,2.776) -- (10.533,2.806) -- (10.600,2.806) -- (10.667,2.757) -- (10.733,2.737) -- (10.800,2.729) -- (10.867,2.695) -- (10.933,2.696) -- (11.000,2.647) -- (11.067,2.783) -- (11.133,2.754) -- (11.200,2.741) -- (11.267,2.764) -- (11.333,2.824) -- (11.400,2.752) -- (11.467,2.765) -- (11.533,2.782) -- (11.600,2.814) -- (11.667,2.861) -- (11.733,2.843) -- (11.800,2.836) -- (11.867,2.939) -- (11.933,3.011) -- (12.000,3.059) -- (12.067,3.054) -- (12.133,3.235) -- (12.200,3.194) -- (12.267,3.158) -- (12.333,3.166) -- (12.400,3.209) -- (12.467,3.234) -- (12.533,3.262) -- (12.600,3.226) -- (12.667,3.299) -- (12.733,3.288) -- (12.800,3.400);
\draw[seriesthree, line width=1pt, line join=round] (0.000,4.900) -- (0.067,4.882) -- (0.133,4.838) -- (0.200,4.765) -- (0.267,4.721) -- (0.333,4.665) -- (0.400,4.728) -- (0.467,4.705) -- (0.533,4.690) -- (0.600,4.690) -- (0.667,4.812) -- (0.733,4.852) -- (0.800,4.780) -- (0.867,4.812) -- (0.933,4.824) -- (1.000,4.775) -- (1.067,4.780) -- (1.133,4.751) -- (1.200,4.832) -- (1.267,4.799) -- (1.333,4.766) -- (1.400,4.799) -- (1.467,4.845) -- (1.533,4.716) -- (1.600,4.722) -- (1.667,4.679) -- (1.733,4.665) -- (1.800,4.607) -- (1.867,4.619) -- (1.933,4.550) -- (2.000,4.599) -- (2.067,4.525) -- (2.133,4.424) -- (2.200,4.378) -- (2.267,4.380) -- (2.333,4.372) -- (2.400,4.388) -- (2.467,4.498) -- (2.533,4.497) -- (2.600,4.322) -- (2.667,4.288) -- (2.733,4.290) -- (2.800,4.262) -- (2.867,4.208) -- (2.933,4.077) -- (3.000,4.069) -- (3.067,4.060) -- (3.133,4.135) -- (3.200,4.127) -- (3.267,4.124) -- (3.333,4.074) -- (3.400,4.019) -- (3.467,3.989) -- (3.533,4.007) -- (3.600,3.987) -- (3.667,4.172) -- (3.733,4.202) -- (3.800,4.264) -- (3.867,4.398) -- (3.933,4.405) -- (4.000,4.400) -- (4.067,4.461) -- (4.133,4.418) -- (4.200,4.470) -- (4.267,4.459) -- (4.333,4.554) -- (4.400,4.528) -- (4.467,4.510) -- (4.533,4.506) -- (4.600,4.537) -- (4.667,4.510) -- (4.733,4.602) -- (4.800,4.529) -- (4.867,4.493) -- (4.933,4.517) -- (5.000,4.550) -- (5.067,4.557) -- (5.133,4.580) -- (5.200,4.556) -- (5.267,4.551) -- (5.333,4.431) -- (5.400,4.472) -- (5.467,4.516) -- (5.533,4.517) -- (5.600,4.488) -- (5.667,4.560) -- (5.733,4.564) -- (5.800,4.565) -- (5.867,4.588) -- (5.933,4.583) -- (6.000,4.515) -- (6.067,4.432) -- (6.133,4.364) -- (6.200,4.333) -- (6.267,4.352) -- (6.333,4.287) -- (6.400,4.272) -- (6.467,4.270) -- (6.533,4.239) -- (6.600,4.224) -- (6.667,4.186) -- (6.733,4.229) -- (6.800,4.251) -- (6.867,4.261) -- (6.933,4.182) -- (7.000,4.262) -- (7.067,4.276) -- (7.133,4.196) -- (7.200,4.315) -- (7.267,4.324) -- (7.333,4.250) -- (7.400,4.191) -- (7.467,4.156) -- (7.533,4.184) -- (7.600,4.179) -- (7.667,4.195) -- (7.733,4.162) -- (7.800,4.211) -- (7.867,4.196) -- (7.933,4.274) -- (8.000,4.260) -- (8.067,4.207) -- (8.133,4.215) -- (8.200,4.176) -- (8.267,4.206) -- (8.333,4.196) -- (8.400,4.239) -- (8.467,4.283) -- (8.533,4.287) -- (8.600,4.349) -- (8.667,4.327) -- (8.733,4.380) -- (8.800,4.432) -- (8.867,4.425) -- (8.933,4.419) -- (9.000,4.452) -- (9.067,4.444) -- (9.133,4.424) -- (9.200,4.487) -- (9.267,4.553) -- (9.333,4.615) -- (9.400,4.580) -- (9.467,4.557) -- (9.533,4.651) -- (9.600,4.617) -- (9.667,4.537) -- (9.733,4.602) -- (9.800,4.553) -- (9.867,4.454) -- (9.933,4.373) -- (10.000,4.369) -- (10.067,4.447) -- (10.133,4.423) -- (10.200,4.470) -- (10.267,4.447) -- (10.333,4.423) -- (10.400,4.465) -- (10.467,4.426) -- (10.533,4.501) -- (10.600,4.478) -- (10.667,4.451) -- (10.733,4.487) -- (10.800,4.505) -- (10.867,4.448) -- (10.933,4.516) -- (11.000,4.428) -- (11.067,4.503) -- (11.133,4.555) -- (11.200,4.465) -- (11.267,4.548) -- (11.333,4.668) -- (11.400,4.600) -- (11.467,4.592) -- (11.533,4.573) -- (11.600,4.636) -- (11.667,4.512) -- (11.733,4.500) -- (11.800,4.509) -- (11.867,4.512) -- (11.933,4.620) -- (12.000,4.596) -- (12.067,4.558) -- (12.133,4.676) -- (12.200,4.660) -- (12.267,4.656) -- (12.333,4.620) -- (12.400,4.637) -- (12.467,4.675) -- (12.533,4.695) -- (12.600,4.638) -- (12.667,4.699) -- (12.733,4.762) -- (12.800,4.900);
\fill (0.00,1.900) circle (1.7pt);
\fill (12.80,1.900) circle (1.7pt);
\node[left] at (0,1.900) {$0$};
\fill (0.00,3.400) circle (1.7pt);
\fill (12.80,3.400) circle (1.7pt);
\node[left] at (0,3.400) {$L\ell e_1$};
\fill (0.00,4.900) circle (1.7pt);
\fill (12.80,4.900) circle (1.7pt);
\node[left] at (0,4.900) {$2L\ell e_1$};
\node[below] at (0.00,0) {$0$};
\node[below] at (1.60,0) {$t_1$};
\node[below] at (3.20,0) {$t_2$};
\node[below] at (11.20,0) {$t_{K-1}$};
\node[below] at (12.80,0) {$t$};
\draw[<->, black!70] (13.00,1.750) -- node[right]{$L\ell$} (13.00,3.250);
\node at (7.78,0.700) {$G$};
\end{tikzpicture}
\caption{Slab and block decomposition for $d=1$ (schematic). Time runs horizontally, each slab $[t_{i-1},t_i]$ carries its own spatial offset $\sigma_i$, and the colored paths represent polymers with translated endpoints $mL\ell e_1$. Resampling a block $G$ appreciably affects only polymers passing near it.}\label{fig:blocks}
\end{figure}

\begin{lemma}\label{lem:influence}
\begin{enumerate}
\item[(a)] For all $x\in\R^d$ and $G\in\mathcal G_i$, we have $(F_x-F_x^G)_+\le Q_n\pol{\Delta_G(k_{i-1},k_i)}_x$.
\item[(b)] For every $p\ge1$, $\EE[\Delta_G(j,k)^p]^{1/p}\le C(p)\exp(-c(p)\dist_G(j,k)^2)$.
\item[(c)] For every $p\ge1$ and $q\in\{1,2\}$, the arrays $V_i^{(q)}(j,k)\defeq\sum_{G\in\mathcal G_i}\Delta_G(j,k)^q$ satisfy
\[
\EE\big[V_i^{(q)}(j,k)^p\big]^{1/p}\le C(p)(1+\abs{j-k}).
\]
\item[(d)] For all $x\in\R^d$,
\[
\EE\Big[\sum_{G\in\mathcal G}(F_x-F_x^G)^2\Big]\le CKQ_n^2\qquad\text{and}\qquad\sum_{G\in\mathcal G}\EE\big[\abs{F_x-F_x^G}\big]\le CKQ_n .
\]
\end{enumerate}
All constants are independent of $L$, $\sigma$, and the choice of the variables $X_G$.
\end{lemma}

\begin{proof}
(a) Conditionally on $\gamma(t_{i-1})$ and $\gamma(t_i)$, the noise inside $G$ enters only through the slab factor $e^{A_{(i)}/\nu}$. By Jensen's inequality under the polymer measure,
\[
\begin{split}
F_x^G-F_x&=\nu\log\Bigpol{\exp\Big(\frac{(A^G_{(i)}-A_{(i)})(\gamma(t_{i-1}),\gamma(t_i))}\nu\Big)}_x\\
&\ge\bigpol{(A^G_{(i)}-A_{(i)})(\gamma(t_{i-1}),\gamma(t_i))}_x\ge-Q_n\pol{\Delta_G(k_{i-1},k_i)}_x .
\end{split}
\]

(b) Since $A^G_{(i)}$ has the same distribution as $A_{(i)}$, \eqref{eq:cubes} yields $\EE[\Delta_G(j,k)^{2p}]^{1/(2p)}\le C(p)$, which settles the claim when $D\defeq\dist_G(j,k)\le32\sqrt d$. Suppose now that $D>32\sqrt d$, and consider the event $\{\varrho_i(j,k)<D/2\}$. Because the rescaled linear path $\zeta_{j,k}/\ell$ stays within distance $\sqrt d$ of the segment $[j,k]$, any path $\gamma$ satisfying $\abs{\gamma-\zeta_{j,k}}<D\ell/2$ on $[t_{i-1},t_i]$ lies at distance greater than $1$ from the spatial projection of $G$; by Assumption~\ref{ass}~(2), its energies under $\xi$ and $\xi^G$ coincide. For all $u\in I(j)$ and $v\in I(k)$, equation~\eqref{eq:rho} therefore implies
\[
A^G_{(i)}(u,v)-A_{(i)}(u,v)\ge\nu\log\big(1-e^{-c_0D^2Q_n/(4\nu)}\big)\ge-2\nu e^{-c_0D^2Q_n/(4\nu)}\ge-2e^{-cD^2},
\]
so $\Delta_G(j,k)\le2e^{-cD^2}$ on $\{\varrho_i(j,k)<D/2\}$. The complementary event has probability at most $2e^{-cD^2}$ by Proposition~\ref{prop:transverse}, and the Cauchy--Schwarz inequality gives~(b).

(c) For every $r\ge1$, the number of blocks $G\in\mathcal G_i$ with $\dist_G(j,k)\le r$ is at most $C(1+\abs{j-k})r^d$. The claim follows from~(b) and Minkowski's inequality.

(d) By exchangeability of $(\xi,\xi^G)$, we have $\EE[(F_x-F^G_x)^2]=2\EE[(F_x-F_x^G)_+^2]$ and $\EE[\abs{F_x-F^G_x}]=2\EE[(F_x-F_x^G)_+]$. Part~(a) and Jensen's inequality bound the two sums by $2Q_n^2\,\EE[\pol{\sum_iV_i^{(2)}(k_{i-1},k_i)}_x]$ and $2Q_n\,\EE[\pol{\sum_iV_i^{(1)}(k_{i-1},k_i)}_x]$, respectively. Since $(V-\abs{j-k}^2)_+\le V^2/\abs{j-k}^2$ for $j\ne k$, part~(c) shows that the rescaled arrays $cV_i^{(q)}$ satisfy the hypothesis of~\eqref{eq:chainV} for a sufficiently small constant $c>0$.
\end{proof}

\subsection{Variables with finitely many values}

For a block $G$ as in~\eqref{eq:block}, let $G^\circ$ denote the interior set of points in $\ell(o+[0,L[^d)$ lying at distance at least $\sqrt L\,\ell$ from the complement of that cube.

\begin{lemma}\label{lem:finite}
Let $p\ge1$. There exist $L_0$ and, for every integer $L\ge L_0$, a number $\beta_L\in\mathopen]0,1]$ depending only on $d$, $B$, $p$, and $L$, such that for large $N$ (depending on $K$, $L$, and $p$) the following holds for every $\sigma$ and $i$. For each block $G\in\mathcal G_i$, there exists a function $X_G$ of $\xi|_G$ taking finitely many values, each attained with probability at least $\beta_L$, whose values are bounded functions of $(u,v)$, and satisfying
\begin{equation}\label{eq:finite}
\EE\bigg[\sup_{u,v\in G^\circ}\Bigabs{\frac{A_{(i)}(u,v)}{Q_n}-X_G(u,v)}^p\bigg]^{1/p}\le\delta_L .
\end{equation}
Moreover, for every $e\in L\ell\Z^d$, $X_{G+e}(u+e,v+e)$ coincides with $X_G(u,v)$ evaluated in the noise $\xi$ translated in space by $-e$.
\end{lemma}

\begin{proof}
\emph{Restriction to the block.} Let $G^-$ be the set of points lying at distance strictly greater than $1$ from the complement of $\ell(o+[0,L[^d)$. Define $A_G(u,v)$ exactly as $A_{(i)}(u,v)$, except with the indicator $\one\{\gamma([t_{i-1},t_i])\subset G^-\}$ inserted inside the Brownian bridge expectation. By Assumption~\ref{ass}~(2), $A_G$ depends only on $\xi|_G$, and $A_G\le A_{(i)}$. Let $\mathcal J$ be the collection of index pairs $(j,k)$ such that both $I(j)$ and $I(k)$ contain points at distance at least $\sqrt L\,\ell/2$ from the complement of $\ell(o+[0,L[^d)$; its cardinality is at most $CL^{2d}$. Let $\mathcal E$ be the event that $\varrho_i(j,k)\ge\sqrt L/8$ for some $(j,k)\in\mathcal J$, so that $\PP(\mathcal E)\le CL^{2d}e^{-cL}$ for $L\ge L_0$. On $\mathcal E^c$, equation~\eqref{eq:rho} with $\rho=\sqrt L/8$ implies that for all $(j,k)\in\mathcal J$, $u\in I(j)$, and $v\in I(k)$, the polymer exits $G^-$ with probability at most $1/2$, whence $A_{(i)}(u,v)-1\le A_G(u,v)\le A_{(i)}(u,v)$.

\emph{Discretization.} Let $\iota\in\mathopen]0,1]$ be the reciprocal of an integer. For $u=\ell(o+w)$ and $v=\ell(o+w')$ with $w,w'\in[0,L[^d$, define the snapped grid points $u_\iota=\ell(o+\iota\lfloor w/\iota\rfloor)$ and $v_\iota=\ell(o+\iota\lfloor w'/\iota\rfloor)$ with coordinatewise integer parts, and set
\[
\widetilde X_G(u,v)\defeq\frac1L\Big\lfloor L\,\max\Big\{-L,\min\Big\{L,\frac{A_G(u_\iota,v_\iota)}{Q_n}\Big\}\Big\}\Big\rfloor .
\]
Viewed as a function of $(w,w')$, $\widetilde X_G$ takes at most $J_L\defeq(2L^2+1)^{(L/\iota)^{2d}}$ distinct values. For $u,v\in G^\circ$, the snapped points $u_\iota,v_\iota$ belong to cubes $I(j),I(k)$ with $(j,k)\in\mathcal J$, and
\[
\Bigabs{\frac{A_{(i)}(u,v)}{Q_n}-\widetilde X_G(u,v)}\le\frac{\abs{A_{(i)}(u,v)-A_{(i)}(u_\iota,v_\iota)}}{Q_n}+\Big(\frac{\abs{A_{(i)}(u_\iota,v_\iota)}}{Q_n}-L\Big)_++\frac1{Q_n}+\frac1L+3L\,\one_{\mathcal E}.
\]
By Lemma~\ref{lem:cont}, we can choose $\iota$ depending only on $d$, $B$, $p$, and $L$ so that the supremum of the first term has $L^p$ norm at most $1/L$, since at most $CL^{2d}$ pairs of cubes are involved. By~\eqref{eq:cubes}, the supremum of the second term exceeds $x\ge0$ with probability at most $CL^{2d}e^{-c(L+x)}$. Thus~\eqref{eq:finite} holds with $\widetilde X_G$ in place of $X_G$.

\emph{Eliminating small probabilities.} View $\widetilde X_G$ as a function of $(w,w')$; by Assumption~\ref{ass}~(3) its distribution does not depend on $G\in\mathcal G_i$. Let $\chi$ be a value attaining the largest probability, which is at least $1/J_L$. Define $X_G\defeq\widetilde X_G$ whenever the realized value of $\widetilde X_G$ has probability at least $\beta_L$, and $X_G\defeq\chi$ otherwise. Provided $\beta_L\le1/J_L$, every value in the range of $X_G$ has probability at least $\beta_L$. Moreover, $X_G$ and $\widetilde X_G$ differ with probability at most $J_L\beta_L$ and by at most $2L+1$. Choosing $\beta_L$ small enough that $(2L+1)(J_L\beta_L)^{1/p}\le1/L$ yields~\eqref{eq:finite}. Note that while the distribution of $\widetilde X_G$ depends on the slab length $t_i-t_{i-1}\in\{n,n+1\}$, the bound $\beta_L$ does not.
\end{proof}

From now on, let $X_G$, $G\in\mathcal G$, be the discrete block variables provided by Lemma~\ref{lem:finite} with $p=8(d+1)$.

\begin{lemma}\label{lem:condvar}
Let $\xi^G$ denote the environment resampled inside $G$ conditionally on $X_G$. Then for every $x\in\R^d$,
\[
\frac1{L^{dK}}\sum_\sigma\EE\Big[\sum_{G\in\mathcal G}(F_x-F_x^G)^2\Big]\le\delta_LKQ_n^2 .
\]
\end{lemma}

\begin{proof}
Treat $\sigma$ as a random vector uniformly distributed on $\{0,\dots,L-1\}^{dK}$, independent of $\xi$. Just as in the proof of Lemma~\ref{lem:influence}~(d), the left-hand side is bounded by $2Q_n^2\,\EE[\pol{\sum_iV_i^{(2)}(k_{i-1},k_i)}_x]$. Applying~\eqref{eq:chainV} to the rescaled arrays $V_i^{(2)}/\eta$, it suffices to show that for every $\eta\in\mathopen]0,1]$ and all $L\ge L_1(\eta)$,
\begin{equation}\label{eq:smallV}
\EE\Big[\big(V_i^{(2)}(j,k)-\eta\abs{j-k}^2\big)_+^{4(d+1)}\Big]^{1/(4(d+1))}\le\eta\qquad\text{for all }j,k\in\Z^d .
\end{equation}
For $j\ne k$, we have $(V-\eta\abs{j-k}^2)_+\le V^3/(\eta\abs{j-k}^2)^2$, so Lemma~\ref{lem:influence}~(c) bounds the left-hand side of~\eqref{eq:smallV} by $C/(\eta^2\abs{j-k})$, which is at most $\eta$ whenever $\abs{j-k}\ge C\eta^{-3}$.

Assume now that $\abs{j-k}<C\eta^{-3}$, and let $\mathcal F$ be the event that the segment $[j,k]$ lies inside a cube $o+[0,L]^d$ ($o\in\sigma_i+L\Z^d$) at distance at least $2\sqrt L$ from its complement. Then $\PP(\mathcal F^c)\le C(1+\abs{j-k}+\sqrt L)/L$, so by Lemma~\ref{lem:influence}~(c) and H\"older's inequality, the contribution of $\mathcal F^c$ to~\eqref{eq:smallV} vanishes as $L\to+\infty$. On $\mathcal F$, denote by $G_0$ the block containing $[j,k]$. Every other block $G\ne G_0$ satisfies $\dist_G(j,k)\ge2\sqrt L$, so Lemma~\ref{lem:influence}~(b) and the block count from the proof of~(c) ensure that the sum of the $L^{4(d+1)}$ norms of $\Delta_G(j,k)^2$ over $G\ne G_0$ tends to zero as $L\to+\infty$. Furthermore, $I(j)\cup I(k)\subset G_0^\circ$ on $\mathcal F$, and $X_{G_0}$ takes the same value for $\xi$ and $\xi^{G_0}$. Consequently,
\[
\Delta_{G_0}(j,k)\le\sup_{u,v\in G_0^\circ}\Bigabs{\frac{A_{(i)}(u,v)}{Q_n}-X_{G_0}(u,v)}+\sup_{u,v\in G_0^\circ}\Bigabs{\frac{A^{G_0}_{(i)}(u,v)}{Q_n}-X_{G_0}(u,v)},
\]
where both terms have $L^{8(d+1)}$ norm at most $\delta_L$ by~\eqref{eq:finite}. This verifies~\eqref{eq:smallV}.
\end{proof}

\subsection{Averaging over translations}

Let $e_1$ be the first standard basis vector of $\R^d$, set $m_*\defeq\lceil K^{2/3}\rceil$, and consider the translation-averaged free energy
\[
\overline F\defeq\frac1{m_*}\sum_{m=0}^{m_*-1}F_{mL\ell e_1}.
\]
Let $\mathcal X$ be the $\sigma$-algebra generated by all discrete block summaries $\{X_G:G\in\mathcal G\}$, and set $f\defeq\EE[\overline F\mid\mathcal X]$, so that $\Var[\overline F]=\EE[\Var[\overline F\mid\mathcal X]]+\Var[f]$.

\begin{lemma}\label{lem:average}
\begin{enumerate}
\item[(a)] Averaged over $\sigma\in\{0,\dots,L-1\}^{dK}$, $\EE[\Var[\overline F\mid\mathcal X]]$ is at most $\delta_LKQ_n^2$.
\item[(b)] For large $K$ and every $\sigma$, $\displaystyle\Var[f]\le\Big(K^{-1/16}+\frac C{\beta_L\log K}\Big)KQ_n^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Conditionally on $\mathcal X$, the block noises $\xi|_G$, $G\in\mathcal G$, remain mutually independent. Applying the Efron--Stein inequality~\cite{BoucheronLugosiMassart2003} to the conditional distribution and using Jensen's inequality gives
\[
\EE\big[\Var[\overline F\mid\mathcal X]\big]\le\frac12\sum_{G\in\mathcal G}\EE\big[(\overline F-\overline F^G)^2\big]\le\frac1{2m_*}\sum_{m=0}^{m_*-1}\sum_{G\in\mathcal G}\EE\big[(F_{mL\ell e_1}-F^G_{mL\ell e_1})^2\big],
\]
where $\xi^G$ is resampled given $X_G$. Averaging over $\sigma$ and applying Lemma~\ref{lem:condvar} gives~(a).

(b) Now let $\xi^G|_G$ be an independent copy of $\xi|_G$ (unconditional resampling), and let $\EE_G$ denote expectation with respect to $X_G$ alone. Then $f-\EE_G[f]=\EE[\overline F-\overline F^G\mid\mathcal X]$. By Jensen's inequality and Lemma~\ref{lem:influence}~(d),
\begin{equation}\label{eq:br1}
\sum_{G\in\mathcal G}\EE[(f-\EE_G[f])^2]\le CKQ_n^2 .
\end{equation}
On the other hand, exchangeability and Lemma~\ref{lem:influence}~(a) imply
\[
\EE[\abs{f-\EE_G[f]}]\le2Q_n\,a_G,\qquad a_G\defeq\frac1{m_*}\sum_{m=0}^{m_*-1}\EE\big[\bigpol{\Delta_G(k_{i-1},k_i)}_{mL\ell e_1}\big],\qquad G\in\mathcal G_i .
\]
As in Lemma~\ref{lem:influence}~(d), we have $\sum_{G\in\mathcal G}a_G\le CK$. To bound each individual $a_G$, note that translation by $-mL\ell e_1$ maps blocks to blocks and cubes $I(j)$ to cubes, so by spatial translation invariance the $m$-th term in $a_G$ equals $\EE[\pol{\Delta_{G-mL\ell e_1}(k_{i-1},k_i)}_0]$. Since the shifted blocks $G-mL\ell e_1$ are pairwise distinct across $m$,
\[
a_G\le\frac1{m_*}\,\EE\big[\bigpol{V_i^{(1)}(k_{i-1},k_i)}_0\big] .
\]
Set $W_i(j,k)\defeq V_i^{(1)}(j,k)/(1+\abs{j-k})$. By Lemma~\ref{lem:influence}~(c), all moments of $W_i(j,k)$ are uniformly bounded, so~\eqref{eq:chainV} applies to the rescaled arrays $cW_i^{24}$ for a small constant $c>0$. Applying H\"older's inequality (since $1/24+1/2<1$) together with~\eqref{eq:chainA} gives
\[
\EE\big[\bigpol{V_i^{(1)}(k_{i-1},k_i)}_0\big]\le\big(\EE[\pol{W_i(k_{i-1},k_i)^{24}}_0]\big)^{1/24}\big(\EE[\pol{(1+\abs{k_i-k_{i-1}})^2}_0]\big)^{1/2}\le CK^{1/24+1/2}.
\]
Since $m_*\ge K^{2/3}$, this gives $a_G\le CK^{-1/8}$ uniformly in $G$, and therefore
\begin{equation}\label{eq:br2}
\sum_{G\in\mathcal G}\EE[\abs{f-\EE_G[f]}]^2\le4Q_n^2\max_Ga_G\sum_Ga_G\le CK^{-1/8}KQ_n^2 .
\end{equation}
Combining~\eqref{eq:br1} and~\eqref{eq:br2} in Lemma~\ref{lem:br} with $\beta=\beta_L$ yields
\[
\Var[f]\,\log\frac{\Var[f]}{CK^{-1/8}KQ_n^2}\le\frac C{\beta_L}KQ_n^2 .
\]
If $\Var[f]\ge K^{-1/16}KQ_n^2$, then the logarithm is at least $(\log K)/32$ for large $K$, giving $\Var[f]\le CKQ_n^2/(\beta_L\log K)$ and proving~(b).
\end{proof}

\begin{proposition}[Gain]\label{prop:gain}
If $K$ is large (depending on $d$ and $B$) and $N$ is large (depending on $K$), then~\eqref{eq:IH} implies $\Var[A_t]\le\delta_KQ_t^2$ for all integers $t\in[N/8,N]$.
\end{proposition}

\begin{proof}
Since $\overline F$ does not depend on $\sigma$, averaging the variance decomposition over $\sigma$ and applying Lemma~\ref{lem:average} gives
\[
\Var[\overline F]\le\Big(\delta_L+K^{-1/16}+\frac C{\beta_L\log K}\Big)KQ_n^2 .
\]
Choose $L=L(K)$ to be the largest integer in $[L_0,K^{1/24}]$ satisfying $\beta_L\ge(\log K)^{-1/2}$; this choice exists for large $K$ and satisfies $L(K)\to+\infty$ as $K\to+\infty$. Since $n\le t/K$, we have $KQ_n^2\le K^{2/K}Q_t^2\le CQ_t^2$, whence $\Var[\overline F]\le\delta_KQ_t^2$.

Finally, we compare $\overline F$ with $F_0=A_t$. The maximum endpoint shift satisfies
\[
\frac{m_*L\ell_n}{\ell_t}\le2K^{2/3+1/24}\Big(\frac nt\Big)^{3/4-1/(2K)}\le2K^{17/24-3/4+1/(2K)}\le4K^{-1/24}.
\]
Applying Lemma~\ref{lem:cont} at scale $t$ with $p=2$ gives $\EE[(\overline F-F_0)^2]^{1/2}\le\delta_KQ_t$, which completes the proof.
\end{proof}

\section{The mean and the end of the induction}\label{sec:mean}

To close the induction step (Proposition~\ref{prop:step}), it remains to turn the variance contraction $\Var[A_t]\le\delta_KQ_t^2$ into two bounds: first, a matching estimate on the deterministic mean gap $0\le-\EE[A_t]\le\delta_KQ_t$ (Lemma~\ref{lem:mean}), obtained by comparing $A_{Mt}$ against a sum of $M$ slab free energies via the Gibbs variational principle and sending $M\to+\infty$; second, an upgrade from small $L^2$ variance to the halved exponential-moment bound $\abs{A_N}\le O_1(Q_N/2)$, achieved by interpolating the variance bound against the uniform exponential moment~\eqref{eq:expmom}.

\begin{lemma}\label{lem:mean}
If $K$ is large (depending on $d$ and $B$) and $N$ is large (depending on $K$), then~\eqref{eq:IH} implies $0\le-\EE[A_t]\le\delta_KQ_t$ for all integers $t\in[N/8,N]$.
\end{lemma}

\begin{proof}
The lower bound $0\le-\EE[A_t]$ is~\eqref{eq:lambda0}. Consider $M$ consecutive slabs of equal length $t$, with $t_i=it$, and define
\[
U_i(j,k)\defeq\frac1{Q_t}\sup_{u\in I_t(j),\ v\in I_t(k)}\bigabs{A(t_{i-1},u;t_i,v)-\EE[A_t]} .
\]
We claim that $\EE[U_i(j,k)^{4(d+1)}]^{1/(4(d+1))}\le\delta_K$. By~\eqref{eq:shear}, every $A(t_{i-1},u;t_i,v)$ has the distribution of $A_t$. Interpolating the variance bound of Proposition~\ref{prop:gain} against the exponential moment~\eqref{eq:expmom} via H\"older's inequality shows that $(A_t-\EE[A_t])/Q_t$ has $L^{4(d+1)}$ norm at most $\delta_K$. For any fixed $\iota>0$, the same holds for the maximum over a grid of mesh $\iota\ell_t$ in $I_t(j)\times I_t(k)$, while Lemma~\ref{lem:cont} makes the discretization error arbitrarily small once $\iota$ is chosen small. Selecting first $\iota$ small, then $K$ large, and finally $N$ large establishes the claim.

By the Gibbs variational principle (Jensen's inequality under the polymer measure) and the slab decomposition~\eqref{eq:Ai},
\[
\begin{split}
A_{Mt}&=\nu\log\br_{0,0}^{Mt,0}\Big[\exp\Big(\frac1\nu\sum_{i=1}^MA\big(t_{i-1},\gamma(t_{i-1});t_i,\gamma(t_i)\big)\Big)\Big]\\
&\le\Bigpol{\sum_{i=1}^MA\big(t_{i-1},\gamma(t_{i-1});t_i,\gamma(t_i)\big)}_0\le M\,\EE[A_t]+Q_t\Bigpol{\sum_{i=1}^MU_i(k_{i-1},k_i)}_0 .
\end{split}
\]
Because the arrays $U_i$ are independent across $i$, applying~\eqref{eq:chainV} to $U_i/\delta_K$ yields $\EE[A_{Mt}]\le M\EE[A_t]+C\delta_KMQ_t$ for every $M\ge1$. Dividing by $M$ and letting $M\to+\infty$, where $\EE[A_{Mt}]/M\to\lambda t=0$, establishes the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:step}]
Using the elementary inequality $e^x\le1+xe^x$ for $x\ge0$ together with the Cauchy--Schwarz inequality and~\eqref{eq:expmom}, we obtain
\[
\EE\Big[\exp\Big(\frac{4\abs{A_N-\EE[A_N]}}{Q_N}\Big)\Big]\le1+\frac{4\Var[A_N]^{1/2}}{Q_N}\,\EE\Big[\exp\Big(\frac{8\abs{A_N-\EE[A_N]}}{Q_N}\Big)\Big]^{1/2}\le1+C\,\frac{\Var[A_N]^{1/2}}{Q_N}.
\]
By Proposition~\ref{prop:gain} and Lemma~\ref{lem:mean}, we may fix an integer $K\ge10$, depending only on $d$ and $B$, such that for all large $N$ the right-hand side is at most $2$ and $\abs{\EE[A_N]}\le Q_N/8$. Then $\abs{A_N-\EE[A_N]}\le O_1(Q_N/4)$ and $\abs{\EE[A_N]}\le O_1(Q_N/4)$, whence~\eqref{eq:Osum} yields $\abs{A_N}\le O_1(Q_N/2)$.
\end{proof}

This completes the proof of Theorem~\ref{thm:main}.

\section{Proofs of the consequences}\label{sec:conseq}

With Theorem~\ref{thm:main} established, hypothesis~\eqref{eq:HT} holds for every $T$ with $C_*=1$. Feeding this global bound back into Proposition~\ref{prop:uniform} and Proposition~\ref{prop:transverse} yields Theorem~\ref{thm:conseq}, while the $\nu$-uniformity of Theorem~\ref{thm:main} passes directly to the zero-temperature limit in Corollary~\ref{cor:zero}.

\begin{proof}[Proof of Theorem~\ref{thm:conseq}]
Assume~\eqref{eq:lambda0}. By Theorem~\ref{thm:main}, \eqref{eq:HT} holds for every $T$ with $C_*=1$ and fixed $K,\Theta$ depending only on $d$ and $B$, with $Q_t=\Theta t^{(1-\eps)/2}$. Consider first $t\le t_0$ for a threshold $t_0$ depending only on $d$ and $B$. The flat-initial-condition bound follows from Lemma~\ref{lem:crude} and~\eqref{eq:Osup} just as for large $t$ below. For the displacement bound, let $\Phi$ be the indicator of the event that $\abs{\gamma(i)}\ge\rho$ for some integer $i\in[0,t]$. For $\rho\ge4\sqrt d$ and every $q\in\mathopen]0,1]$, the argument for the upper bound in Lemma~\ref{lem:crude} yields
\[
\pol\Phi\le\pol\Phi^{q\nu}\le e^{-qA_t}\bigg(\sum_{j:\,\max_i\abs{j_i}\ge\rho/2}\pi(j)^\nu\,e^{\sum_i\mm_i(j_{i-1},j_i)}\bigg)^q .
\]
The expectation of the sum is at most $C(t_0)e^{-c(t_0)\rho^2}$, so taking $q$ small and applying the Cauchy--Schwarz inequality yields $\EE[\pol\Phi]\le C(t_0)e^{-c(t_0)\rho^2}$. Non-integer times are handled exactly as in the proof of Proposition~\ref{prop:transverse}, settling $t\le t_0$. Suppose now that $t$ is large.

\emph{Flat initial condition.} Set $Y\defeq\sup_{x\in\R^d}(\abs{A(0,x;t,0)}-\abs x^2/(4t))$. By~\eqref{eq:upper}, $Y\le O_1(CQ_t)$, and therefore
\[
\begin{split}
A_t^{\mathrm{flat}}&\le Y+\nu\log\int_{\R^d}g_{\nu t}(x)\,e^{\abs x^2/(4\nu t)}\,dx\le Y+C,\\
A_t^{\mathrm{flat}}&\ge-Y+\nu\log\int_{\R^d}g_{\nu t}(x)\,e^{-\abs x^2/(4\nu t)}\,dx\ge-Y-C .
\end{split}
\]

\emph{Transverse displacement.} Let $\varrho=\varrho(0,0)$ be the threshold from Proposition~\ref{prop:transverse} for $r=t$, and let $R\defeq\max_{0\le\tau\le t}\abs{\gamma(\tau)-\zeta_{0,0}(\tau)}/\ell_t$. By~\eqref{eq:rho},
\[
\pol{R^2}\le\varrho^2+\int_\varrho^{+\infty}2\rho\,e^{-c_0\rho^2Q_t/\nu}\,d\rho\le\varrho^2+C .
\]
Since $\abs{\zeta_{0,0}}\le\sqrt d\,\ell_t$ and $\varrho\le O_2(C)$, we conclude that $\EE[\pol{\max_{0\le\tau\le t}\abs{\gamma(\tau)}^2}]\le C\ell_t^2=C\Theta t^{(3-\eps)/2}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:zero}]
Let $A_t^\nu$ denote the free energy at temperature $\nu\in\mathopen]0,1]$ for $H_i(\gamma)=\omega_i(\gamma(i))$, and let $\lambda_\nu$ be its limiting free-energy density. By Theorem~\ref{thm:main} and~\eqref{eq:kick}, the constants $\eps$ and $C$ are independent of $\nu$, and $\abs{\lambda_\nu}\le C$ by Lemma~\ref{lem:crude}. From~\eqref{eq:kick} and the Borel--Cantelli lemma, $\abs{\omega_i(z)}\le C(\omega)\log(2+\abs z)$ for all $z\in\R^d$ and $1\le i\le t$, almost surely. By continuity of the fields $\omega_i$, Laplace's method gives $A_t^\nu\to A_t^0$ almost surely as $\nu\to0$ for every integer $t\ge1$. Extracting a sequence $\nu\to0$ along which $\lambda_\nu$ converges to a limit $\lambda_0\in\R$, Fatou's lemma yields~\eqref{eq:main} for $A_t^0$ with $\lambda_0$ for all $t\ge1$. In particular, $\lambda_0=\lim_{t\to+\infty}\EE[A_t^0]/t$.
\end{proof}

\section*{Declarations}

\paragraph{Code and data availability.} No data were used. The manuscript source and the programs are available at \url{https://github.com/AdrienPortier/directed-polymers-fluctuations}. The folder \texttt{verification} contains the following programs.
\begin{itemize}
\item \texttt{simulate\_kpz.py} computes the values in Figure~\ref{fig:bounds}.
\item \texttt{simulate.py} computes the values in Figure~\ref{fig:sim}.
\item \texttt{check\_identities.py} and \texttt{check\_dimension\_one.py} test the identities of Section~\ref{sec:one} by simulation.
\item \texttt{check\_steps.py} tests inequalities of the other proofs on small examples.
\end{itemize}
The proofs do not depend on these programs.

\paragraph{Funding.} This work received no external funding.

\paragraph{Use of AI tools.} This paper was written with extensive help from an AI assistant (Claude Opus 5.5), for the proofs, the programs, and the text. It has not been peer reviewed, and no part of it has been checked by a human so far. The author is responsible for its content.

\end{document}